\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,array,alltt,upquote}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Smale's sixth problem for six bodies in the plane: finiteness of central configurations for generic masses, with a proof formalized in Lean},
  pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cW}{\mathcal{W}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\meet}{\operatorname{meet}}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\newcommand{\lc}[2]{[#1]_{#2}}
\newcommand{\cert}{\ensuremath{^{\dagger}}}
\newcommand{\repocommit}{\texttt{84bbcf276d029fdf31375c4a21c6a7e136955e51}}

\begin{document}

\title[Smale's sixth problem for six bodies]{Smale's sixth problem for six bodies in the plane:\\ finiteness of central configurations for generic masses,\\ with a proof formalized in Lean}
\author{Tejasvi Singh Tomar}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}

\begin{abstract}
Smale's sixth problem asks whether, for every choice of positive masses, the number of central configurations up to similarity is finite. We prove that it is finite for six bodies in the plane and all positive masses outside a proper algebraic subset of the mass space. This subset, which we describe only in part, contains every mass vector with three equal masses or with one mass equal to the sum of two others. Infinitely many central configurations would give a curve of complex solutions; following Albouy and Kaloshin, we exclude such a curve using the valuations of the mutual distances at its points at infinity. The proof is computer-assisted and uses linear programs, Gr\"obner bases and interval arithmetic. The theorem is proved in the Lean proof assistant, whose kernel checks the computations as well.
\end{abstract}

\maketitle
\enlargethispage{2pt}

\section{Introduction}\label{sec:intro}

A configuration $q=(q_1,\dots,q_n)$ of $n$ distinct points in the plane, carrying positive masses $m_1,\dots,m_n$, is a \emph{central configuration} if there are $\lambda\in\R$ and $c\in\R^2$ such that
\begin{equation}\label{eq:cc}
\lambda\,m_i(q_i-c)=\sum_{j\ne i}\frac{m_im_j\,(q_i-q_j)}{|q_i-q_j|^3}\qquad(i=1,\dots,n).
\end{equation}
Central configurations are the shapes of the homographic solutions of the $n$-body problem, and in particular of its relative equilibria \cite{Moe14}. A configuration similar to a central configuration is again one. Smale's sixth problem \cite{Sma98} (Problem~9 of \cite{ACS12}) asks whether, for every choice of positive masses, the number of central configurations up to similarity is finite.

For $n=3$ there are five, the two equilateral triangles of Lagrange and the three collinear configurations of Euler. Moulton \cite{Mou10} counted the collinear central configurations for all $n$. Hampton and Moeckel \cite{HM06} proved finiteness for four bodies and all positive masses, and Albouy and Kaloshin \cite{AK12} for five bodies in the plane when the masses lie outside a closed algebraic subset of codimension two of the mass space. Jensen and Leykin \cite{JL25} gave a tropical method for generic masses and completed its computation for $n\le5$. Moczurad and Zgliczy\'nski \cite{MZ26} counted the central configurations at several mass vectors of the exceptional set of \cite{AK12}. For five bodies, the author proved finiteness for all positive masses in \cite{Tom26}. Chen and Tong \cite{CT26} state the same theorem and give a different proof; Liu and Liu \cite{LL26} and Wu \cite{Wu26} state it as well.

For six bodies, Moczurad and Zgliczy\'nski counted the planar central configurations of equal masses with a computer-assisted proof \cite{MZ19}. The prevariety of Jensen and Leykin, computed for one choice of mass valuations, had recession cones that were not all pointed \cite[\S4.3]{JL25}. Chang and Chen \cite{CC23,CC24,CC25} mechanized the method of \cite{AK12} for six bodies. Their first algorithm reduces the problem to $117$ diagrams, their second excludes $31$ of them, and their third excludes one more at all positive masses and $61$ others outside explicit hypersurfaces of masses. They left $24$ diagrams unresolved, together with the question of a dominant polynomial bounded on all of them \cite[\S11, pp.~54--55]{CC23}. Aquino-Michaels \cite{AM26} then excluded four of the $24$ diagrams (numbers $52$, $63$, $65$ and $67$) for masses outside proper algebraic subsets, excluded diagram~$6$ on components that come from real configurations, and reduced the remaining question to $11$ diagrams. Our main result is the following.

\begin{theorem}\label{thm:main}
There is a nonzero polynomial $F\in\Z[m_1,\dots,m_6]$ with the following property. For every $m\in(\R_{>0})^6$ with $F(m)\ne0$, the planar six-body problem with masses $m$ has finitely many central configurations up to similarity.
\end{theorem}

The proof produces $F$ as a product of finitely many nonzero polynomials, most of which are known only to exist, so we do not compute $F$ and describe its zero set only in part. This zero set contains every mass vector at which the polynomial $P_{93}$ of Theorem~\ref{thm:d93} vanishes at the masses of three of the bodies, in particular every mass vector in which three masses are equal (Remark~\ref{rem:P98set}), and every mass vector in which one mass is the sum of two others (Remark~\ref{rem:BEsums}). Theorem~\ref{thm:main} says nothing about such masses, among them six equal masses.

Chen and Tong \cite[Cor.~1.2]{CT26b} also state finiteness for six bodies and all positive masses outside a proper algebraic subset. Their preprint is dated 16~October~2026, and version~1 of this paper 17~October~2026. Their proof uses the classification and the mass relations of Chang and Chen \cite{CC24,CC25}, together with computational certificates. Their exceptional set is the zero set of a product of $40$ nonzero polynomials in the masses, one for each class of diagrams that they do not exclude at all positive masses. We have not determined whether either exceptional set contains the other.

\subsection*{The method}
We use the framework of \cite{AK12} in the form of \cite{Tom26}. If there are infinitely many central configurations, the complex solutions of the normalized equations contain an irreducible curve $C$ on which the potential $U$ is a nonzero constant and some mutual distance is not constant. At each singular place $P$ at infinity of $C$ the exponents $x_{kl}(P)$ of the mutual distances form the \emph{type} $x(P)\in\Q^{15}$, and the types balance: $\sum_Pd_P\,x(P)=0$ with $d_P>0$, the sum running over the singular places, of which there is at least one. Summing the fifteen coordinates shows that some singular place has $\ell(x(P))=\sum_{k<l}x_{kl}(P)\le0$ (Corollary~\ref{cor:sum}), that is, the product $\Delta=\prod_{k<l}r_{kl}^2$ of the squared distances does not tend to zero there. It therefore suffices to show that at generic masses no singular place has $\ell(x(P))\le0$. This single inequality already disposes of eleven of the $24$ diagrams that Chang and Chen left open (Section~\ref{sec:exclusion}). The unit $\Delta$, or its inverse, is also used in \cite[Thms.~6.1 and~6.3]{AM26} and in the global argument of \cite[\S4]{CT26} for five bodies.

The exponents at a singular place are constrained by combinatorial data: the diagram of the place in the sense of \cite{AK12}, the way the six bodies and the centre of mass cluster, recorded by two ultrametric trees of the exponents, and the terms of least exponent in the equations of the bodies and in two identities for $U$. These data take one of finitely many values, the \emph{cells}, and each cell confines the exponents to a relatively open polyhedron. We enumerate the cells whose polyhedron meets the half-space $\ell\le0$, for every diagram allowed by the rules of \cite[\S3]{AK12} that we use (Sections~\ref{sec:diagrams} and~\ref{sec:cells}), and exclude all but $43$ of them at generic masses (Section~\ref{sec:exclusion}). In most of the excluded cells an identity has a single term of least exponent, which cannot happen at a place. In the others the leading coefficients satisfy equations that are inconsistent over the field of rational functions of the masses (in some cells after one mass is set to $1$), as Gr\"obner bases show, so the cell can occur only where a nonzero polynomial in the masses vanishes.

The $43$ remaining cells lie in seven diagrams, which we treat at the level of places (Sections~\ref{sec:ak50} and~\ref{sec:k4}). In five of them two clusters of bodies decouple at leading order, and the torque of one cluster, as in \cite[\S5.0]{AK12} and with a rewriting from \cite[\S8.6]{AK12} where needed, either excludes the diagram or gives a condition on the leading configurations of the clusters. These are complex central configurations of three or four bodies, or solutions of a related four-body system, and they are finite in number up to rotation at generic masses; the condition fails at one mass point and is therefore a nonzero polynomial condition on the masses. In the other two diagrams the cluster is a complete graph of $z$-strokes on four bodies, and its leading system must have a solution. For one diagram it is the system $E_4$ of complex equilibria of four bodies in both colours, whose mass condition Albouy and Kaloshin mention \cite[\S5.5]{AK12} and which Aquino-Michaels showed to have no solution outside a proper algebraic subset of masses, where he meets it as the core of diagrams $63$, $65$ and $67$ \cite[Thm.~5.6]{AM26}; for the two diagrams treated here he confined only the collinear case \cite[Rem.~5.7]{AM26}. As far as we know, the observation that $E_4$ is a leading system here is new, and for the other diagram the leading system is a new system $C_4$ of a four-body cluster with a centre. We show that neither system has a solution outside a proper algebraic subset of masses, for $E_4$ by hand, up to resultants of integer polynomials, and for $C_4$ by a certified computation at one mass point.

Every linear program found infeasible has a certificate of infeasibility checked in exact rational arithmetic, and each cell excluded by Gr\"obner bases also has an explicit identity with integer polynomials that gives the hypothesis of Lemma~\ref{lem:core}. Section~\ref{sec:verification} describes the computations, their checks and the formal proof in Lean~4 with Mathlib, which follows Sections~\ref{sec:setup}--\ref{sec:proof} with a few departures.

\subsection*{Organization}
Section~\ref{sec:setup} sets up the equations, the curves and their places, and proves the rules of \cite{AK12} at places. Sections~\ref{sec:diagrams}--\ref{sec:exclusion} enumerate the diagrams and the cells and exclude the cells at generic masses, Sections~\ref{sec:ak50} and~\ref{sec:k4} treat the seven diagrams, numbered $64$, $66$, $88$, $89$, $93$, $94$ and $98$ in \cite{CC23}, and Section~\ref{sec:proof} proves Theorem~\ref{thm:main}. Section~\ref{sec:hand} explains the exclusion of most cells by lemmas proved by hand, independently of the computations by which Section~\ref{sec:exclusion} excludes them. Theorem~\ref{thm:main} needs neither that section nor the treatment of diagrams $81$, $82$ and $90$ in Section~\ref{sec:ak50}, so a reader may skip both. Section~\ref{sec:verification} describes the verification.

\section{Curves of normalized central configurations and their places}\label{sec:setup}

In this section we set up the six-body versions of the definitions and lemmas of \cite[\S\S2--3]{Tom26}. Since their proofs there do not use the number of bodies, except where noted, we cite them. We use no result of \cite{AK12} as an input: the rules of \cite[\S3]{AK12} that we need are proved at places in Lemma~\ref{lem:rules}, and the arguments of \cite[\S\S5.0, 8.2, 8.6]{AK12} that we adapt will be proved in Sections~\ref{sec:ak50} and~\ref{sec:k4}. Throughout, $m=(m_1,\dots,m_6)$ and $M=m_1+\dots+m_6$. Pairs of bodies are written $kl$.

\subsection{The system and the slice}\label{ss:system}
Following \cite[p.~540]{AK12}, a \emph{normalized central configuration} is a solution $(x,y,\delta)\in\C^6\times\C^6\times\C^{15}$ of
\begin{equation}\label{eq:AK}
x_k=\sum_{l\ne k}m_l\,\delta_{kl}^{3}(x_k-x_l),\quad y_k=\sum_{l\ne k}m_l\,\delta_{kl}^{3}(y_k-y_l),\quad \delta_{kl}^{2}\big((x_k-x_l)^2+(y_k-y_l)^2\big)=1,\quad y_1=y_2,
\end{equation}
for $k\ne l$ in $\{1,\dots,6\}$, with $\delta_{kl}=\delta_{lk}$. For $m\in(\R_{>0})^6$, every central configuration with masses $m$ is similar, by an orientation-preserving similarity, to exactly two real normalized central configurations with positive $\delta_{kl}$ \cite[Lemma~2.1]{Tom26}. Hence finiteness of the solution set of \eqref{eq:AK} implies finiteness of the central configurations up to similarity.

We put $z=x+iy$, $w=x-iy$, $z_{kl}=z_k-z_l$, $w_{kl}=w_k-w_l$ and $r_{kl}^2=z_{kl}w_{kl}$. As in \cite[\S2.2]{Tom26}, the unknowns are $u=(u_1,\dots,u_5)$, $v=(v_1,\dots,v_5)$ and $p=(p_{kl})_{k<l}$, with $u_6=v_6=0$, $u_{kl}=u_k-u_l$, $v_{kl}=v_k-v_l$ and $p_{lk}=p_{kl}$. With $F_k(h)=h_k-\sum_{l\ne k}m_l\,p_{kl}^3(h_k-h_l)$, the $25$ \emph{defining polynomials} are
\[
D_{kl}=p_{kl}^2u_{kl}v_{kl}-1,\qquad Z_k=F_k(u)-F_6(u),\qquad W_k=F_k(v)-F_6(v)\qquad(k\le5).
\]
Let $X_m\subset\C^{25}$ be their zero set and $Y_m=X_m\cap\{u_1=1\}$, the \emph{slice}. On $X_m$ the functions $u_k$, $v_k$, $u_{kl}$, $v_{kl}$ and $p_{kl}$ vanish nowhere.

\begin{lemma}[{\cite[Lemma~2.2]{Tom26}}]\label{lem:slice}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The group $\C^*$ acts freely on $X_m$ by $s\cdot(u,v,p)=(su,s^{-1}v,p)$, the map $\C^*\times Y_m\to X_m$, $(s,y)\mapsto s\cdot y$, is an isomorphism, and \eqref{eq:AK} has exactly $2|Y_m|$ solutions.
\item For $t>0$ there is an isomorphism $Y_m\to Y_{tm}$ that multiplies the $p_{kl}$ by $t^{-1/3}$. Relabelling the bodies together with their masses, followed by a translation and a rotation, is an isomorphism $Y_m\to Y_{m'}$ for the permuted masses $m'$.
\end{enumerate}
\end{lemma}

On $X_m$ we put $z_k=u_k-F_6(u)$ and $w_k=v_k-F_6(v)$ $(k\le6)$. Then $z_k-z_l=u_{kl}$, $w_k-w_l=v_{kl}$, and the equations $D_{kl}=Z_k=W_k=0$ say that
\begin{equation}\label{eq:bodies}
z_k=\sum_{l\ne k}m_l\,Z_{kl},\qquad w_k=\sum_{l\ne k}m_l\,W_{kl},\qquad Z_{kl}=p_{kl}^3z_{kl},\quad W_{kl}=p_{kl}^3w_{kl}
\end{equation}
for $k=1,\dots,6$. These are the \emph{equations of the bodies}. Summing them with the weights $m_k$ gives $\sum_km_kz_k=\sum_km_kw_k=0$.

\begin{lemma}\label{lem:exchange}
The map $\iota(u,v,p)=(v/v_1,\,v_1u,\,p)$ is an involution of $Y_m$.
\end{lemma}

\begin{proof}
The defining polynomials are permuted by $(u,v,p)\mapsto(v,u,p)$, which fixes the $D_{kl}$ and exchanges $Z_k$ and $W_k$. Composing with the rotation by $s=v_1^{-1}$ of Lemma~\ref{lem:slice}(a) gives a point with $u_1=1$. Applying $\iota$ twice gives $(u,v,p)$ back, since $u_1=1$.
\end{proof}

Let
\[
U=\sum_{k<l}m_km_l\,p_{kl},\qquad I=\frac1M\sum_{k<l}m_km_l\,u_{kl}v_{kl}.
\]

\begin{lemma}[{\cite[Lemmas~2.3 and~2.4]{Tom26}}]\label{lem:U}
\begin{enumerate}[label=\textup{(\alph*)}]
\item On $X_m$, $U=\sum_km_kz_kw_k$, and $U=I$ if $M\ne0$.
\item If $M\ne0$, $U$ is constant on every irreducible component of $Y_m$.
\item For $m\in(\R_{>0})^6$, $U>0$ at the point of $Y_m$ given by a real central configuration.
\end{enumerate}
\end{lemma}

\begin{corollary}[{\cite[Corollary~2.5]{Tom26}}]\label{cor:curve}
Let $m\in(\R_{>0})^6$. If the planar six-body problem with masses $m$ has infinitely many central configurations up to similarity, then $Y_m$ contains an irreducible curve $C$ on which $U$ is a nonzero constant and some $r_{kl}^2$ is not constant.
\end{corollary}

The proof in \cite{Tom26} bounds the fibres of $(u,v,p)\mapsto(r_{kl}^2)_{k<l}$ on $Y_m$. For six bodies the bound is $2^{19}$ instead of $2^{13}$: on a fibre, $u_1=1$ determines $v_1$, each of $u_2,\dots,u_5$ is a root of a quadratic equation, and the fifteen $p_{kl}$ are determined up to sign. We call a curve as in Corollary~\ref{cor:curve} \emph{nontrivial}, and we write $E$ for the value of $U$ on it, so that $E\ne0$.

\subsection{Places, exponents and balancing}\label{ss:places}
Let $C\subseteq Y_m$ be an irreducible curve, $\bar C$ its smooth projective model, and $P$ a point of $\bar C$ not over $C$, a \emph{place at infinity}. We put
\[
\cZ=(z_1,\dots,z_6,Z_{12},\dots,Z_{56}),\qquad \cW=(w_1,\dots,w_6,W_{12},\dots,W_{56}).
\]
We call $z$ and $w$ the two \emph{colours}. A function on $C$ is of \emph{$z$-type} if the rotation $s\cdot$ multiplies it by $s$ (as $u_{kl}$, $z_k$, $z_{kl}$, $Z_{kl}$), of \emph{$w$-type} if it multiplies it by $s^{-1}$, and \emph{neutral} if it is invariant (as $p_{kl}$, $r_{kl}^2$). With $\nu=\val_P$ and $\nu$ of a vector the minimum over its components, the place is \emph{singular} if $\nu(\cZ)+\nu(\cW)<0$. Then we put $d=-\frac12(\nu(\cZ)+\nu(\cW))>0$, $\gamma=\frac12(\nu(\cW)-\nu(\cZ))$, and define the \emph{exponent}
\[
e(f)=\tfrac2d\big(\nu(f)+\gamma\big),\qquad e(f)=\tfrac2d\big(\nu(f)-\gamma\big),\qquad e(f)=\tfrac2d\,\nu(f)
\]
of a function $f$ of $z$-type, $w$-type or neutral type, with $e(f)=+\infty$ if $f$ vanishes identically on $C$.

\begin{lemma}[{\cite[\S3.1 and Lemma~3.1]{Tom26}}]\label{lem:place}
Let $P$ be a singular place. Every component of $\cZ$ and of $\cW$ has exponent at least $-2$, and each of the two vectors has a component of exponent $-2$. Let $t$ be a local parameter at $P$ and $\vartheta^2=t$. After the point of $C$ near $P$ is rotated by $s=\vartheta^{2\gamma}$, every function $f$ of the three kinds that does not vanish identically on $C$ becomes $f=\vartheta^{d\,e(f)}y_f(\vartheta)$ with $y_f\in\C\{\vartheta\}$, $y_f(0)\ne0$ and $d\,e(f)\in\Z$.
\end{lemma}

For a function $f$ of one of the three kinds and a number $e\le e(f)$ we write $\lc fe$ for the coefficient of $\vartheta^{de}$ in this expansion. Thus $\lc f{e(f)}=y_f(0)\ne0$, $\lc fe=0$ for $e<e(f)$, $\lc{fg}{e+e'}=\lc fe\lc g{e'}$ and $\lc{f+g}e=\lc fe+\lc ge$. We write
\[
a_k=e(z_k),\quad b_k=e(w_k),\quad \zeta_{kl}=e(z_{kl}),\quad \omega_{kl}=e(w_{kl}),\quad x_{kl}=\tfrac12(\zeta_{kl}+\omega_{kl}).
\]
Then $e(p_{kl})=-x_{kl}$, $e(Z_{kl})=-\frac12(\zeta_{kl}+3\omega_{kl})$, $e(W_{kl})=-\frac12(3\zeta_{kl}+\omega_{kl})$ and $\zeta_{kl}\ge\min(a_k,a_l)$, with equality if $a_k\ne a_l$. The body $k$ is \emph{$z$-circled} if $a_k=-2$, and $kl$ is a \emph{$z$-stroke} if $e(Z_{kl})=-2$, and likewise for $w$. The vector $x(P)=(x_{kl})_{k<l}\in\Q^{15}$ is the \emph{type} of $P$.

\begin{lemma}[{\cite[\S2.4 and (3.1)]{Tom26}}]\label{lem:balance}
Let $C$ be a nontrivial curve. Then $C$ has at least one singular place, and
\begin{equation}\label{eq:balx}
\sum_{P\ \mathrm{singular}}d_P\,x(P)=0 .
\end{equation}
\end{lemma}

The proof uses that the $p_{kl}$ are units on $C$, so that their divisors have degree zero, and that $\nu(p_{kl})=0$ at a place that is not singular. We write $\ell(x)=\sum_{k<l}x_{kl}$.

\begin{corollary}\label{cor:sum}
Let $C$ be a nontrivial curve. Some singular place $P$ of $C$ has $\ell(x(P))\le0$.
\end{corollary}

\begin{proof}
Apply $\ell$ to \eqref{eq:balx}. Since all $d_P$ are positive and there is a singular place, the values $\ell(x(P))$ cannot all be positive.
\end{proof}

Since $x_{kl}=\nu(r_{kl}^2)/d$, we have $\ell(x(P))=\nu(\Delta)/d$ for the unit $\Delta=\prod_{k<l}r_{kl}^2$ of $C$, so Corollary~\ref{cor:sum} says that $\Delta$ does not tend to zero at some singular place.

\begin{lemma}[{\cite[Lemma~3.2]{Tom26}}]\label{lem:orders}
At a singular place, for every pair $kl$:
\begin{enumerate}[label=\textup{(O\arabic*)}]
\item $\zeta_{kl},\omega_{kl}\ge-2$, $\zeta_{kl}+3\omega_{kl}\le4$ and $3\zeta_{kl}+\omega_{kl}\le4$. Hence $\zeta_{kl},\omega_{kl}\le2$ and $-2\le x_{kl}\le1$.
\item $kl$ is a $z$-stroke if and only if $\zeta_{kl}+3\omega_{kl}=4$, and a $w$-stroke if and only if $3\zeta_{kl}+\omega_{kl}=4$.
\item On a $z$-stroke, $\zeta_{kl}=3x_{kl}-2$, $\omega_{kl}=2-x_{kl}$ and $0\le x_{kl}\le1$. On a $w$-stroke, $\omega_{kl}=3x_{kl}-2$ and $\zeta_{kl}=2-x_{kl}$.
\item $x_{kl}=1$ if and only if $kl$ is both a $z$-stroke and a $w$-stroke \textup{(}a \emph{$zw$-edge}\textup{)}.
\item In every triangle $klj$ the minimum of $\zeta_{kl},\zeta_{lj},\zeta_{jk}$ is attained at least twice, and the same holds for $\omega$.
\item If $k$ is $z$-circled and $l$ is not, then $\zeta_{kl}=-2$. If $\zeta_{kl}=2$, then $\omega_{kl}=-2$ and $kl$ is a $w$-stroke.
\end{enumerate}
The same holds with $z$ and $w$ exchanged.
\end{lemma}

In \cite[\S3]{Tom26} the masses are positive and the curve is nontrivial, but the proofs of Lemmas~\ref{lem:place} and~\ref{lem:orders} use neither assumption. We will use the two lemmas for every $m$ and every irreducible curve $C\subseteq Y_m$.

\begin{lemma}\label{lem:symm}
Let $P$ be a singular place of a curve $C\subseteq Y_m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A relabelling of the bodies as in Lemma~\ref{lem:slice}\textup{(b)} maps $C$ to a curve in $Y_{m'}$ and $P$ to a singular place whose exponents, circles and strokes are those of $P$, relabelled.
\item The involution $\iota$ of Lemma~\ref{lem:exchange} maps $C$ to a curve in $Y_m$ and $P$ to a singular place at which $a_k,b_k,\zeta_{kl},\omega_{kl}$ are the values $b_k,a_k,\omega_{kl},\zeta_{kl}$ at $P$. The type is unchanged.
\end{enumerate}
Both maps preserve $U$ and permute the functions $r_{kl}^2$, so they map nontrivial curves to nontrivial curves.
\end{lemma}

\begin{proof}
(a) The relabelling multiplies $\cZ$ and $\cW$ by $s$ and $s^{-1}$ for a function $s$ and permutes their components, and it preserves the $p_{kl}$ up to the permutation. (b) Since $F_6$ is linear, $z_k\circ\iota=w_k/v_1$ and $w_k\circ\iota=v_1z_k$, so $\cZ\circ\iota=v_1^{-1}\cW$ and $\cW\circ\iota=v_1\cZ$, while the $p_{kl}$ are unchanged. At the image place the numbers $d$ and $\gamma$ become $d$ and $\nu(v_1)-\gamma$. So the exponent of $z_k$ there is $\frac2d(\nu(w_k)-\nu(v_1)+\nu(v_1)-\gamma)=e(w_k)$, and likewise for the other functions.
\end{proof}

\subsection{Identities}\label{ss:identities}
The following identities hold on $X_m$. On a nontrivial curve $C$ we also have $U=E$. For a set $J$ of bodies, $J^c$ is its complement.
\begin{itemize}
\item \emph{Subset sums}: $\sum_{k\in J}m_kz_k=\sum_{k\in J,\,l\in J^c}m_km_l\,Z_{kl}$, and the same in $w$. For $J=\{k\}$ this is the equation of the body $k$.
\item \emph{Torques}: $T_J:=\sum_{k\in J,\,l\in J^c}m_km_l\,p_{kl}^3(z_kw_l-z_lw_k)=0$.
\item \emph{Partial virials}: $\sum_{k\in J}m_kz_kw_k-\sum_{k<l\in J}m_km_lp_{kl}-\frac12\sum_{k\in J,\,l\in J^c}m_km_lp_{kl}^3(w_kz_{kl}+z_kw_{kl})=0$.
\item \emph{Differences}: $z_{kl}=\sum_{j\ne k}m_jZ_{kj}-\sum_{j\ne l}m_jZ_{lj}$, and the same in $w$.
\item $U=\sum_km_kz_kw_k$, \ $\sum_{k<l}m_km_l\,z_{kl}w_{kl}=MU$, \ $p_{kl}^2z_{kl}w_{kl}=1$.
\end{itemize}

The subset sums and the differences follow from \eqref{eq:bodies}, since the terms of pairs inside $J$ cancel. For the torques, $w_k$ times the $z$-equation of $k$ minus $z_k$ times its $w$-equation gives $\sum_{l\ne k}m_lp_{kl}^3(z_kw_l-z_lw_k)=0$. Multiplying by $m_k$ and summing over $k\in J$, the pairs inside $J$ cancel because $p_{kl}^3(z_kw_l-z_lw_k)$ is antisymmetric. For the partial virials, the half sum of $w_k$ times the $z$-equation of $k$ and $z_k$ times its $w$-equation gives $m_kz_kw_k=\frac12\sum_{l\ne k}m_km_lp_{kl}^3(w_kz_{kl}+z_kw_{kl})$, and the pairs inside $J$ contribute $m_km_lp_{kl}^3z_{kl}w_{kl}=m_km_lp_{kl}$. The last line is Lemma~\ref{lem:U}(a) and the equations $D_{kl}=0$. For $J=\{1,\dots,6\}$ the partial virial is $\sum_km_kz_kw_k=U$. The torque identity is the constraint of \cite[\S5.0]{AK12} on the external forces of a set of bodies.

Each identity is a sum $\sum_ic_ig_i=0$ in which the $c_i$ are nonzero polynomials in the masses (or the constant $E$) and each $g_i$ is a product of the functions $z_k,w_k,z_{kl},w_{kl},p_{kl}$, and all $g_i$ are multiplied by the same power of $s$ under the rotation. At a singular place the exponent of $g_i$ is the sum of the exponents of its factors. We omit the terms with a factor that vanishes identically on $C$. Only $z_k$ and $w_k$ can do so.

\begin{lemma}\label{lem:initial}
Let $C\subseteq Y_m$ be an irreducible curve and $\sum_ic_ig_i=0$ an identity on $C$ in which the $c_i$ are nonzero complex numbers, each $g_i$ is a product of functions $z_k,w_k,z_{kl},w_{kl},p_{kl}$ that do not vanish identically on $C$ \textup{(}possibly the empty product $1$\textup{)}, and all $g_i$ are multiplied by the same power of $s$ under the rotation. Then at every singular place the least exponent $e_0$ of the terms is attained by at least two terms, and $\sum_{e(g_i)=e_0}c_i\lc{g_i}{e_0}=0$, where $\lc{g_i}{e_0}$ is the product of the leading coefficients of the factors of $g_i$.
\end{lemma}

Examples are the identities above at masses with $c_i(m)\ne0$ for all $i$, and, if $M\ne0$, the identity $U-c=0$, where $c$ is the constant value of $U$ on $C$ (Lemma~\ref{lem:U}(b)); if $c=0$, this identity has no constant term.

\begin{proof}
By Lemma~\ref{lem:place} each term is $\vartheta^{d\,e(g_i)}$ times a unit, after the common rotation. The coefficient of $\vartheta^{de_0}$ of the sum is the displayed sum, which vanishes. A single term of least exponent would make it nonzero.
\end{proof}

We call $\sum_{e(g_i)=e_0}c_i\lc{g_i}{e_0}$ the \emph{initial form} of the identity at the place.

\subsection{Diagrams and the rules of Albouy and Kaloshin}\label{ss:rules}
The \emph{diagram} of a singular place consists of the $z$-strokes, the $w$-strokes and the $z$- and $w$-circled bodies. A pair is an \emph{edge} if it is a stroke of some colour, and its \emph{kind} is then $z$, $w$ or $zw$. The \emph{$z$-component} of a body is its connected component in the graph of the $z$-strokes. The following rules are the exponent forms of rules of \cite[\S3]{AK12}, which are stated there for any number of bodies whose masses have no vanishing partial sum.

\begin{lemma}\label{lem:rules}
Let $m\in(\R_{>0})^6$ and let $P$ be a singular place of an irreducible curve $C\subseteq Y_m$. The diagram of $P$ satisfies the following rules, and the same rules with $z$ and $w$ exchanged.
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item There is a $z$-stroke.
\item If $ab$ and $bc$ are $zw$-edges, then $ac$ is a $zw$-edge.
\item The three edges of a triangle of edges have the same kind, equal $\zeta$ and equal $\omega$.
\item From each $zw$-edge $ab$ another $z$-stroke leaves $a$ or $b$.
\item The number of $zw$-edges is not $1$.
\item If $ab$, $bc$, $cd$ and $da$ are edges, then $ab$ and $cd$ have equal $\zeta$, equal $\omega$ and the same kind, and so have $bc$ and $da$.
\end{enumerate}
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item A body without a $z$-stroke is not $z$-circled, and a body with exactly one $z$-stroke is $z$-circled.
\item No $w$-stroke joins a $z$-circled body to a body that is not $z$-circled.
\item If $k$ is $z$-circled, some $z$-circled body of the $z$-component of $k$ lies outside the $w$-component of $k$.
\item If $k$ and $j$ are $z$-circled, $l$ is not, and $kl$ and $lj$ are $z$-strokes, then $kj$ is a $z$-stroke.
\end{enumerate}
\end{lemma}

The rules correspond to Rule~1a (E1, C1), the circling method based on Rule~1b and Estimate~2 (C2), Rule~1d (C3), the corollary of Rule~2c together with Rule~2e (C4), Rules~2b, 2e, 2a (E2, E3, E4), the corollary of Rule~2h (E5) and a strengthening of Rule~2g (E6) of \cite{AK12}. Rule~(C3) implies that a $z$-component never contains exactly one $z$-circled body. Besides $m_k\ne0$, only (E4), (C3) and (E5) use the positivity of the masses. They use it through the nonvanishing of partial sums, and (E5) through $M\ne0$ in Lemma~\ref{lem:U}(b). Only (E5) uses $U$, through its constancy on $C$.

\begin{proof}
On a $z$-stroke that is not a $zw$-edge, $\zeta=3x-2<1<\omega$; on a $w$-stroke that is not a $zw$-edge, $\omega<1<\zeta$; on a $zw$-edge, $\zeta=\omega=1$ (Lemma~\ref{lem:orders}). So the kind of an edge is determined by $\zeta$, and on edges $\omega=f(\zeta)$ for the strictly decreasing function $f(\zeta)=(4-\zeta)/3$ $(\zeta\le1)$, $f(\zeta)=4-3\zeta$ $(\zeta\ge1)$.

(C1) The terms of exponent $-2$ in the equation $z_k=\sum_lm_lZ_{kl}$ are $z_k$ if $k$ is circled and $Z_{kl}$ for the $z$-strokes $kl$. By Lemma~\ref{lem:initial} there cannot be exactly one such term. (E1) Some component of $\cZ$ has exponent $-2$ (Lemma~\ref{lem:place}). If it is $z_k$, (C1) gives a $z$-stroke at $k$.

(C2) On a $w$-stroke $kl$, $\zeta_{kl}=2-x_{kl}\ge1>-2$, so by (O6) the bodies $k$ and $l$ are both $z$-circled or both not.

(E2) On $zw$-edges $\zeta=\omega=1$, so (O5) gives $\zeta_{ac},\omega_{ac}\ge1$. Hence $x_{ac}=1$, and $ac$ is a $zw$-edge by (O4).

(E3) Let $\zeta_1=\zeta_2\le\zeta_3$ be the values of $\zeta$ on the three edges, ordered by (O5). If $\zeta_1>1$, all three edges are $w$-edges. If $\zeta_1=1$, the first two are $zw$-edges, and so is the third by (E2). If $\zeta_1<1$, the first two are $z$-edges with $\omega_1=\omega_2=f(\zeta_1)>1$; if the third were not a $z$-edge, $\omega_3\le1$ would be the unique minimum of $\omega$, contradicting (O5). In each case the three edges have the same kind. Then $\omega=f(\zeta)$ and (O5) for $\omega$ give $\zeta_3=\zeta_1$, hence equal $\omega$.

(E4) Suppose no other $z$-stroke leaves $a$ or $b$. Since $\zeta_{ab}=1>-2$, the bodies $a$ and $b$ are both $z$-circled or both not (O6), and $\lc{z_a}{-2}=\lc{z_b}{-2}$. If they are circled, the subset sum for $J=\{a,b\}$ has the terms $m_az_a,m_bz_b$ of exponent $-2$ and all other terms of larger exponent, so $(m_a+m_b)\lc{z_a}{-2}=0$ by Lemma~\ref{lem:initial}, a contradiction. If they are not circled, $m_bZ_{ab}$ is the only term of exponent $-2$ in the equation of $a$, contradicting (C1).

(E5) Let $c$ be the constant value of $U$ on $C$. The terms $m_km_lp_{kl}$ of $U-c=0$ have exponents $-x_{kl}\ge-1$, with equality exactly at the $zw$-edges (O4). A single $zw$-edge would give a single term of least exponent, contradicting Lemma~\ref{lem:initial}.

(E6) The identity $z_{ab}+z_{bc}+z_{cd}+z_{da}=0$ shows that the minimum of $\zeta$ over the four edges is attained at least twice, and the same identity in $w$, with $\omega=f(\zeta)$, shows that the maximum of $\zeta$ is attained at least twice. If the four values are not all equal, two edges carry the minimum $\alpha$ and the other two the maximum $\beta>\alpha$. Suppose $ab$ and $bc$ carry $\alpha$. Then (O5) in the triangles $acd$ and $abc$ gives $\zeta_{ac}\ge\beta$ and $\omega_{ac}\ge f(\alpha)$. If $\alpha<1$, then $\zeta_{ac}+3\omega_{ac}\ge\beta+4-\alpha>4$; if $\alpha\ge1$, then $3\zeta_{ac}+\omega_{ac}\ge3\beta+4-3\alpha>4$. Both contradict (O1). So opposite edges carry equal values of $\zeta$, hence of $\omega$, and have the same kind.

(C3) Let $K$ be the $z$-component of $k$ and $L$ its $w$-component. The subset sum for $K$ has the terms $m_jz_j$, $j\in K$, of exponent $-2$ exactly when $j$ is circled, and its other terms are $m_jm_iZ_{ji}$ with $j\in K$, $i\notin K$, which are not $z$-strokes and have exponent greater than $-2$. So $\sum_jm_j\lc{z_j}{-2}=0$ over the circled $j\in K$. On a $w$-stroke $\zeta\ge1>-2$, so all bodies of $L$ have the same coefficient $\lc{z_j}{-2}$, which is $\lc{z_k}{-2}\ne0$. If all circled bodies of $K$ were in $L$, the sum would be $\lc{z_k}{-2}$ times a nonempty partial sum of masses, which is not zero.

(C4) By (O6), $\zeta_{kl}=\zeta_{lj}=-2$, so $x=0$ and $\omega_{kl}=\omega_{lj}=2$ (O3). By (O5), $\omega_{kj}\ge2$, hence $\omega_{kj}=2$, and (O1) gives $\zeta_{kj}\le-2$. So $\zeta_{kj}+3\omega_{kj}=4$, and $kj$ is a $z$-stroke by (O2).
\end{proof}

If all six pairs of a set of four bodies are edges, (E3) applied to its four triangles shows that the six pairs have the same kind, equal $\zeta$ and equal $\omega$. This is the conclusion of Rule~2f of \cite{AK12} for $p=4$, under the stronger hypothesis that all six pairs are edges.

\section{The diagrams of six bodies}\label{sec:diagrams}

A \emph{labelled diagram} on six bodies assigns to each pair one of the kinds none, $z$, $w$, $zw$, and to each body a $z$-circle or not and a $w$-circle or not. The symmetric group $S_6$ acts by relabelling, and the exchange of the colours acts by exchanging the kinds $z$ and $w$ and the two sets of circles. By Lemma~\ref{lem:symm}, the diagram of the image of a singular place under a relabelling or under $\iota$ is the image of its diagram, so the rules of Lemma~\ref{lem:rules} are invariant under both actions. From now on we mark with $\dagger$ the statements whose own proof includes a computation. Statements that only cite them are not marked.

\begin{proposition}\cert\label{prop:enum}
Exactly $82{,}712$ labelled diagrams on six bodies satisfy the combinatorial parts of the rules \textup{(E1)--(E6)} and \textup{(C1)--(C4)} of Lemma~\ref{lem:rules} in both colours. Up to relabelling and exchange of the colours they form $191$ classes.
\end{proposition}

Here the combinatorial parts are the rules themselves, except that (E3) and (E6) are reduced to their statements on the kinds of the edges, since a diagram does not record $\zeta$ and $\omega$.

\begin{proof}
A depth-first search assigns kinds to the fifteen pairs. It checks (E2), (E3) and (E6), as conditions on the kinds, as soon as a triangle or a cycle of four pairs is complete. These checks leave $932{,}677$ assignments. At the leaves it checks (E1), (E4) and (E5), and then enumerates the circles of each colour allowed by (C1) and tests (C2)--(C4). Every labelled diagram that satisfies the rules is a leaf of the search. The classes are the orbits of the $1440$ symmetries.
\end{proof}

The program passes three checks. For four bodies it finds $41$ labelled diagrams in $5$ classes, the five four-body diagrams of \cite[\S4, Fig.~8]{AK12}. For five bodies it finds $1376$ labelled diagrams in $24$ classes. This is the count of the search checked in the Lean kernel in \cite[\S12.4]{Tom26} and described in \cite[\S4.3]{Tom26L}, and its classes are the sixteen diagrams of \cite[Fig.~11]{AK12} and eight others. For six bodies, the $117$ diagrams of Chang and Chen \cite[Figs.~3--6]{CC23} satisfy our rules and lie in $117$ distinct classes of our $191$. Each of the other $74$ classes violates one of the further rules of \cite[\S3]{CC23} or the following consequence of (E3) and (O6): a triangle of strokes of one colour does not have exactly one circled vertex of that colour. Indeed, if $k$ is the only $z$-circled vertex of a triangle $klj$ of $z$-strokes, then $\zeta_{kl}=-2$ by (O6), so $\zeta_{lj}=-2$ by (E3), contradicting $\zeta_{lj}\ge\min(a_l,a_j)>-2$. Eight of the $74$ classes violate only this rule. We do not need these rules, because Section~\ref{sec:cells} treats all $191$ classes.

We refer to a diagram by its number in \cite[Figs.~3--6]{CC23} when it has one, with the labelling of the bodies used there. Table~\ref{tab:ten} and Figure~\ref{fig:ten} show the ten diagrams of Sections~\ref{sec:ak50} and~\ref{sec:k4}. None of them has a $zw$-edge.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rllll@{}}
\toprule
diagram & $z$-strokes & $z$-circles & $w$-strokes & $w$-circles\\
\midrule
64 & all pairs of $\{3,4,5,6\}$ & none & $12$ & $1,2$\\
66 & all pairs of $\{3,4,5,6\}$ & none & $12$, $16$, $26$ & $1,2$\\
81 & $56$ & $5,6$ & $34$ & $3,4$\\
82 & $56$ & $5,6$ & $23$, $24$, $34$ & $3,4$\\
88 & $56$ & $5,6$ & all pairs of $\{1,2,3,4\}$ & $1,2,3,4$\\
89 & $45$, $46$, $56$ & $5,6$ & $23$, $24$, $34$ & $2,3$\\
90 & $45$, $46$, $56$ & $5,6$ & $12$, $13$, $23$ & $2,3$\\
93 & $45$, $46$, $56$ & $5,6$ & $12$, $13$, $23$ & $1,2,3$\\
94 & $45$, $46$, $56$ & $5,6$ & all pairs of $\{1,2,3,4\}$ & $1,2,3$\\
98 & $45$, $46$, $56$ & $4,5,6$ & $12$, $13$, $23$ & $1,2,3$\\
\bottomrule
\end{tabular}
\caption{The diagrams treated in Sections~\ref{sec:ak50} and~\ref{sec:k4}, numbered and labelled as in \cite[Figs.~5, 6]{CC23}.}\label{tab:ten}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.72]
\newcommand{\dg}[6]{%
  \begin{scope}[shift={#1}]
    \foreach \k in {1,...,6} {\coordinate (v\k) at ({60*(\k-1)}:1);}
    \foreach \a/\b in {#2} {\draw[thick] (v\a)--(v\b);}
    \foreach \a/\b in {#3} {\draw[thick,dashed] (v\a)--(v\b);}
    \foreach \k in {#4} {\draw (v\k) circle (0.17);}
    \foreach \k in {#5} {\draw[densely dotted,thick] (v\k) circle (0.29);}
    \foreach \k in {1,...,6} {\fill (v\k) circle (0.05); \node[font=\tiny] at ({60*(\k-1)}:1.55) {\k};}
    \node[font=\small] at (0,-1.95) {#6};
  \end{scope}}
\dg{(0,0)}{3/4,3/5,3/6,4/5,4/6,5/6}{1/2}{}{1,2}{64}
\dg{(4.3,0)}{3/4,3/5,3/6,4/5,4/6,5/6}{1/2,1/6,2/6}{}{1,2}{66}
\dg{(8.6,0)}{5/6}{3/4}{5,6}{3,4}{81}
\dg{(12.9,0)}{5/6}{2/3,2/4,3/4}{5,6}{3,4}{82}
\dg{(17.2,0)}{5/6}{1/2,1/3,1/4,2/3,2/4,3/4}{5,6}{1,2,3,4}{88}
\dg{(0,-4.5)}{4/5,4/6,5/6}{2/3,2/4,3/4}{5,6}{2,3}{89}
\dg{(4.3,-4.5)}{4/5,4/6,5/6}{1/2,1/3,2/3}{5,6}{2,3}{90}
\dg{(8.6,-4.5)}{4/5,4/6,5/6}{1/2,1/3,2/3}{5,6}{1,2,3}{93}
\dg{(12.9,-4.5)}{4/5,4/6,5/6}{1/2,1/3,1/4,2/3,2/4,3/4}{5,6}{1,2,3}{94}
\dg{(17.2,-4.5)}{4/5,4/6,5/6}{1/2,1/3,2/3}{4,5,6}{1,2,3}{98}
\end{tikzpicture}
\caption{The diagrams of Table~\ref{tab:ten}: $z$-strokes solid, $w$-strokes dashed, $z$-circles solid, $w$-circles dotted.}\label{fig:ten}
\end{figure}

\section{Cells of exponents}\label{sec:cells}

In this section we describe the exponents at a singular place with a given diagram by finitely many cells, and we enumerate the cells on which $\ell(x)\le0$ is possible. Throughout, $m\in(\R_{>0})^6$, $C\subseteq Y_m$ is a nontrivial curve and $P$ is a singular place of $C$.

\subsection{Trees}\label{ss:trees}
Let $O$ be a further point with $z_O=w_O=0$, the centre of mass, and let $B=\{1,\dots,6,O\}$. For $p\ne q$ in $B$ the exponent $e(z_p-z_q)$ is finite unless $\{p,q\}=\{k,O\}$ for a body $k$ with $z_k\equiv0$ on $C$. At most one body has this property, since $z_k-z_l$ vanishes nowhere on $X_m$.

\begin{definition}\label{def:tree}
A \emph{tree} is a rooted tree whose leaves carry the points of $B$, one point on each leaf, except that the leaf of $O$ may carry one body as well. Every internal node has at least two children and a rational \emph{height}, and the height of an internal node is smaller than the heights of its internal children. For points $p,q$ on different leaves, $h(p,q)$ is the height of the lowest common ancestor of their leaves. For points on the same leaf, $h(p,q)=+\infty$.
\end{definition}

\begin{lemma}\label{lem:tree}
There is a unique tree $T_z$ with $e(z_p-z_q)=h(p,q)$ for all $p\ne q$ in $B$, and likewise a tree $T_w$ for $w$. For each internal node $v$ of $T_z$ with children $c_0,\dots,c_r$ there are pairwise distinct numbers $X_{v,c_0}=0,X_{v,c_1},\dots,X_{v,c_r}\in\C$ such that
\[
\lc{z_p-z_q}{h_v}=X_{v,c(p)}-X_{v,c(q)}
\]
for all points $p$, $q$ below $v$ in different children $c(p)$, $c(q)$ of $v$, where $h_v$ is the height of $v$.
\end{lemma}

\begin{proof}
On functions of $z$-type, $e$ is an increasing affine function of the valuation. Hence $e(z_p-z_r)\ge\min(e(z_p-z_q),e(z_q-z_r))$ for all $p,q,r\in B$, so $-e(z_p-z_q)$ is an ultrametric on the set of leaves, with the convention above for a body at $O$. The closed balls of a finite ultrametric space form a hierarchy, and the tree is the tree of this hierarchy. Its internal nodes are the balls with at least two leaves, and the height of such a ball is the least exponent $e(z_p-z_q)$ of two of its points. This tree is the only one with the stated property. For the second statement, fix a point $o$ below $c_0$ and put $X_{v,c(p)}=\lc{z_p-z_o}{h_v}$ for $p$ below $v$. This depends only on the child $c(p)$, since points below one child have differences of exponent larger than $h_v$, and it is $0$ for $c(p)=c_0$. For $p$, $q$ in different children, $z_p-z_q$ has exponent exactly $h_v$, so the difference $X_{v,c(p)}-X_{v,c(q)}$ is nonzero.
\end{proof}

We call the $X_{v,c}$ and the analogous $Y_{v,c}$ of $T_w$ the \emph{node coordinates}. The exponents at $P$ are read off the trees: $a_k=h_z(k,O)$, $\zeta_{kl}=h_z(k,l)$, and likewise $b_k$ and $\omega_{kl}$ from $T_w$.

\begin{lemma}\label{lem:constraints}
The trees of $P$ satisfy the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The root heights are at least $-2$. For each pair $kl$, $\zeta_{kl}+3\omega_{kl}\le4$, with equality if and only if $kl$ is a $z$-stroke, and $3\zeta_{kl}+\omega_{kl}\le4$, with equality if and only if $kl$ is a $w$-stroke. A body $k$ has $a_k=-2$ if and only if it is $z$-circled, and $b_k=-2$ if and only if it is $w$-circled.
\item The root of each tree has at least three children.
\item In each of the twelve equations of the bodies and in each of the identities $U=E$ and $\sum_{k<l}m_km_lz_{kl}w_{kl}=ME$, the least exponent of the terms is attained by at least two terms.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Lemma~\ref{lem:place}, (O1), (O2) and the definitions, since the root height is an exponent of a position or of a separation. (b) Let $r$ be the root of $T_z$ and $c_O$ its child containing $O$. A body below another child $c$ has $a_k=h_r$ and $\lc{z_k}{h_r}=X_{r,c}-X_{r,c_O}$ (Lemma~\ref{lem:tree}), and a body below $c_O$ has $a_k>h_r$. The coefficient of exponent $h_r$ in $\sum_km_kz_k=0$ is therefore $\sum_{c\ne c_O}(X_{r,c}-X_{r,c_O})M_c$, where $M_c$ is the sum of the masses below $c$. If $r$ had only the two children $c_O$ and $c$, this would be $(X_{r,c}-X_{r,c_O})M_c\ne0$. The same holds for $T_w$. (c) is Lemma~\ref{lem:initial}, since the $m_k$, $E$ and $M$ are nonzero.
\end{proof}

Note that condition (c) for the second identity contains \cite[Lemma~3.3]{Tom26}: if all $x_{kl}$ were positive, the constant term $ME$ would be the only term of least exponent.

\subsection{Cells}\label{ss:celldef}
The equations of the bodies, $U=E$ and $\sum_{k<l}m_km_lz_{kl}w_{kl}=ME$ are the fourteen \emph{base identities}. Their terms are $z_k$ (omitted if $k$ shares the leaf of $O$) and $m_lZ_{kl}$ in the $z$-equation of $k$, likewise in $w$, the constant and the $m_km_lp_{kl}$ in $U=E$, and the constant and the $m_km_lz_{kl}w_{kl}$ in the last identity. Their exponents are linear forms in the heights.

\begin{definition}\label{def:cell}
Let $D$ be a labelled diagram. A \emph{cell} of $D$ consists of a pair of trees without heights satisfying Lemma~\ref{lem:constraints}(b), and of a set of at least two terms for each base identity, its \emph{argmin set}, such that the following set $\Pi$ of height vectors is not empty: the heights increase strictly along the trees, they satisfy Lemma~\ref{lem:constraints}(a) for $D$, and in each base identity the terms of the argmin set have equal exponents and all other terms have larger exponents. The cell is \emph{nonpositive} if $\ell(x)\le0$ at some point of $\Pi$.
\end{definition}

The set $\Pi$ is a relatively open polyhedron. By Lemma~\ref{lem:constraints}, the trees of $P$ and the sets of terms of least exponent at $P$ form a cell of the diagram of $P$, and the heights of $P$ lie in its set $\Pi$. We then say that $P$ \emph{lies in} this cell. When the diagram forces terms of exponent $-2$ in a base identity (a circle or a stroke in an equation of a body), the argmin set consists of these terms, by (O1). If the diagram has $zw$-edges, the argmin set of $U=E$ consists of their terms, of exponent $-1$, by (O1) and (O4). The relabellings and $\iota$ act on the cells of all diagrams compatibly with Lemma~\ref{lem:symm}, so it suffices to enumerate the cells of one representative of each class.

\begin{proposition}\cert\label{prop:cells}
The enumeration below lists $91{,}273$ cells of the representatives of the $191$ classes of Proposition~\ref{prop:enum}, in $69$ classes. Every nonpositive cell of a representative is in the list.
\end{proposition}

\begin{proof}
The program starts from the trees with the single leaf $O$ and inserts the bodies one at a time into both trees, in all ways: below an internal node, by subdividing an edge, as a new root, or on the leaf of $O$. It discards a pair of partial trees if the linear conditions among the points inserted so far are infeasible together with the relaxation of $\ell(x)\le0$ in which each pair not yet inserted contributes its least possible value of $x$: $-2$ in general, $0$ on a stroke and $1$ on a $zw$-edge (Lemma~\ref{lem:orders}). Restricting two trees to fewer points gives partial trees visited by the search, so no pair of trees is lost. Each tree arises exactly once: without pruning, the insertions produce $55{,}720$ distinct trees, the $39{,}208$ trees with seven leaves and the $16{,}512$ trees with a body on the leaf of $O$. For complete pairs satisfying Lemma~\ref{lem:constraints}(b) it chooses the argmin sets one base identity at a time and discards infeasible choices. Apart from linear programs, the search discards a pair or a choice for only four reasons: the root of a complete tree has two children (Lemma~\ref{lem:constraints}(b)), a body circled in the colour of a tree shares the leaf of $O$ in that tree, a base identity has a single forced term of least exponent, or fewer than two terms remain for an argmin set. Every infeasibility is certified by Lemma~\ref{lem:farkas} below. Feasibility is decided by the floating-point solver without a certificate (see Section~\ref{sec:verification}). The search for each class ran in $384$ parts. Each part repeats the insertions of the first two bodies, and a counter over the insertions of the third body assigns each of them to one part. This division is consistent because all parts reach the same decisions on the first two insertions: the discarded pairs are certified in every part, and each kept pair was confirmed by an exact rational solution of its conditions. So every node of the search lies in some part.
\end{proof}

A linear system as in the proof has rows $\mathrm{lo}_i\le a_i\cdot h+c_is\le\mathrm{hi}_i$, where $h$ is the vector of heights, either bound may be absent, and a strict inequality $f>0$ is written $f-s\ge0$ with a common slack $s$. Each row has $c_i\in\{-1,0,1\}$, and the rows with $c_i\ne0$ remain valid when $s$ decreases. The system has a solution with $s>0$ exactly when the strict system is feasible.

\begin{lemma}\label{lem:farkas}
Let $y_i$ be rational numbers with $y_i>0$ only if $\mathrm{hi}_i$ exists and $y_i<0$ only if $\mathrm{lo}_i$ exists. Put $b_i=\mathrm{hi}_i$ for $y_i>0$ and $b_i=\mathrm{lo}_i$ for $y_i<0$, $g=\sum_iy_ic_i$, $\beta=\sum_iy_ib_i$ and $g^-=\max(0,-g)$. Suppose that $\sum_iy_ia_i=0$ and $\beta+g^-\le0$, and that $g+g^->0$ or $\beta+g^-<0$. Then the system has no solution with $s>0$.
\end{lemma}

\begin{proof}
Let $(h,s)$ be a solution with $s>0$. Decreasing $s$ keeps the rows valid, so we may assume $s\le1$. Adding the rows with the weights $y_i$ gives $gs\le\beta$, and adding $g^-s\le g^-$ gives $(g+g^-)s\le\beta+g^-\le0$. Since $g+g^-\ge0$ and $s>0$, both $g+g^-$ and $\beta+g^-$ vanish, contrary to the hypothesis.
\end{proof}

By the transposition theorem of Motzkin, multipliers as in Lemma~\ref{lem:farkas} exist for any infeasible system of this form. The program obtains them by rounding the dual solution or the dual ray of the floating-point solver, and checks them in rational arithmetic. When rounding fails, it computes them with an exact simplex method. The counts are in Table~\ref{tab:verif}.

\section{Generic exclusion of the cells}\label{sec:exclusion}

We now exclude the listed cells at generic masses, except $43$ of them. Let $D$ be the representative of a class and $\Pi$ the polyhedron of a listed cell of $D$. Recall from Definition~\ref{def:cell} that a cell consists of a pair of trees and of an argmin set for each base identity. Throughout, $m\in(\R_{>0})^6$ and $C\subseteq Y_m$ is a nontrivial curve.

For an identity of \S\ref{ss:identities} we say that its \emph{argmin set is constant on the cell} if there is a set $S$ of its terms such that at every point of $\Pi$ the terms in $S$ have equal exponents and all other terms have larger exponents. Besides the base identities, whose argmin sets are part of the cell, we use the subset sums for $2\le|J|\le4$, the torques $T_J$ for the sets $J\ni1$ with $|J|\le5$, the partial virials for all nonempty $J\ne\{1,\dots,6\}$, the differences, the identity $U=\sum_km_kz_kw_k$ and the identity $\sum_km_kz_kw_k=E$. Whether an argmin set is constant on the cell is decided by linear programs, and each decision on which the conclusion depends is certified by Lemma~\ref{lem:farkas}.

\begin{lemma}\label{lem:single}
If some identity has on the whole of $\Pi$ a single term of least exponent, no singular place of $C$ lies in the cell.
\end{lemma}

\begin{proof}
At such a place, the least exponent of the identity is attained once, contradicting Lemma~\ref{lem:initial}. The coefficients $c_i(m)$ are rational multiples of products of masses, or $E$, or $ME$, and do not vanish.
\end{proof}

Let the cell have no identity as in Lemma~\ref{lem:single}. Its \emph{initial system} is the following set of polynomials in the node coordinates $X_{v,c}$, $Y_{v,c}$ ($c\ne c_0$), in variables $P_{kl}$ for the leading coefficients of the $p_{kl}$, and in $E$, with coefficients in $\Q[m]$: for each identity whose argmin set $S$ is constant on the cell, the initial form $\sum_{i\in S}c_i\,\lc{g_i}{}$, where $\lc{g_i}{}$ is the product of the leading coefficients of the factors of $g_i$, written through Lemma~\ref{lem:tree} ($\lc{z_p-z_q}{}=X_{v,c(p)}-X_{v,c(q)}$ and $\lc{p_{kl}}{}=P_{kl}$); and for each pair $kl$ the polynomial $P_{kl}^2\lc{z_{kl}}{}\lc{w_{kl}}{}-1$. At a place that lies in the cell, the leading coefficients are a common zero of the initial system (Lemma~\ref{lem:initial} and $p_{kl}^2z_{kl}w_{kl}=1$) at which the product $\Theta$ of the following quantities does not vanish: the node coordinates $X_{v,c}$, $Y_{v,c}$ with $c\ne c_0$ and their pairwise differences at each node, the $P_{kl}$, and $E$.

\begin{lemma}\label{lem:core}
Let $G$ be a subset of the initial system of a cell.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the saturation of the ideal generated by $G$ in $\Q(m_1,\dots,m_6)[X,Y,P,E]$ by $\Theta$ is the unit ideal, there is a nonzero $h\in\Z[m_1,\dots,m_6]$ such that no singular place of $C$ lies in the cell when $h(m)\ne0$.
\item The same conclusion holds if the saturation is the unit ideal over $\Q(m_2,\dots,m_6)$ after the substitution $m_1=1$, or after the same substitution for another mass.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The hypothesis gives $\Theta^N=\sum_ig_if_i$ with $f_i\in G$ and $g_i$ polynomials over $\Q(m)$. Clearing denominators gives $h\,\Theta^N=\sum_ig_i'f_i$ with $0\ne h\in\Z[m]$ and $g_i'$ polynomials over $\Q[m]$. At the leading coefficients of a place in the cell the right side vanishes and $\Theta\ne0$, so $h(m)=0$. (b) The isomorphism $Y_m\to Y_{m/m_1}$ of Lemma~\ref{lem:slice}(b) maps $C$ to a nontrivial curve and preserves exponents, so a place in the cell at $m$ gives one at $m/m_1$. Part (a), applied over $\Q(m_2,\dots,m_6)$, gives $h_1\ne0$ with $h_1(m_2/m_1,\dots,m_6/m_1)=0$, and $h=m_1^{\deg h_1}h_1(m_2/m_1,\dots,m_6/m_1)$ is a nonzero polynomial.
\end{proof}

A subset $G$ as in Lemma~\ref{lem:core} is a \emph{core} of the cell. The program searches for cores with the divide-and-conquer procedure QuickXplain of \cite{Jun04}, testing with Singular, modulo the prime $32003$ and at random masses, whether a subset generates the unit ideal. This search only proposes candidates. Each proposed core is then certified by a standard basis in Singular, over $\Q(m)$ or, in the second pass below, over the field of rational functions of the other masses after one mass that occurs in the core is set to $1$. Both steps ran without saturation (Section~\ref{sec:verification}), so each certified core generates the unit ideal, which is more than Lemma~\ref{lem:core} needs. Each cell with a core also has an explicit identity $\sum_ic_if_i=h$, in which the $f_i$ are the elements of a core of the cell, the $c_i$ are polynomials over $\Z$ and $h\in\Z[m]$ is not zero. These identities are checked in Lean (\S\ref{ss:lean}).

\begin{proposition}\cert\label{prop:exclusion}
Of the $91{,}273$ cells of the list, $52{,}432$ satisfy the hypothesis of Lemma~\ref{lem:single}. Of the others, $37{,}808$ have a core certified as in Lemma~\ref{lem:core}\textup{(a)}, and $990$ further cells have a core certified as in Lemma~\ref{lem:core}\textup{(b)}, found by repeating the search with random orders of the initial forms. The remaining $43$ cells belong to the diagrams $64$ \textup{(}$11$ cells\textup{)}, $66$ \textup{(}$11$\textup{)}, $88$ \textup{(}$9$\textup{)}, $89$ \textup{(}$1$\textup{)}, $93$ \textup{(}$1$\textup{)}, $94$ \textup{(}$9$\textup{)} and $98$ \textup{(}$1$\textup{)}.
\end{proposition}

The first pass left $1{,}033$ cells without a certified core, and the second pass certified $990$ of them (Section~\ref{sec:verification}). Neither pass produced a certified core for the remaining $43$ cells. For these we need Sections~\ref{sec:ak50} and~\ref{sec:k4}, which treat their seven diagrams at the level of places and so cover all cells of these diagrams. For diagram~$89$ the torque of Theorem~\ref{thm:d89} adds nothing to the initial system where $b_4-2<1+\frac12a_1$, since there its initial form is a multiple of that of the equation of body~$4$ (Remark~\ref{rem:d89lead}).

Of the $24$ diagrams left unresolved in \cite{CC23}, the eleven numbered $5$, $6$, $65$, $67$, $69$, $71$, $73$, $74$, $75$, $79$ and $80$ have no nonpositive cell, so that a place with one of these diagrams has $\ell(x)>0$ and is never the place of Corollary~\ref{cor:sum}. For the six numbered $8$, $52$, $63$, $81$, $82$ and $90$, Proposition~\ref{prop:exclusion} excludes all listed cells. The remaining seven are the diagrams of Proposition~\ref{prop:exclusion} that contain the $43$ cells, treated in Sections~\ref{sec:ak50} and~\ref{sec:k4}.

\section{Diagrams with a circled cluster of each colour}\label{sec:ak50}

In this section we treat the diagrams $81$, $82$, $88$, $89$, $90$, $93$, $94$ and $98$ of Table~\ref{tab:ten} at the level of places. Each has a cluster of $z$-strokes with $z$-circled bodies and a cluster of $w$-strokes with $w$-circled bodies, and the constraint comes from the torque of one cluster \cite[\S5.0]{AK12}. Throughout, $m\in(\R_{>0})^6$, $C\subseteq Y_m$ is an irreducible curve and $P$ is a singular place of $C$. We do not assume that $U\not\equiv0$. We state each result for the labelling of Table~\ref{tab:ten}. By Lemmas~\ref{lem:slice}(b) and~\ref{lem:symm}, it then holds for all labellings, after the masses are permuted accordingly. For a body $k$ we write $\hat z_k=\lc{z_k}{a_k}$ and $\hat w_k=\lc{w_k}{b_k}$, and for a pair $\lc{p_{kl}}{}=\lc{p_{kl}}{-x_{kl}}$.

\subsection{Common facts}\label{ss:common}

\begin{lemma}\label{lem:common}
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item Let $A$ be a set of two, three or four bodies whose pairs are all $z$-strokes and none a $zw$-edge, and suppose that $A$ contains a $z$-circled body and every $z$-circled body lies in $A$. Then $\zeta_{kl}=-2$, $\omega_{kl}=2$ and $x_{kl}=0$ for all pairs $kl$ in $A$.
\item In the situation of \textup{(F1)}, every $z$-circled body $k$ has $b_k\ge2$.
\item If $kl$ is a $w$-stroke with $x_{kl}=0$, then $a_k\ge\min(a_l,2)$.
\item If $a_j<a_l$ and $b_l<b_j$, then $\zeta_{jl}=a_j$, $\omega_{jl}=b_l$, $\lc{z_{jl}}{a_j}=\hat z_j$, $\lc{w_{jl}}{b_l}=-\hat w_l$, $e(p_{jl})=-\frac12(a_j+b_l)$ and $\lc{p_{jl}}{}^2\hat z_j\hat w_l=-1$. If moreover $a_l+b_j>a_j+b_l$, the term $m_jm_lp_{jl}^3(z_jw_l-z_lw_j)$ has exponent $-\frac12(a_j+b_l)$ and leading coefficient $-m_jm_l\lc{p_{jl}}{}$.
\end{enumerate}
The same holds with $z$ and $w$ exchanged.
\end{lemma}

\begin{proof}
(F1) By (E3) and the remark after Lemma~\ref{lem:rules}, the values of $\zeta$, $\omega$ and $x$ are the same on all pairs of $A$, and by (O3), (O4), $\zeta=3x-2$ and $\omega=2-x$ with $0\le x<1$. If some body of $A$ is not circled, (O6) gives $\zeta=-2$ on its pair with a circled body. If all are circled and $x>0$, then $\zeta>-2$ on $A$, so the bodies of $A$ have a common coefficient $c=\lc{z_k}{-2}\ne0$, and the coefficient of exponent $-2$ in $\sum_km_kz_k=0$ is $c\sum_{k\in A}m_k\ne0$. So $x=0$.
(F2) For $l\in A$, $e(W_{kl})=-\frac12(3\zeta_{kl}+\omega_{kl})=2$. For $l\notin A$, $l$ is not circled, so $\zeta_{kl}=-2$ by (O6) and $e(W_{kl})=3-\frac12\omega_{kl}\ge2$ by (O1). All terms of the right side of $w_k=\sum_lm_lW_{kl}$ have exponent at least $2$.
(F3) $z_k=z_l+z_{kl}$ and $\zeta_{kl}=2$ by (O3).
(F4) The first statements follow from $a_j<a_l$, $b_l<b_j$ and the distance equation at exponent $0$. The term $p_{jl}^3z_jw_l$ has exponent $-\frac12(a_j+b_l)$ and coefficient $\lc{p_{jl}}{}^3\hat z_j\hat w_l=-\lc{p_{jl}}{}$, and the term $p_{jl}^3z_lw_j$ has exponent $-\frac32(a_j+b_l)+a_l+b_j$, which is larger.
\end{proof}

\begin{lemma}\label{lem:rewrite}
Let $S$ be a set of bodies, $o\notin S$ a body, $A_z=\sum_{j\in S}m_jZ_{oj}$, $A_w=\sum_{j\in S}m_jW_{oj}$, and $B_z=z_o-A_z$, $B_w=w_o-A_w$, so that $B_z=\sum_{l\notin S\cup\{o\}}m_lZ_{ol}$ and $B_w=\sum_{l\notin S\cup\{o\}}m_lW_{ol}$ by the equations of the body $o$. Then
\[
\sum_{j\in S}m_jm_op_{jo}^3(z_jw_o-z_ow_j)=m_o(z_oA_w-w_oA_z)=m_o(w_oB_z-z_oB_w).
\]
\end{lemma}

\begin{proof}
Substitute $p_{jo}^3z_j=p_{jo}^3z_o-Z_{oj}$ and $p_{jo}^3w_j=p_{jo}^3w_o-W_{oj}$. The terms $p_{jo}^3z_ow_o$ cancel. Then substitute $A_z=z_o-B_z$ and $A_w=w_o-B_w$.
\end{proof}

This is the rewriting of \cite[\S8.6, (30)--(31)]{AK12} through the equations of the body $o$. Its point is that the individual terms of $B_w$ can have smaller exponent than $B_w$ itself. We will apply it with $o$ the body shared by the two clusters of diagrams $89$ and $94$.

\begin{lemma}\label{lem:binary}
Suppose that $5$ and $6$ are the only $z$-circled bodies, so that $m_5\hat z_5+m_6\hat z_6=0$, and let $k\notin\{5,6\}$ satisfy $a_k>-2$ and $b_k<\min(b_5,b_6)$. Then $m_5\lc{p_{5k}}{}+m_6\lc{p_{6k}}{}\ne0$.
\end{lemma}

\begin{proof}
The relation $m_5\hat z_5+m_6\hat z_6=0$ is the coefficient of exponent $-2$ in $\sum_jm_jz_j=0$. By (F4), $\lc{p_{jk}}{}^2=-1/(\hat z_j\hat w_k)$ for $j=5,6$. If $m_5\lc{p_{5k}}{}=-m_6\lc{p_{6k}}{}$, squaring gives $m_5^2/\hat z_5=m_6^2/\hat z_6$, and with $\hat z_6=-m_5\hat z_5/m_6$ this gives $m_5^3+m_6^3=0$.
\end{proof}

\subsection{Diagrams 90 and 89}
Proposition~\ref{prop:exclusion} already excludes the listed cells of diagram~$90$. We treat it first because the proof of Proposition~\ref{thm:d90} is the model for that of Theorem~\ref{thm:d89}.

\begin{proposition}\label{thm:d90}
No singular place of an irreducible curve $C\subseteq Y_m$ has diagram $90$.
\end{proposition}

\begin{proof}
Let $A=\{4,5,6\}$ and $B=\{1,2,3\}$. By (F1), $x=0$, $\zeta=-2$ and $\omega=2$ on the pairs of $A$, and $x=0$, $\omega=-2$, $\zeta=2$ on the pairs of $B$. By (O6), $\zeta=\omega=-2$ on $52$, $53$, $62$, $63$. By (F2), $b_5,b_6\ge2$ and $a_2,a_3\ge2$, and by (F3), $b_4\ge2$ and $a_1\ge2$. If $a_4\ge2$, then $\zeta_{42}\ge2$, so $\zeta_{42}=2$ and $42$ would be a $w$-stroke by (O6). Hence $-2<a_4<2$, and in the same way $-2<b_1<2$.

For $j\in A$ and $l\in B$ we have $a_j<2\le a_l$, $b_l<2\le b_j$ and $a_l+b_j\ge4>a_j+b_l$, so (F4) applies to the nine pairs between $A$ and $B$. In the torque $T_A$ the term of the pair $jl$ has exponent $E_{jl}=-\frac12(a_j+b_l)$ and a nonzero leading coefficient: $E_{41}=-\frac12(a_4+b_1)$, $E_{4l}=1-\frac12a_4$ for $l=2,3$, $E_{j1}=1-\frac12b_1$ for $j=5,6$, and $E_{jl}=2$ for $j=5,6$, $l=2,3$. Since $E_{4l}-E_{41}=1+\frac12b_1$, $E_{j1}-E_{41}=1+\frac12a_4$ and $2-E_{41}=2+\frac12(a_4+b_1)$ are positive, $E_{41}$ is attained by a single term, contradicting Lemma~\ref{lem:initial}.
\end{proof}

\begin{theorem}\label{thm:d89}
No singular place of an irreducible curve $C\subseteq Y_m$ has diagram $89$.
\end{theorem}

\begin{proof}
Here $A=\{4,5,6\}$ carries the $z$-strokes with circles at $5$, $6$, and $W=\{2,3,4\}$ the $w$-strokes with circles at $2$, $3$. Body $1$ is \emph{free}: it has no stroke and no circle.

\emph{Exponents.} By (F1), $x=0$ on the six strokes, with $\zeta=-2$, $\omega=2$ on $45,46,56$ and $\omega=-2$, $\zeta=2$ on $23,24,34$. By (O6), $\zeta=\omega=-2$ on $25,26,35,36$, $\zeta_{15}=\zeta_{16}=-2$ and $\omega_{12}=\omega_{13}=-2$. By (F2) and (F3), $b_5,b_6,b_4\ge2$ and $a_2,a_3,a_4\ge2$. If $a_1\ge2$, then $\zeta_{12}=2$ and $12$ would be a $w$-stroke. If $b_1\ge2$, then $\omega_{15}=2$ and $15$ would be a $z$-stroke. So $a_1,b_1\in(-2,2)$, and $\zeta_{1l}=a_1$ for $l=2,3,4$, $\omega_{1j}=b_1$ for $j=4,5,6$.

\emph{$a_1+b_1=0$.} By Lemma~\ref{lem:U}(b), $U$ is constant on $C$. In $U=\sum m_km_lp_{kl}$ the exponents $-x_{kl}$ are $0$ on the strokes, $2$ on $25,26,35,36$, $1-\frac12a_1>0$ on $12$, $13$, $1-\frac12b_1>0$ on $15$, $16$, and $-\frac12(a_1+b_1)$ on $14$. If $a_1+b_1>0$, the term of $14$ is the only term of negative exponent. In $\sum_km_kz_kw_k=U$ the exponents $a_k+b_k$ are at least $0$ for $k\ne1$, so if $a_1+b_1<0$, the term of $k=1$ is the only one of negative exponent. Both contradict Lemma~\ref{lem:initial}.

\emph{The torque of $S=\{5,6\}$.} The pairs $(j,l)$ with $j\in S$, $l=2,3$ give terms of exponent at least $2$. The pairs $(j,1)$ satisfy (F4), since $a_j=-2<a_1$, $b_1<2\le b_j$ and $a_1+b_j>-2+b_1$. Their terms have exponent $1-\frac12b_1=1+\frac12a_1$ and coefficients $-m_jm_1\lc{p_{j1}}{}$. By Lemma~\ref{lem:rewrite} with $o=4$, the pairs $(j,4)$ contribute $m_4(w_4B_z-z_4B_w)$ with $B_z=m_1Z_{41}+m_2Z_{42}+m_3Z_{43}$ and $B_w=w_4-A_w$. Here $e(Z_{42})=e(Z_{43})=2$ and $e(Z_{41})=-\frac12(a_1+3b_1)=a_1$, so $e(B_z)\ge a_1$. Also $e(A_w)\ge2$, so $e(B_w)\ge2$, although $W_{42}$ and $W_{43}$ have exponent $-2$. Since $a_4,b_4\ge2$, this contribution has exponent at least $\min(2+a_1,4)$, which exceeds $1+\frac12a_1$ for $-2<a_1<2$, and so does $2$. The coefficient of exponent $1+\frac12a_1$ in $T_S$ is therefore $-m_1(m_5\lc{p_{51}}{}+m_6\lc{p_{61}}{})$, which is not zero by Lemma~\ref{lem:binary}. This contradicts $T_S=0$.
\end{proof}

\begin{remark}\label{rem:d89lead}
The terms of the pairs $(j,4)$ in $T_{\{5,6\}}$ have exponent $b_4-2$, which can be smaller than $1+\frac12a_1$. Their initial form $m_4\hat w_4\sum_jm_j\lc{p_{j4}}{}^3\hat z_j$ is a multiple of the initial form of the $z$-equation of body $4$ at exponent $-2$, which reads $\sum_jm_j\lc{p_{4j}}{}^3(-\hat z_j)=0$. So when $b_4-2<1+\frac12a_1$, the initial form of the torque is implied by that of the equation of body $4$. Lemma~\ref{lem:rewrite} removes the cancellation before the exponents are compared. In five bodies the corresponding diagram is diagram~$6$ of \cite[Fig.~11]{AK12}, without the free body, and the same torque gives the conditions $m_1=m_2$, $m_3=m_4$ of \cite[(32)]{AK12}.
\end{remark}

\subsection{Diagrams 82 and 81}
Proposition~\ref{prop:exclusion} also excludes all listed cells of these two diagrams. We include them because the arguments are short and hold at every positive mass.

\begin{proposition}\label{prop:d82}
No singular place of an irreducible curve $C\subseteq Y_m$ has diagram $82$.
\end{proposition}

\begin{proof}
\emph{Exponents.} By (F1), $x=0$ on $56$ and on $23,24,34$, where $\zeta=2$, $\omega=-2$. By (O6), $\zeta=\omega=-2$ on $\{5,6\}\times\{3,4\}$, $\zeta_{j1}=\zeta_{j2}=-2$ for $j=5,6$, and $\omega_{l1}=-2$ for $l=3,4$. By (F2) and (F3), $b_5,b_6\ge2$ and $a_3,a_4,a_2\ge2$. As in Theorem~\ref{thm:d89}, $a_1,b_1,b_2\in(-2,2)$, since otherwise $13$ would be a $w$-stroke or $15$, $25$ a $z$-stroke. Hence $\omega_{jk}=b_k$ for $j=5,6$, $k=1,2$, and $\zeta_{1l}=a_1$ for $l=2,3,4$.

\emph{$b_1=b_2$.} In $T_{\{5,6\}}$ the pairs $(j,l)$, $l=3,4$, give terms of exponent at least $2$, and the pairs $(j,k)$, $k=1,2$, satisfy (F4) and give terms of exponent $1-\frac12b_k<2$ and coefficients $-m_km_j\lc{p_{jk}}{}$. If $b_1\ne b_2$, the body $k$ with the larger $b_k$ gives the coefficient $-m_k(m_5\lc{p_{5k}}{}+m_6\lc{p_{6k}}{})$ of least exponent, which is not zero by Lemma~\ref{lem:binary}. So $b_1=b_2=:b$.

\emph{$a_1=-b$.} All pairs other than $12$ have $x\le0$. Since $U$ is constant, the term of $12$ cannot be the only one of negative exponent, so $2x_{12}=a_1+\omega_{12}\le0$, and $\omega_{12}\ge b$ gives $a_1+b\le0$. In $\sum_km_kz_kw_k=U$ the exponents $a_k+b_k$ are at least $0$ for $k\ne1$, so $a_1+b\ge0$. Hence $a_1=-b$, $\omega_{12}=b$, and $e(Z_{21})=-\frac12(\zeta_{12}+3\omega_{12})=-b$.

\emph{Body 2.} In $z_2=m_1Z_{21}+m_3Z_{23}+m_4Z_{24}+m_5Z_{25}+m_6Z_{26}$ the exponents are $-b$, $2$, $2$, $1-\frac32b$, $1-\frac32b$ on the right and at least $2$ on the left. For $-2<b<2$ the exponent $-b$ is attained by a single term, contradicting Lemma~\ref{lem:initial}.
\end{proof}

\begin{proposition}\label{prop:d81}
If a singular place of an irreducible curve $C\subseteq Y_m$ has diagram $81$, then $m_1=m_2$, $m_3=m_4$ and $m_5=m_6$.
\end{proposition}

\begin{proof}
\emph{Exponents.} By (F1), $x_{56}=x_{34}=0$, and by (O6), $\zeta=\omega=-2$ on $\{5,6\}\times\{3,4\}$. By (F2), $b_5,b_6,a_3,a_4\ge2$, and as before $a_k,b_k\in(-2,2)$ for $k=1,2$. So $\zeta_{jk}=-2$, $\omega_{jk}=b_k$ for $j\in\{5,6\}$, and $\omega_{lk}=-2$, $\zeta_{lk}=a_k$ for $l\in\{3,4\}$.

\emph{Equal exponents.} As in Proposition~\ref{prop:d82}, the torque of $\{5,6\}$ gives $b_1=b_2=:b$ and the torque of $\{3,4\}$ gives $a_1=a_2=:a$. Since $U$ is constant and all pairs other than $12$ have $x\le0$, $a+b\le\zeta_{12}+\omega_{12}=2x_{12}\le0$.

\emph{The pair $12$.} The equation of body $1$ in $z$ has the terms $z_1$ (exponent $a$), $m_2Z_{12}$ (exponent $e_Z=-\frac12(\zeta_{12}+3\omega_{12})$), $m_5Z_{15}+m_6Z_{16}$ (exponent $1-\frac32b$ exactly, since its leading coefficient is $(m_5\lc{p_{15}}{}+m_6\lc{p_{16}}{})/\hat w_1\ne0$ by (F4) and Lemma~\ref{lem:binary}), and $m_3Z_{13}+m_4Z_{14}$ (exponent at least $3-\frac12a>a$). The least exponent is attained twice among the first three. If $a=1-\frac32b\le e_Z$, then $a+b\le0$ gives $b\ge2$. If $e_Z=1-\frac32b<a$, then $e_Z\le-\frac12(a+3b)$ gives $a\le-2$. Both are impossible, so $a=e_Z$, and in the same way $b=-\frac12(3\zeta_{12}+\omega_{12})$. Adding, $a+b=-2(\zeta_{12}+\omega_{12})=-4x_{12}\ge0$. Hence $a+b=0$, $x_{12}=0$, $\zeta_{12}=a$ and $\omega_{12}=-a$.

\emph{The binary $\{1,2\}$.} At exponent $a$ in $z$ and $-a$ in $w$, the equations of bodies $1$ and $2$ contain only $z_k$, $w_k$ and their mutual terms, since $1+\frac32a>a$ and $3-\frac12a>a$ for $-2<a<2$. Hence $m_1\hat z_1+m_2\hat z_2=0$ and $m_1\hat w_1+m_2\hat w_2=0$.

\emph{The torques.} In $T_{\{5,6\}}$ the two bodies $k=1,2$ tie at exponent $1-\frac12b$, below the terms of $3$, $4$. Write $\hat z_5=cm_6$, $\hat z_6=-cm_5$ with $c\ne0$. By (F4), $m_5\lc{p_{5k}}{}+m_6\lc{p_{6k}}{}=(c\hat w_k)^{-1/2}(m_5m_6)^{-1/2}u_k$ with $u_k\in\{\pm m_6^{3/2}\pm im_5^{3/2}\}$ for fixed branches of the square roots. The coefficient of least exponent gives $m_1\hat w_1^{-1/2}u_1+m_2\hat w_2^{-1/2}u_2=0$. Since $|u_1|=|u_2|$ and $\hat w_1/\hat w_2=-m_2/m_1$, this gives $(u_1/u_2)^2=-m_2^3/m_1^3$, so $m_1=m_2$ and $u_1/u_2=\pm i$, which forces $m_5^{3/2}=m_6^{3/2}$. The torque of $\{3,4\}$ gives $m_3=m_4$ in the same way.
\end{proof}

\subsection{Complex central configurations of three bodies}\label{ss:three}
For $\mu=(\mu_1,\mu_2,\mu_3)$ with $\mu_k\ne0$ and $M_\mu=\mu_1+\mu_2+\mu_3\ne0$, let $N(\mu)$ be the system
\[
z_k=\sum_{l\ne k}\mu_lp_{kl}^3(z_k-z_l),\quad w_k=\sum_{l\ne k}\mu_lp_{kl}^3(w_k-w_l),\quad p_{kl}^2(z_k-z_l)(w_k-w_l)=1
\]
in $z,w\in\C^3$ and $p_{12},p_{13},p_{23}$. It implies $\sum\mu_kz_k=\sum\mu_kw_k=0$, and the rotations $(z,w)\mapsto(sz,s^{-1}w)$ act on its solutions. With the slice $z_1-z_2=1$ and the \emph{shape} $\tau=z_1-z_3$, the positions are $z_k=\ell_k(\tau)/M_\mu$, where $\ell_1(t)=\mu_2+\mu_3t$, $\ell_2=\ell_1-M_\mu$ and $\ell_3=\ell_1-M_\mu t$. Put $\Lambda_k=\prod_{k'\ne k}\ell_{k'}$,
\[
N_{01}=t^4-5t^3+9t^2-5t+1,\quad N_{10}=t^4+t^3-2t+1,\quad N_{11}=t^4-2t^3+t+1,
\]
and, for the four classes $\sigma=(\sigma_{12},\sigma_{13},\sigma_{23})\in\{(1,1,1),(1,1,-1),(1,-1,-1),(1,-1,1)\}$ of signs modulo $\pm1$, let $Q_\sigma(x)=x^2(1+x)^2\big(x(F_1-F_2)-(F_2-F_3)\big)$, where $F_k=\sum_{l\ne k}\mu_l\sigma_{kl}z_{kl}^{-2}$ with $z_{12}=1$, $z_{23}=x$, $z_{13}=1+x$ and $\sigma_{lk}=-\sigma_{kl}$. Let
\[
S_\mu(t)=(t^2-t+1)\,N_{01}(t)\,N_{10}(t)\,N_{11}(t)\prod_\sigma Q_\sigma(t-1),
\]
a polynomial of degree $34$ with leading coefficient $(\mu_1+\mu_2)^4$.

\begin{lemma}\label{lem:three}
Every solution of $N(\mu)$ is of \emph{Lagrange type}, $p_{12}^3=p_{13}^3=p_{23}^3=1/M_\mu$, or of \emph{collinear type}, $w=\lambda z$ with $\lambda\ne0$. The shape of each solution is a root of $S_\mu$.
\end{lemma}

\begin{proof}
Let $L$ be the matrix with entries $L_{kl}=\mu_lp_{kl}^3$ for $k\ne l$ and zero row sums. The equations say $(L+I)z=(L+I)w=0$, and $\mu^{\mathsf T}L=0$, so $z$ and $w$ lie in the plane $H=\{v:\sum\mu_kv_k=0\}$. If $z$ and $w$ are independent, $L+I$ vanishes on $H$, so $L+I=u\mu^{\mathsf T}$. Applied to $(1,1,1)$, this gives $u=M_\mu^{-1}(1,1,1)$, and the off-diagonal entries give $p_{kl}^3=1/M_\mu$. Otherwise $w=\lambda z$, since $z\ne0$.

In the Lagrange case, put $R_{kl}=p_{kl}^{-2}=M_\mu^{2/3}\mathrm{j}^{a_{kl}}$ with $\mathrm{j}=e^{2\pi i/3}$. With $z_{12}=1$, $z_{13}=\tau$, $w_{12}=R_{12}$ and $w_{13}=R_{13}/\tau$, the distance equation of $23$ becomes $R_{12}\tau^2-(R_{12}+R_{13}-R_{23})\tau+R_{13}=0$, that is $t^2-(1+\mathrm{j}^b-\mathrm{j}^c)t+\mathrm{j}^b=0$ for some $(b,c)\in(\Z/3)^2$. The classes $(0,0)$, $(1,2)$, $(2,1)$ give $t^2-t+1$, and the three pairs of conjugate classes give the products $N_{01}$, $N_{10}$, $N_{11}$ of conjugate quadratics. In the collinear case $p_{kl}=\sigma_{kl}\kappa/z_{kl}$ with $\kappa^2=1/\lambda$ and $\sigma$ antisymmetric, so $z_k=\kappa^3F_k$, and $z_{12}=1$, $z_{23}=x$ give $x(F_1-F_2)=F_2-F_3$, the vanishing of $Q_\sigma(x)$ with $x=\tau-1$. The patterns $\sigma$ and $-\sigma$ give the same solutions.
\end{proof}

The real solutions are the Lagrange and Euler configurations. The dichotomy is the one of \cite[Lemma~E.2]{Tom26}, and the factors of $S_\mu$ are those of the complex three-body shapes listed in the appendix of \cite{AK12} ($S_1$--$S_8$ there, written in the $w$-coordinates of the bodies): $t^2-t+1$ is the equilateral factor, the $N$'s are the three other Lagrange factors, three $Q_\sigma$ are the Euler quintics, and the fourth is divisible by $x^2+x+1$. For $\mu=(1,2,7)$, $(1,2,8)$ and $(2,3,11)$, an elimination in Singular of all unknowns except $\tau$ gives an eliminant whose square-free part equals that of $S_\mu$, of degree $32$, the number of distinct shapes, and the system with the slice $z_1-z_2=1$ has $102$ solutions, $114$ with multiplicity.\cert

\subsection{Diagram 98}\label{ss:d98}
Let $A=\{4,5,6\}$ be the $z$-circled triangle and $B=\{1,2,3\}$ the $w$-circled one. In a general labelling $A$ is any set of three bodies and $B$ its complement, and the exchange of the colours exchanges the roles of $A$ and $B$.

\begin{lemma}\label{lem:d98type}
At a singular place with diagram $98$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\zeta=-2$, $\omega=2$, $x=0$ on the pairs of $A$, and $\omega=-2$, $\zeta=2$, $x=0$ on the pairs of $B$;
\item $\zeta=\omega=-2$ and $x=-2$ on the nine pairs $jl$ with $j\in A$, $l\in B$;
\item $a_j=-2$ and $b_j\ge2$ for $j\in A$, and $b_l=-2$ and $a_l\ge2$ for $l\in B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is (F1), (b) is (O6) in both colours, and (c) is (F2).
\end{proof}

For $j,j'\in A$ and $l,l'\in B$ put $\hat z_j=\lc{z_j}{-2}$, $\tilde w_j=\lc{w_j}{2}$, $\hat p_{jj'}=\lc{p_{jj'}}{0}$, $\hat w_l=\lc{w_l}{-2}$, $\tilde z_l=\lc{z_l}{2}$, $\hat p_{ll'}=\lc{p_{ll'}}{0}$ and $\hat p_{jl}=\lc{p_{jl}}{2}$.

\begin{lemma}\label{lem:d98lead}
At a singular place with diagram $98$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(\hat z_A,\tilde w_A,\hat p_A)$ is a solution of $N(m_A)$, and $\hat z_j\ne0$ for $j\in A$;
\item $(\hat w_B,\tilde z_B,\hat p_B)$ is a solution of $N(m_B)$, and $\hat w_l\ne0$ for $l\in B$;
\item $\hat p_{jl}^2\hat z_j\hat w_l=-1$ for $j\in A$, $l\in B$;
\item $\sum_{j\in A,\,l\in B}m_jm_l\hat p_{jl}=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In the $z$-equation of $j\in A$ the terms $Z_{jj'}$, $j'\in A$, have exponent $-2$ and the terms $Z_{jl}$, $l\in B$, exponent $4$. At exponent $-2$ it gives $\hat z_j=\sum_{j'}m_{j'}\hat p_{jj'}^3(\hat z_j-\hat z_{j'})$, where $\hat z_j-\hat z_{j'}=\lc{z_{jj'}}{-2}\ne0$. The $w$-equation of $j$ has terms of exponent $2$ ($W_{jj'}$) and $4$ ($W_{jl}$), and $b_j\ge2$. At exponent $2$ it gives the $w$-equation of $N(m_A)$. The distance equation of $jj'$ at exponent $0$ gives $\hat p_{jj'}^2(\hat z_j-\hat z_{j'})(\tilde w_j-\tilde w_{j'})=1$. (b) is (a) with the colours exchanged. (c) is (F4). (d) In $T_A$ all terms have exponent at least $2$ by (F4), and the coefficient of exponent $2$ is $-\sum m_jm_l\hat p_{jl}$.
\end{proof}

\begin{theorem}\label{thm:d98}
There is a nonzero polynomial $P\in\Z[\mu_1,\mu_2,\mu_3,\mu_1',\mu_2',\mu_3']$ such that for every singular place with diagram $98$, $P(m_A,m_B)=0$, where $m_A$ and $m_B$ list the masses of $A$ and $B$ in increasing order of the labels. Hence diagram $98$ occurs at no singular place for masses with $P_{98}(m)=\prod_{|A|=3}P(m_A,m_{A^c})\ne0$.
\end{theorem}

\begin{proof}
Let $\Phi(Y)=\prod_\varepsilon\sum_{j,l=1}^3\varepsilon_{jl}\sqrt{Y_{jl}}$, the product over the $256$ sign matrices $\varepsilon\in\{\pm1\}^{3\times3}$ with $\varepsilon_{11}=1$. A sign change of one $\sqrt{Y_{jl}}$ permutes the factors up to sign, and $256$ is even, so $\Phi$ is a polynomial in the $Y_{jl}$ with integer coefficients, homogeneous of degree $128$. Put
\begin{align*}
\Psi(t,t';\mu,\mu')&=\Phi\Big(\big(\mu_j^2\mu_l'^2\Lambda_j(t;\mu)\Lambda_l(t';\mu')\big)_{j,l}\Big),\\
R(t)&=\Res_{t'}\big(S_{\mu'}(t'),\Psi\big),\qquad P=\Res_t\big(S_\mu(t),R(t)\big).
\end{align*}
Resultants of polynomials with integer coefficients have integer coefficients.

Take a place with diagram $98$. By Lemmas~\ref{lem:d98lead}(a) and~\ref{lem:three}, a rotation of the $A$-data has shape $\tau$, a root of $S_{m_A}$, with $\hat z_j=s\,\ell_j(\tau)/M_A$ for some $s\ne0$. Likewise the $w$-shape $\tau'$ of the $B$-data is a root of $S_{m_B}$, with $\hat w_l=s'\ell_l(\tau';m_B)/M_B$. By Lemma~\ref{lem:d98lead}(c), $c_{jl}=m_jm_l\hat p_{jl}$ satisfies $c_{jl}^2=\kappa\,m_j^2m_l^2\Lambda_j(\tau)\Lambda_l(\tau')$ with the common factor $\kappa=-M_AM_B/(ss'\prod_j\ell_j(\tau)\prod_l\ell_l(\tau'))\ne0$. By Lemma~\ref{lem:d98lead}(d), $\sum c_{jl}=0$, so one factor of $\Phi(c^2)$ vanishes. Since $\Phi$ is homogeneous, $\Psi(\tau,\tau')=\kappa^{-128}\Phi(c^2)=0$. Hence $R(\tau)=0$ and then $P(m_A,m_B)=0$, since a resultant lies in the ideal of its two arguments. The $20$ choices of $A$ cover all labellings and the exchange of the colours.

$P\ne0$: at points with $(\mu_1+\mu_2)(\mu_1'+\mu_2')\ne0$, specialization commutes with the resultants and
\[
P(\mu,\mu')=(\mu_1+\mu_2)^{4D_1}(\mu_1'+\mu_2')^{4\cdot34\cdot D_2}\prod_{S_\mu(t)=0}\ \prod_{S_{\mu'}(t')=0}\Psi(t,t';\mu,\mu')
\]
over the roots with multiplicity, where $D_1$ and $D_2$ are the formal degrees of $R$ in $t$ and of $\Psi$ in $t'$. By Lemma~\ref{lem:dominant} below, $P((1,2,40),(1,2,40))\ne0$.
\end{proof}

For a root $t$ of $S_\mu$ put $A_j(t)=\mu_j|\Lambda_j(t)|^{1/2}$ $(j=1,2,3)$ and, if $A_3(t)\ne0$, $\rho(t)=A_3/(A_1+A_2+A_3)$.

\begin{lemma}\label{lem:dominant}
For $\mu=(1,2,40)$ every root $t$ of $S_\mu$ satisfies $|t|>\frac1{10}$ and $|t-1|>\frac1{10}$, and $\rho(t)>\frac9{10}$. Consequently $\Psi(t,t')\ne0$ for all roots $t$, $t'$ of $S_\mu$, and $P((1,2,40),(1,2,40))\ne0$.
\end{lemma}

\begin{proof}
The four Lagrange factors $t^2-t+1$, $N_{01}$, $N_{10}$, $N_{11}$ of $S_\mu$ take the value $1$ at $t=0$ and at $t=1$. If $p$ is one of them, $c\in\{0,1\}$ and $|h|\le\frac1{10}$, then $|p(c+h)-1|\le\sum_{k\ge1}|a_k|10^{-k}\le0.5951$, where the $a_k$ are the coefficients of $p(c+h)$ as a polynomial in $h$. So $p$ has no root in the two disks. For the collinear factors put $t=1+x$, so that $x=0$ and $x=-1$ correspond to $t=1$ and $t=0$. At $\mu=(1,2,40)$,
\begin{gather*}
Q_\sigma=40\,C_\sigma+D_\sigma,\qquad C_\sigma=\sigma_{13}x^3-\sigma_{23}(1+x)^3,\\
D_\sigma=3\sigma_{12}x^3(1+x)^2+\sigma_{12}x^2(1+x)^2-\sigma_{13}x^2-2\sigma_{23}(1+x)^2.
\end{gather*}
For $c\in\{0,-1\}$ we have $|C_\sigma(c)|=1$, and on the disk $|x-c|\le\frac1{10}$ the triangle inequality, applied to the coefficients of the expansions in powers of $x-c$, gives $|C_\sigma-C_\sigma(c)|\le0.332$ and $|D_\sigma|\le2.446$. So $40|C_\sigma|>|D_\sigma|$ there, and $Q_\sigma$ has no root in the disk. This proves the first statement.

Now $\ell_1=2+40t$, $\ell_2=40(t-1)-1$ and $\ell_3=2-3t$. Hence $|\ell_1|\ge20|t|$, $|\ell_2|\ge20|t-1|$, $|\ell_3|\le2+3|t|$ and $|\ell_3|\le1+3|t-1|$. In particular $\Lambda_3=\ell_1\ell_2\ne0$, and
\[
\frac{A_1}{A_3}=\frac1{40}\Big|\frac{\ell_3}{\ell_1}\Big|^{1/2}\le\frac1{40}\Big(\frac{2+3|t|}{20|t|}\Big)^{1/2}<0.03,\qquad \frac{A_2}{A_3}=\frac1{20}\Big|\frac{\ell_3}{\ell_2}\Big|^{1/2}\le\frac1{20}\Big(\frac{1+3|t-1|}{20|t-1|}\Big)^{1/2}<0.05.
\]
So $\rho(t)>1/1.08>\frac9{10}$.

For roots $t$, $t'$ the moduli of the nine numbers $\sqrt{Y_{jl}}$ in $\Psi(t,t')$ are $A_j(t)A_l(t')$. Each signed sum therefore satisfies
\[
\Big|\sum\varepsilon_{jl}\sqrt{Y_{jl}}\Big|\ge|\sqrt{Y_{33}}|-\sum_{(j,l)\ne(3,3)}|\sqrt{Y_{jl}}|=(2\rho(t)\rho(t')-1)\sum|\sqrt{Y_{jl}}|>0.
\]
So $\Psi(t,t')\ne0$, and $P((1,2,40),(1,2,40))\ne0$ by the formula in the proof of Theorem~\ref{thm:d98}.
\end{proof}

The bound says that the heaviest body of each triangle has the dominant cross coefficient in each shape. It is a two-triangle form of the T-test of \cite[\S E.9]{Tom26}. We take a heavy third body because it makes the proof short: $\ell_3$ does not depend on $\mu_3$, while $\ell_1$ and $\ell_2$ grow like $\mu_3$, and for large $\mu_3$ the shapes stay away from the collisions $t=0$ and $t=1$ of the third body with the other two. At $\mu=(1,2,7)$ we have checked the same conclusion by computation. At this mass point $S_\mu$ has $34$ roots counted with multiplicity, $32$ distinct, all with $\ell_1\ell_2\ell_3\ne0$, and the minimum of $\rho$ over them is $0.7641079385\ldots>1/\sqrt2$, attained at a root of $N_{11}$, $t\approx-0.47356+0.44477i$. Two independent programs enclose the roots and bound $\rho$, one in ball arithmetic in Arb with certified root isolation and one in exact rational arithmetic with Rouch\'e disks of radius $2^{-120}$. A direct evaluation of all $1024\times256$ signed sums at $\mu=\mu'=(1,2,7)$ gives $|\sum\varepsilon c|/\sum|c|\ge0.4537$, and the bound $\rho\rho'>\frac12$ also holds at $\mu=(1,2,7)$, $\mu'=(1,2,8)$.\cert

\begin{remark}\label{rem:P98set}
A sign matrix $\varepsilon_{jl}=\delta_j\eta_l$ splits the signed sum, for suitable branches, into
\[
\Big(\sum_j\delta_j\mu_j\sqrt{\Lambda_j(t)}\Big)\Big(\sum_l\eta_l\mu'_l\sqrt{\Lambda_l(t')}\Big).
\] Hence, for positive $\mu$ and $\mu'$, $P(\mu,\mu')=0$ whenever $P_{93}(\mu)=0$ or $P_{93}(\mu')=0$, with $P_{93}$ as in Theorem~\ref{thm:d93}. Since $P_{93}$ vanishes at equal masses, $P_{98}(m)=0$ for every $m$ in which three masses are equal.
\end{remark}

\subsection{Diagram 93}\label{ss:d93}
Here $B=\{1,2,3\}$ is the fully $w$-circled triangle and $A=\{4,5,6\}$ the $z$-triangle, in which $4$ is not $z$-circled. Let $\Phi_3=Y_1^2+Y_2^2+Y_3^2-2(Y_1Y_2+Y_2Y_3+Y_3Y_1)$, the product of the four sums $\sqrt{Y_1}\pm\sqrt{Y_2}\pm\sqrt{Y_3}$, and put $P_{93}(\mu)=\Res_t\big(S_\mu(t),\Phi_3(t;\mu)\big)$ with $Y_l=\mu_l^2\Lambda_l(t;\mu)$.

\begin{theorem}\cert\label{thm:d93}
For every singular place with diagram $93$, $P_{93}(m_B)=0$. Up to a constant factor and a power of $\mu_1+\mu_2+\mu_3$, $P_{93}$ is the product $L_1L_2L_3L_4(L_5L_5')^2L_6L_7L_8$ of the polynomials of \cite[\S8.2.1]{AK12}, and $P_{93}(1,2,40)\ne0$.
\end{theorem}

\begin{proof}
By (F1), $x=0$ on the pairs of $A$ and $B$. By (O6), $\zeta=\omega=-2$ on the pairs $(j,l)$ with $j\in\{5,6\}$, $l\in B$, and $\omega_{4l}=-2$. By (F2) and (F3), $b_5,b_6,b_4\ge2$ and $a_l\ge2$ for $l\in B$, and $-2<a_4<2$, since otherwise $4l$ would be a $w$-stroke. So $\zeta_{4l}=a_4$. In the torque $T_A$, the pairs $(4,l)$ satisfy (F4) with exponent $1-\frac12a_4<2$, and the pairs $(j,l)$ with $j=5,6$ give exponent $2$. Hence $\sum_{l\in B}m_l\lc{p_{4l}}{}=0$, and with $\lc{p_{4l}}{}^2=-1/(\hat z_4\hat w_l)$,
\[
\sum_{l\in B}\varepsilon_lm_l\hat w_l^{-1/2}=0
\]
for some signs, the relation \cite[(24)]{AK12}. The leading system of $B$ in both colours is complete, in the sense that the cross terms in the $w$-equations of $B$ at exponent $-2$ and in the $z$-equations at exponent $2$ have exponents at least $1-\frac32a_4>-2$ and $3-\frac12a_4>2$. So $(\hat w_B,\lc{z_B}{2},\hat p_B)$ solves $N(m_B)$, its shape is a root of $S_{m_B}$ by Lemma~\ref{lem:three}, and the displayed relation makes $\Phi_3$ vanish there. As in Theorem~\ref{thm:d98}, $P_{93}(m_B)=0$.

The factorization of $P_{93}$ is computed in $\Q[\mu_1,\mu_2,\mu_3]$ by Singular, one factor of $S_\mu$ at a time.\cert{} The factor $t^2-t+1$ of $S_\mu$ gives $L_5L_5'$ and a power of $M_\mu$; each of the three Lagrange quartics gives a factor of degree $28$ with $433$ terms ($L_6$, $L_7$, $L_8$); each Euler quintic gives a factor of degree $36$ with $565$ terms ($L_1$, $L_2$, $L_3$); and the fourth quintic gives $L_5L_5'$ and a factor of degree $22$ with $264$ terms ($L_4$). The two terms of each factor printed in \cite[p.~574]{AK12} agree with ours. By the proof of Lemma~\ref{lem:dominant}, at $\mu=(1,2,40)$ every root $t$ of $S_\mu$ has $A_3(t)>A_1(t)+A_2(t)$. Since $|\sqrt{Y_l}|=A_l(t)$, no sum $\sqrt{Y_1}\pm\sqrt{Y_2}\pm\sqrt{Y_3}$ vanishes, and $P_{93}(1,2,40)$, a nonzero multiple of the product of $\Phi_3(t;\mu)$ over the roots $t$ of $S_\mu$, is not zero. An exact evaluation shows that $P_{93}(1,2,7)\ne0$ as well.
\end{proof}

The factor $L_5=\frac12\sum(\mu_i-\mu_j)^2$ vanishes at equal masses, where the equilateral shape satisfies the displayed relation. Numerical minimization, which the proof does not use, finds further positive zeros of $P_{93}$ on twelve rays in $\mu$-space besides $(1,1,1)$, but we do not know whether there are others.

\subsection{Diagrams 88 and 94}\label{ss:d88}
In diagram $88$ the binary $\{5,6\}$ is $z$-circled and the four bodies of $K=\{1,2,3,4\}$ are $w$-circled and pairwise joined by $w$-strokes. In diagram $94$ the triangle $\{4,5,6\}$ carries $z$-strokes with circles at $5$, $6$, and $Q=\{1,2,3,4\}$ carries $w$-strokes on all pairs with circles at $1$, $2$, $3$.

For masses $\mu=(\mu_1,\dots,\mu_4)$, let $N_4(\mu)$ be the system of \S\ref{ss:three} for four bodies, in unknowns $X,Y\in\C^4$ and $p_{kl}$:
\[
X_k=\sum_{l\ne k}\mu_lp_{kl}^3(X_k-X_l),\qquad Y_k=\sum_{l\ne k}\mu_lp_{kl}^3(Y_k-Y_l),\qquad p_{kl}^2(X_k-X_l)(Y_k-Y_l)=1.
\]
The \emph{centred system} $\mathrm{KC}(\mu)$ consists of $X_4=0$, the $X$-equations of $N_4(\mu)$ for $k=1,2,3$, the equation $0=\sum_{l\le3}\mu_lp_{4l}^3(X_4-X_l)$, the $Y$-equations for $k=1,2,3$, and the six distance equations. It has no $Y$-equation for body $4$.

\begin{lemma}\label{lem:d88lead}
\begin{enumerate}[label=\textup{(\alph*)}]
\item At a singular place with diagram $88$, put $X_l=\hat w_l$, $Y_l=\lc{z_l}{2}$, $\hat p_{ll'}=\lc{p_{ll'}}{0}$ for $l,l'\in K$ and $\hat p_{jl}=\lc{p_{jl}}{2}$ for $j\in\{5,6\}$, $l\in K$. Then $m_5\hat z_5+m_6\hat z_6=0$, $(X,Y,\hat p_K)$ solves $N_4(m_K)$ with all $X_l\ne0$, $\hat p_{jl}^2\hat z_jX_l=-1$, and
\begin{equation}\label{eq:t88}
\sum_{j\in\{5,6\},\,l\in K}m_jm_l\hat p_{jl}=0.
\end{equation}
\item At a singular place with diagram $94$, put $X_l=\lc{w_l}{-2}$, $Y_l=\lc{z_l}{2}$ for $l\in Q$ and $\hat p$ as in \textup{(a)}. Then $m_5\hat z_5+m_6\hat z_6=0$, $(X,Y,\hat p_Q)$ solves $\mathrm{KC}(m_1,\dots,m_4)$ with $X_1X_2X_3\ne0$, $\hat p_{jl}^2\hat z_jX_l=-1$ for $l\le3$, and
\begin{equation}\label{eq:t94}
\sum_{j\in\{5,6\},\,l\le3}m_jm_l\hat p_{jl}=0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By (F1), $x=0$ on $56$ and on the pairs of $K$, with $\omega=-2$, $\zeta=2$ there. By (O6), $\zeta=\omega=-2$ on the eight pairs between $\{5,6\}$ and $K$, and by (F2), $b_5,b_6\ge2$ and $a_l\ge2$ for $l\in K$. The equations of the bodies of $K$ at exponent $-2$ in $w$ and $2$ in $z$, and their distance equations at exponent $0$, form $N_4(m_K)$, since the cross terms have exponent $4$. The relation $m_5\hat z_5+m_6\hat z_6=0$ is the coefficient of exponent $-2$ in $\sum_km_kz_k=0$, the relation for $\hat p_{jl}$ is (F4), and the sum over $j$ and $l$ is the coefficient of exponent $2$ in $T_{\{5,6\}}$.
(b) By (F1) and (O6), $x=0$ on all strokes and $\zeta=\omega=-2$ on $\{5,6\}\times\{1,2,3\}$. By (F2) and (F3), $b_5,b_6\ge2$, $a_1,a_2,a_3\ge2$, $a_4\ge2$ ($z_4=z_1-z_{14}$) and $b_4\ge2$ ($w_4=w_5-w_{54}$). So $X_4=0$. The $w$-equations of $1,2,3$ at exponent $-2$, their $z$-equations at exponent $2$ (with $\lc{z_{l4}}{2}=Y_l-Y_4$) and the distance equations form $\mathrm{KC}$. The $w$-equation of body $4$ at exponent $-2$ has the terms $W_{4l}$, $l\le3$, of exponent $-2$ and the terms $W_{4j}$, $j=5,6$, of exponent $2$, and gives the equation of the centre. The $z$-equation of body $4$ at exponent $2$ contains subleading terms of the triangle and is not used. In $T_{\{5,6\}}$ the pairs $(j,l)$, $l\le3$, give exponent $2$ by (F4). By Lemma~\ref{lem:rewrite} with $o=4$, the pairs $(j,4)$ contribute $m_4(w_4B_z-z_4B_w)$ with $B_z=\sum_{l\le3}m_lZ_{4l}$ and $B_w=w_4-A_w$ of exponent at least $2$, although each $W_{4l}$ has exponent $-2$. So this contribution has exponent at least $4$.
\end{proof}

\begin{lemma}\label{lem:Ttest}
\begin{enumerate}[label=\textup{(\alph*)}]
\item In \textup{(a)} of Lemma~\ref{lem:d88lead}, if $m_k|X_k|^{-1/2}>\sum_{l\in K,\,l\ne k}m_l|X_l|^{-1/2}$ for some $k\in K$, then \eqref{eq:t88} fails for every choice of the signs of the $\hat p_{jl}$ and all $m_5,m_6>0$.
\item In \textup{(b)}, with $\beta_l=m_l/\sqrt{X_l}$ for fixed branches and $\rho=(m_6/m_5)^{3/2}$, \eqref{eq:t94} holds for some signs of the $\hat p_{jl}$ if and only if $\sum_{l\le3}\varepsilon_l\beta_l(1+is_l\rho)=0$ for some $\varepsilon,s\in\{\pm1\}^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\hat z_5=cm_6$, $\hat z_6=-cm_5$ with $c\ne0$. Then $\hat p_{6l}/\hat p_{5l}=\pm(\hat z_5/\hat z_6)^{1/2}=\pm i(m_6/m_5)^{1/2}$, so $m_l(m_5\hat p_{5l}+m_6\hat p_{6l})=m_lm_5\hat p_{5l}(1\pm i\rho)$, with $|\hat p_{5l}|=|cm_6X_l|^{-1/2}$. (a) The $l$-th group has modulus $K'm_l|X_l|^{-1/2}$ with $K'=|c|^{-1/2}(m_5m_6)^{-1/2}(m_5^3+m_6^3)^{1/2}$, independent of $l$ and of the signs, and the dominant group cannot be cancelled. (b) The sum is $m_5(-cm_6)^{-1/2}\sum_l\varepsilon_l\beta_l(1+is_l\rho)$.
\end{proof}

The inequality in (a) is the T-test of \cite[\S E.9]{Tom26} for a cluster of four bodies, and (b) is the reduction of \cite[\S8.2]{AK12}. The test in (a) does not involve the binary masses and is invariant under rotation. For the computations we use the following systems. For $N_4$: the slice $X_1-X_2=1$, the unknowns $v=(X_2,X_3,Y_1,Y_2,Y_3,p_{12},\dots,p_{34})$, and $X_4$, $Y_4$ eliminated by the centre of mass. The system $S_{12}$ consists of the $X$- and $Y$-equations of bodies $1,2,3$ and the six distance equations, and $S_{11}$ omits the $Y$-equation of body $3$. Let $\mathrm{Xeq}_k=X_k-\sum_{l\ne k}\mu_lp_{kl}^3(X_k-X_l)$ and $\mathrm{Yeq}_k$ likewise. Since $\sum_k\mu_k(Y_k\,\mathrm{Xeq}_k-X_k\,\mathrm{Yeq}_k)=0$ identically, $\mu_3(X_4-X_3)\mathrm{Yeq}_3$ lies in the ideal of $S_{11}$, and $X_4-X_3$ is invertible modulo the distance equation of $34$. So $S_{11}$ and $S_{12}$ generate the same ideal when $\mu_3$ and $\mu_4$ are units. For $\mathrm{KC}$: the slice $X_1=1$, the twelve unknowns $X_2,X_3,Y_1,\dots,Y_4,p_{12},\dots,p_{34}$, and the system $\mathrm{KC}_{12}$ of the four $X$-equations, the $Y$-equations of bodies $1,2$ and the six distances, which generates the same ideal as $\mathrm{KC}$ when $\mu_3$ is a unit, by the same torque identity. In the coordinates $U_k=Y_k-Y_4$ $(k\le3)$, with $U_4=0$, the $Y$-equation of body $1$ reads $Y_4=-U_1+\sum_{l\ne1}\mu_lp_{1l}^3(U_1-U_l)$. Substituting this into the $Y$-equations of bodies $2$ and $3$ gives a system $\mathrm{KC}'$ of twelve equations in the eleven unknowns $X_2,X_3,U_1,U_2,U_3,p_{12},\dots,p_{34}$: the four $X$-equations, these two $Y$-equations and the six distances. Its coordinate ring is isomorphic to that of $\mathrm{KC}$.

\begin{lemma}\label{lem:goodred}
Let $p$ be a prime, $\mu_0\in\Z^4$, $\cO=\Z[\mu]_{\mathfrak m}$ with $\mathfrak m=(p,\mu-\mu_0)$, and let $I\subseteq\cO[v]$ be an ideal. Let $\xi_1,\dots,\xi_N$ be polynomials in $v$ over $\cO$ that are units modulo $I$, such that each $v_i$ is congruent modulo $I$ to a polynomial in $\xi$ over $\cO$, and let $G\subseteq I$ be a finite set of polynomials in $\xi$. Suppose that all coefficients of the polynomials in $G$ are units of $\cO$. Let $\Sigma$ be a fan with support the tropical prevariety of $G$ that contains all faces of its cones and on the relative interior of each cone of which the initial form of each $g\in G$ is constant. Suppose that for each cone $\Gamma$ of $\Sigma$ that meets $\{w:\min_iw_i<0\}$, the initial forms of $G$ at a relative interior point of $\Gamma$, reduced modulo $\mathfrak m$, that is, specialized at $\mu=\mu_0$ and reduced modulo $p$, have no common zero in $(\bar\F_p^*)^N$. Then $\cO[v]/I$ is a finite $\cO$-module.
\end{lemma}

\begin{proof}
It suffices that each $v_i$ is integral over $\cO$ modulo each minimal prime $\mathfrak q$ of $I$, since a product of monic relations modulo the minimal primes is nilpotent modulo $I$. Let $\cO'$ be the image of $\cO$ in $R'=\cO[v]/\mathfrak q$, a local domain with maximal ideal $\mathfrak m'$, and suppose $y=v_i$ is not integral over $\cO'$. Then $\mathfrak m'\cO'[1/y]+(1/y)$ is a proper ideal: a relation $1=a_0+a_1y^{-1}+\dots+a_ry^{-r}$ with $a_0\in\mathfrak m'$ would make $y$ integral, since $1-a_0$ is a unit. A maximal ideal $\mathfrak n$ containing it gives a Noetherian local domain $\cO'[1/y]_{\mathfrak n}$ that dominates $\cO'$, and a discrete valuation $\nu$ of the fraction field of $R'$ dominating it \cite[II, 7.1.7]{EGA2}. Then $\nu(y)<0$, $\nu\ge0$ on $\cO'$, the residue field $\kappa$ of $\nu$ is an extension of $\F_p$, and the masses have residues $\mu_0$ modulo $p$. The point $\xi$ of the generic point of $R'$ has $w=\nu(\xi)\in\Z^N$ with some $w_i<0$, because $\nu(y)<0$ and $y$ is congruent modulo $I\subseteq\mathfrak q$ to a polynomial in $\xi$ over $\cO$. Each $g\in G$ vanishes at $\xi$ and has unit coefficients, so its terms of least weight $w$ cancel. Hence $w$ lies in the prevariety, and the initial forms of $G$ at $w$, reduced modulo $\mathfrak m$, vanish at the residues in $\kappa$ of the $\xi_i\pi^{-w_i}$, where $\pi$ is a uniformizer of $\nu$. These residues are nonzero. So the ideal of $\F_p[\xi,t]$ generated by the reduced initial forms and $1-t\prod_i\xi_i$ has a zero over $\kappa$, hence is proper, and by the Nullstellensatz it has a zero over $\bar\F_p$: the reduced initial forms have a common zero in $(\bar\F_p^*)^N$. The point $w$ lies in the relative interior of a cone of $\Sigma$ that meets $\{\min w_i<0\}$, and the initial forms are constant on that relative interior. This contradicts the hypothesis.
\end{proof}

\begin{lemma}\cert\label{lem:d88comp}
Let $\mu_0=(1,2,3,30)$ and $p=65521$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The hypotheses of Lemma~\ref{lem:goodred} hold for the ideal of $S_{12}$ and for the ideal of $\mathrm{KC}_{12}$, with $17$ coordinates $\xi$ (the differences of the positions in each colour and the $p_{kl}$), with $G$ of $30$ and of $101$ polynomials, respectively, and with prevarieties of $2149$ and $224$ cones, of which $2148$ and $223$, respectively, meet $\{\min w_i<0\}$.
\item $\dim_{\F_p}\F_p[v]/\langle S_{12}(\mu_0)\rangle=20{,}316$ and $\dim_{\F_p}\F_p[v']/\langle\mathrm{KC}'(\mu_0)\rangle=4788$, where $v'$ are the unknowns of $\mathrm{KC}'$.
\item There are $20{,}316$ pairwise disjoint boxes in $\C^{11}$, each containing exactly one zero of $S_{11}(\mu_0)$, at which the Jacobian is invertible and $X_3-X_4\ne0$, and on each of which the test of Lemma~\ref{lem:Ttest}\textup{(a)} holds for some $k$ with $m_k|X_k|^{-1/2}-\sum_{l\ne k}m_l|X_l|^{-1/2}\ge0.1756\sum_lm_l|X_l|^{-1/2}$.
\item There are $4788$ pairwise disjoint boxes in $\C^{12}$, each containing exactly one zero of $\mathrm{KC}_{12}(\mu_0)$, at which the Jacobian is invertible and $X_3\ne0$, and on each of which, for $(m_5,m_6)=(1,2)$, all $32$ sums of Lemma~\ref{lem:Ttest}\textup{(b)} have modulus at least $1.47\cdot10^{-6}(1+\rho^2)^{1/2}\sum_l|\beta_l|$.
\end{enumerate}
\end{lemma}

\begin{proof}[Description of the computations]
(a) The polynomials of $G$ are the linear relations among the differences, the equations of the bodies, the distance equations, torques $T_J$, subset sums and the identity of Lemma~\ref{lem:U}(a), written in the coordinates $\xi$, and for $\mathrm{KC}$ also the eliminations of $Y_4$ through the $Y$-equation of each of the bodies $1,2,3$. Each lies in the ideal by an explicit identity over $\Z[\mu,1/M,1/\mu_4]$. A symbolic check shows that no coefficient vanishes at $\mu_0$ modulo $p$ ($354$ and $1133$ terms). The prevarieties are computed by gfan. The listed cones are all faces of the common refinement, so the initial forms are constant on their relative interiors. Since the distance equations force $2w_{p_{kl}}+w_{X_{kl}}+w_{Y_{kl}}=0$, the prevariety meets the nonnegative orthant only at $0$. For each cone that meets $\{\min w_i<0\}$, the initial system at a relative interior point is saturated by the product of the coordinates and found to be the unit ideal over $\F_p$ in Singular. (b) Gr\"obner bases modulo $p$ in msolve, and the count of standard monomials of the leading ideal. (c), (d) Krawczyk's test \cite{Kra69} in ball arithmetic (Arb), at $256$ and $384$ bits, on boxes of radius below $6\cdot10^{-47}$ and $5\cdot10^{-54}$, respectively, around approximate zeros. The inequalities are lower bounds in ball arithmetic. The Arb programs do not test that the boxes are pairwise disjoint, but the two checks of Table~\ref{tab:verif2} do.
\end{proof}

Section~\ref{sec:verification} lists the checks of these computations. By (a) and Lemma~\ref{lem:goodred}, the coordinate rings of $S_{12}(\mu_0)$ and $\mathrm{KC}_{12}(\mu_0)$ over $\Z_{(p)}$, obtained by the base change $\mu\mapsto\mu_0$ from $\cO$, are finite $\Z_{(p)}$-modules. Their fibres over $\F_p$ have the dimensions in (b), since $\mu_3$ is a unit modulo $p$, so that $\mathrm{KC}_{12}$, $\mathrm{KC}$ and $\mathrm{KC}'$ have isomorphic coordinate rings. By Nakayama's lemma the two systems have at most $20{,}316$ and $4788$ complex zeros at $\mu_0$, respectively, so the boxes of (c) and (d) contain all of them.

\begin{theorem}\label{thm:d88}
There are nonzero polynomials $P_{88},P_{94}\in\Z[\mu_1,\dots,\mu_4;\mu_5,\mu_6]$ with the following properties. If a singular place has diagram $88$ with $z$-binary $\{a,b\}$ and $w$-cluster $K=\{1,\dots,6\}\setminus\{a,b\}$, then $P_{88}(m_K;m_a,m_b)=0$. If a singular place has diagram $94$ with the labelling of Table~\ref{tab:ten}, then $P_{94}(m_1,m_2,m_3,m_4;m_5,m_6)=0$.
\end{theorem}

\begin{proof}
Let $V\subseteq\{\mu\in\C^4:\mu_4\ne0\}\times\C^{11}$ be the zero set of $S_{12}$, whose coefficients involve $1/\mu_4$, over the space of the masses $\mu$. By Lemmas~\ref{lem:goodred} and~\ref{lem:d88comp}(a), $R=\cO[v]/\langle S_{12}\rangle$ is a finite $\cO$-module, so by Nakayama's lemma $\dim_{\Q(\mu)}R\otimes\Q(\mu)\le\dim_{\F_p}R/\mathfrak mR=20{,}316$ (Lemma~\ref{lem:d88comp}(b)). Hence there are $d\le20{,}316$ and a dense Zariski-open set $W\subseteq\{\mu_4\ne0\}$ over which all fibres of $V$ have exactly $d$ points. By Lemma~\ref{lem:d88comp}(c) and the implicit function theorem for $S_{11}$, there are a neighbourhood $N$ of $\mu_0$ and $20{,}316$ disjoint analytic branches of zeros of $S_{12}$ over $N$. For $\mu\in N\cap W$ the fibre contains these branches and has $d\le20{,}316$ points, so $d=20{,}316$ and the fibre consists of the branches. The test of Lemma~\ref{lem:Ttest}(a) holds on each branch at $\mu_0$ with a positive margin, hence on a smaller neighbourhood $N'$. By Lemma~\ref{lem:Ttest}(a), for $\mu\in N'\cap W\cap\R^4$ and all $m_5,m_6>0$ the leading data of Lemma~\ref{lem:d88lead}(a) do not exist.

Let $\mathrm{Bad}\subseteq\C^6$ be the set of $(\mu,m_5,m_6)$ for which the leading data of Lemma~\ref{lem:d88lead}(a) exist, with any signs. It is the projection of a constructible set defined over $\Q$, hence constructible. It misses $(N'\cap W\cap\R^4)\times\R_{>0}^2$, which contains a nonempty open subset of $\R^6$, since the real points of $\C^4\setminus W$ are nowhere dense in $\R^4$. A constructible set that is Zariski dense in $\C^6$ contains a nonempty Zariski-open set, whose real points are dense in $\R^6$. So the Zariski closure of $\mathrm{Bad}$ is a proper subvariety defined over $\Q$. We take for $P_{88}$ a nonzero integer polynomial vanishing on it. Other labellings follow by permuting the masses, and the exchange of the colours gives the same leading system with $z$ and $w$ exchanged.

For diagram $94$ the same argument applies to $\mathrm{KC}_{12}$ with the count $4788$ and Lemma~\ref{lem:d88comp}(d): the $32$ sums of Lemma~\ref{lem:Ttest}(b) are continuous along the branches and bounded away from zero at $(\mu_0,1,2)$, so they do not vanish on a neighbourhood of $(\mu_0,1,2)$ in $\C^4\times\R_{>0}^2$, intersected with $W\times\R_{>0}^2$.
\end{proof}

Note that for $\mu_0$ the test of Lemma~\ref{lem:Ttest}(a) holds at every solution of $N_4$, whereas the same test over the bodies $1,2,3$ fails at $1092$ of the $4788$ solutions of $\mathrm{KC}$.\cert{} For this reason we test the sums of Lemma~\ref{lem:d88comp}(d) at a single ratio of the binary masses. At $36$ solutions of $\mathrm{KC}$ the smallest of the $32$ sums has relative margin below $10^{-4}$ in the sense of Lemma~\ref{lem:d88comp}(d). These solutions have $|Y_4|>5\cdot10^3$, and there $|Y_l/Y_4|<3\cdot10^{-5}$ for $l\le3$.\cert{} At these solutions the equation of the centre, which reads $\sum_{l\le3}\varepsilon_lm_lX_l^{-1/2}(1-Y_l/Y_4)^{-3/2}=0$ for suitable signs, is close to $\sum_{l\le3}\varepsilon_lm_lX_l^{-1/2}=0$, which says that a sum of Lemma~\ref{lem:Ttest}(b) with $s_1=s_2=s_3$ vanishes.

\section{Diagrams with a cluster of four bodies without circles}\label{sec:k4}

In this section we treat diagrams $64$ and $66$. In both, the bodies of $K=\{3,4,5,6\}$ are pairwise joined by $z$-strokes and none is $z$-circled. In diagram $64$ the $w$-strokes form the binary $12$, and in diagram $66$ the triangle $\{1,2,6\}$. In both, $1$ and $2$ are the $w$-circled bodies. As in Section~\ref{sec:ak50}, $m\in(\R_{>0})^6$, $C\subseteq Y_m$ is an irreducible curve, $P$ is a singular place, the results are stated for the labelling of Table~\ref{tab:ten}, and $U\not\equiv0$ is not assumed.

\subsection{Leading systems}

\begin{lemma}\label{lem:d64type}
At a singular place with diagram $64$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item on the six pairs of $K$, $\zeta=3x-2$ and $\omega=2-x$ with a common $x$, $0<x<1$;
\item $\zeta_{12}=2$, $\omega_{12}=-2$, $x_{12}=0$;
\item $\omega_{jk}=-2$ and $\zeta_{jk}=a_k<2$ for $j\in\{1,2\}$, $k\in K$;
\item $b_1=b_2=-2$, $a_1,a_2\ge2$, and for $k\in K$, $b_k>-2$ and $3x-2\le a_k<2$, with equality for at least three $k\in K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By (E3) and the remark after Lemma~\ref{lem:rules}, $\zeta$, $\omega$ and $x$ are equal on the six pairs, and (O3), (O4) give $\zeta=3x-2$, $\omega=2-x$, $0\le x<1$. If $x=0$, then $\zeta_{kl}=-2$, so $k$ or $l$ would be $z$-circled. (b) is (F1) with the colours exchanged. (c), (d) The bodies $1$, $2$ are the $w$-circled ones, so $\omega_{jk}=-2$ by (O6). Since $jk$ is not a $w$-stroke, $\zeta_{jk}<2$ by (O6) and (O1). In the $z$-equation of $j$ the term $Z_{12}$ has exponent $2$ and the terms $Z_{jk}$ have exponent $3-\frac12\zeta_{jk}>2$, so $a_j\ge2$, and then $a_k\le\zeta_{jk}<2\le a_j$ gives $\zeta_{jk}=a_k$. Let $a_*=\min_Ka_k$. If $a_*<3x-2$, all bodies of $K$ have exponent $a_*$ and a common leading coefficient $c\ne0$, since $\zeta_{kl}=3x-2>a_*$ on $K$, and the coefficient of exponent $a_*$ in $\sum_km_kz_k=0$ is $c\sum_{k\in K}m_k\ne0$. So $a_k\ge3x-2$, and two bodies with $a_k,a_l>3x-2$ would give $\zeta_{kl}>3x-2$.
\end{proof}

\begin{lemma}\label{lem:d64centre}
At a singular place with diagram $64$, $a_k=3x-2$ for all $k\in K$.
\end{lemma}

\begin{proof}
Suppose $a_{k_0}>3x-2$ for some $k_0\in K$. By Lemma~\ref{lem:d64type}(d) it is the only such body. For $j\in\{1,2\}$ and $k\in K$, (F4) applies to the pair $(k,j)$, since $a_k<a_j$, $b_j<b_k$ and $a_j+b_k>a_k+b_j$. In the torque $T_{\{1,2\}}$ the term of the pair $jk$ therefore has exponent $1-\frac12a_k$ and leading coefficient $m_jm_k\lc{p_{jk}}{}$. The least exponent, $1-\frac12a_{k_0}$, is attained only by the pairs $(j,k_0)$, and its coefficient is $m_{k_0}(m_1\lc{p_{1k_0}}{}+m_2\lc{p_{2k_0}}{})$. This is not zero by Lemma~\ref{lem:binary} with the colours exchanged and the binary $\{1,2\}$ in place of $\{5,6\}$.
\end{proof}

For four masses $\mu=(\mu_1,\dots,\mu_4)$, let $E_4(\mu)$ be the system
\[
\sum_{l\ne k}\mu_lP_{kl}^3(\xi_k-\xi_l)=0,\qquad\sum_{l\ne k}\mu_lP_{kl}^3(\eta_k-\eta_l)=0\quad(k=1,\dots,4),\qquad P_{kl}^2(\xi_k-\xi_l)(\eta_k-\eta_l)=1,
\]
in $\xi,\eta\in\C^4$ and $P_{kl}$. Its solutions are complex equilibria of four bodies in both colours.

\begin{lemma}\label{lem:d64lead}
At a singular place with diagram $64$, put $\xi_k=\lc{z_k}{3x-2}$, $\eta_{kl}=\lc{w_{kl}}{2-x}$ and $P_{kl}=\lc{p_{kl}}{-x}$ for $k,l\in K$. Then $\eta_{kl}=\eta_k-\eta_l$ for some $\eta\in\C^K$, all $\xi_k-\xi_l$, $\eta_{kl}$ and $P_{kl}$ are nonzero, and $(\xi,\eta,P)$ solves $E_4(m_K)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:d64centre}, $\zeta_{kl}=3x-2$ exactly, so $\xi_k-\xi_l=\lc{z_{kl}}{3x-2}\ne0$. Also $\omega_{kl}=2-x$ exactly, so $\eta_{kl}\ne0$, and $\eta_{kl}+\eta_{lj}=\eta_{kj}$. The distance equations at exponent $0$ give $P_{kl}^2(\xi_k-\xi_l)\eta_{kl}=1$. In the $z$-equation of $k\in K$, the terms $Z_{kl}$, $l\in K$, have exponent $-2$ and coefficient $P_{kl}^3(\xi_k-\xi_l)$, the terms $Z_{kj}$, $j=1,2$, have exponent $4-\frac32x>-2$, and $a_k>-2$. At exponent $-2$ this gives $\Phi^\xi_k:=\sum_lm_lP_{kl}^3(\xi_k-\xi_l)=0$. In the $w$-equation of $k$, the terms $W_{kl}$, $l\in K$, have exponent $2-4x$ and coefficient $P_{kl}^3\eta_{kl}$, and the terms $W_{kj}$ have exponent $(2-4x)+(2-\frac12x)$. So $\lc{w_k}{2-4x}=\Phi^\eta_k:=\sum_lm_lP_{kl}^3\eta_{kl}$. If $b_k>2-4x$ for all $k\in K$, then $\Phi^\eta_k=0$. Otherwise some $b_k\le2-4x<2-x=\omega_{kl}$, so all bodies of $K$ have the same exponent $b_k$ and the same leading coefficient $c'\ne0$. If $b_k<2-4x$, the $w$-equation at exponent $b_k$ gives $c'=0$. If $b_k=2-4x$, then $\Phi^\eta_l=c'$ for all $l\in K$, while $\sum_{k\in K}m_k\Phi^\eta_k=0$ by antisymmetry, so $c'\sum_{k\in K}m_k=0$. Both are impossible.
\end{proof}

The leading system uses both colours, each at its own order: $z$ at exponent $-2$, $w$ at exponent $2-4x$, the distances at $0$. A count of equations and unknowns suggests that $E_4$ is overdetermined by one equation. By the two momentum identities and the torque identity, at most five of its eight force equations are independent, so it has at most eleven independent equations. Its $14$ unknowns modulo the symmetries $(\xi,\eta,P)\mapsto(\lambda s\xi,\lambda s^{-1}\eta,\lambda^{-1}P)$ and the translations of $\xi$ and $\eta$ leave ten. We will show in Proposition~\ref{prop:E4} that $E_4$ has no solution at generic masses.

\begin{lemma}\label{lem:d66type}
At a singular place with diagram $66$, let $S=\{3,4,5\}$. Then \textup{(a)} of Lemma~\ref{lem:d64type} holds. On $12$, $16$, $26$, $\omega=-2$, $\zeta=2$ and $x=0$. For $j\in\{1,2\}$ and $k\in S$, $\omega_{jk}=-2$ and $\zeta_{jk}=a_k=3x-2$. Moreover $b_1=b_2=-2$, $b_k>-2$ for $k\in K$, and $a_1,a_2,a_6\ge2$. Hence $\lc{z_6}{3x-2}=0$ and $\sum_{k\in S}m_k\lc{z_k}{3x-2}=0$.
\end{lemma}

\begin{proof}
(a) as before. On the $w$-triangle $\{1,2,6\}$, (F1) with the colours exchanged gives $x=0$, $\omega=-2$, $\zeta=2$. As in Lemma~\ref{lem:d64type}, $\omega_{jk}=-2$, $\zeta_{jk}<2$ and $a_j\ge2$ for $j=1,2$, $k\in S$, and $\zeta_{jk}=a_k$. By (F3), $a_6\ge2$. For $k\in S$, $\zeta_{k6}=3x-2$ and $a_k<2\le a_6$, so $a_k=3x-2$. At exponent $3x-2$ only the bodies of $S$ appear in $\sum_km_kz_k=0$.
\end{proof}

\begin{lemma}\label{lem:d66lead}
At a singular place with diagram $66$, put $\xi_k=\lc{z_k}{3x-2}$ ($\xi_6=0$), $\eta_{kl}=\lc{w_{kl}}{2-x}=\eta_k-\eta_l$ and $P_{kl}=\lc{p_{kl}}{-x}$ for $k,l\in K$. Then the differences $\xi_k-\xi_l$, the $\eta_{kl}$ and the $P_{kl}$ are nonzero, and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P_{kl}^2(\xi_k-\xi_l)\eta_{kl}=1$ for the six pairs of $K$;
\item $\Phi^\xi_k=0$ for all $k\in K$;
\item $\Phi^\eta_k=c$ for $k\in S$, with $c\in\C$ independent of $k$, possibly $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) as in Lemma~\ref{lem:d64lead}. (ii) For $k\in S$ as there. For $k=6$ the terms $Z_{6j}$, $j=1,2$, have exponent $2$ and $a_6\ge2$, so the coefficient of exponent $-2$ is $\Phi^\xi_6=0$. (iii) For $k\in S$, $\lc{w_k}{2-4x}=\Phi^\eta_k$. If $b_k>2-4x$ for all $k\in S$, then $c=0$. Otherwise, as in Lemma~\ref{lem:d64lead}, all bodies of $K$ have exponent $b_k=2-4x$ and a common coefficient $c'$, and $\Phi^\eta_k=c'$ for $k\in S$. The $w$-equation of body $6$ at exponent $2-4x$ contains subleading terms of $W_{61}$, $W_{62}$ and is not used.
\end{proof}

Renumber $K$ as $1,2,3,4$ with the centre $6$ last, and let $\mu=(m_3,m_4,m_5,m_6)$. We call $C_4(\mu)$ the system of (i), (ii), (iii), $\xi_4=0$ and $\sum_{k\le3}\mu_k\xi_k=0$, in the unknowns $\xi,\eta,P,c$: a cluster of four bodies with body $4$ at its centre, in equilibrium in the colour $z$ and with the same force $c$ on the three other bodies in the colour $w$. If $c=0$, then $\Phi^\eta_4=0$ as well, by antisymmetry, and the solution solves $E_4(\mu)$.

\subsection{The four-body equilibria}\label{ss:E4}
The system $E_4$ is the leading system of the fully edged four-body diagram of \cite[\S5.5]{AK12}. In that section Albouy and Kaloshin call its mass condition complicated and do not discuss it. Aquino-Michaels \cite[Lemmas~5.3--5.5 and Theorem~5.6]{AM26} proves that the fully balanced four-body core of diagrams $63$, $65$ and $67$, which is the system $E_4$, is confined to a proper algebraic subset of masses. His reduction is of the same kind as Lemma~\ref{lem:E4} below: a rank-one equilibrium stress in the non-collinear case, where he then uses the Cayley--Menger relation, and sign classes in the collinear case. For diagrams $64$ and $66$, whose cores he describes as not fully balanced, he confines the collinear case and leaves the non-collinear case open \cite[Rem.~5.7]{AM26}, and he asks for centred next-scale models of them \cite[Problem~8.2]{AM26}. Lemmas~\ref{lem:d64lead} and~\ref{lem:d66lead} give their leading systems. We give the reduction in the form we use.

\begin{lemma}\label{lem:E4}
For each of the $3^6$ symmetric patterns $\varepsilon=(\varepsilon_{kl})$ of cube roots of unity, the powers of $\mathrm{j}=e^{2\pi i/3}$, and each of the $2^6$ antisymmetric patterns $\sigma=(\sigma_{kl})$ of signs, let $A_k=\sum_{l\ne k}\varepsilon_{kl}\mu_lq_l$ and
\[
\mathcal F_\varepsilon=\Big\{q_j^2A_k-q_k^2A_j\ (j<k),\ \sum_k\mu_kq_k^3\Big\},\qquad \mathcal G_\sigma=\Big\{\sum_{l\ne k}\sigma_{kl}\mu_l\prod_{j\ne k,l}(\xi_k-\xi_j)^2\ (k=1,\dots,4)\Big\},
\]
seven cubic forms in $q\in\mathbb P^3$ and four quartic forms in $(\xi_2:\xi_3:\xi_4)\in\mathbb P^2$ with $\xi_1=0$. If $\mu_1\mu_2\mu_3\mu_4\ne0$ and $E_4(\mu)$ has a solution, then for some pattern the forms $\mathcal F_\varepsilon$ or $\mathcal G_\sigma$ have a common zero.
\end{lemma}

\begin{proof}
Let $L$ be the matrix with $L_{kl}=\mu_lP_{kl}^3$ for $k\ne l$ and zero row sums. The equations of $E_4$ say $L\xi=L\eta=0$, and $L\mathbf1=0$. The span $V$ of $\mathbf1,\xi,\eta$ has dimension at least $2$, since $\xi$ is not constant.

If $\dim V=3$, then $\rank L\le1$, and $L\ne0$. The matrix $L\,\mathrm{diag}(\mu)^{-1}$ is symmetric of rank one, so $P_{kl}^3=u_ku_l$ for $k\ne l$ with all $u_k\ne0$. Then $L\mathbf1=0$, $L\xi=0$ and $L\eta=0$ give $\sum\alpha_k=\sum\alpha_k\xi_k=\sum\alpha_k\eta_k=0$ with $\alpha_k=\mu_ku_k$. For $d_{kl}=(\xi_k-\xi_l)(\eta_k-\eta_l)=P_{kl}^{-2}$ this gives $\sum_l\alpha_ld_{kl}=\sum_l\alpha_l\xi_l\eta_l=:-\beta$ for each $k$. With $q_k^3=u_k$ we have $P_{kl}=\varepsilon_{kl}q_kq_l$ for cube roots of unity $\varepsilon_{kl}$, and $d_{kl}=\varepsilon_{kl}q_k^{-2}q_l^{-2}$. So $A_k=-\beta q_k^2$ for all $k$, and $\sum_k\mu_kq_k^3=\sum_k\alpha_k=0$: $q$ is a common zero of $\mathcal F_\varepsilon$.

If $\dim V=2$, then $\eta=\lambda\xi+\theta\mathbf1$ with $\lambda\ne0$, so $P_{kl}(\xi_k-\xi_l)=\sigma_{kl}\kappa$ with $\kappa^2=1/\lambda$ and $\sigma$ antisymmetric. The $\xi$-equations become $\kappa^3\sum_{l\ne k}\sigma_{kl}\mu_l(\xi_k-\xi_l)^{-2}=0$. After a translation $\xi_1=0$ and multiplication by $\prod_{j\ne k}(\xi_k-\xi_j)^2$, the point $(\xi_2:\xi_3:\xi_4)$ is a common zero of $\mathcal G_\sigma$.
\end{proof}

\begin{lemma}\cert\label{lem:E4cert}
At $\mu=(1,1,1,1)$ no $\mathcal F_\varepsilon$ has a common zero in $\mathbb P^3$, and no $\mathcal G_\sigma$ has a common zero in $\mathbb P^2$.
\end{lemma}

\begin{proof}
\emph{The forms $\mathcal F_\varepsilon$.} At equal masses $A=Eq$, where $E=(\varepsilon_{kl})$ has zero diagonal. At a common zero $q$ of $\mathcal F_\varepsilon$ the vectors $A$ and $q\circ q=(q_k^2)_k\ne0$ are proportional, so $A=-\beta\,q\circ q$ for some $\beta\in\C$, and $\sum_kq_k^3=0$. If $\beta=0$, then $Eq=0$. If $\beta\ne0$, then $p=-\beta q\ne0$ satisfies $Ep=p\circ p$ and $\sum_kp_k^3=0$. Write $\varepsilon_{kl}=\mathrm j^{e_{kl}}$. The substitution $q_l\mapsto\mathrm j^{c_l}q_l$ maps the common zeros of $\mathcal F_\varepsilon$ to those of $\mathcal F_{\varepsilon'}$ with $e'_{kl}=e_{kl}-c_k-c_l$. These substitutions act freely on the $729$ patterns, so they have $9$ orbits. The triple $(e_{12}+e_{34},e_{13}+e_{24},e_{14}+e_{23})$ modulo $(1,1,1)$ is constant on the orbits and takes $9$ values, so it separates them. Relabelling the bodies permutes its entries, and complex conjugation, which maps common zeros to common zeros, negates them. So it suffices to treat three patterns, with the triples $(0,0,0)$, $(0,0,1)$ and $(0,1,2)$:
\begin{enumerate}[label=\textup{(\Roman*)}]
\item all $e_{kl}=0$. Then $E=J-I$ is invertible. If $Ep=p\circ p$, then $p_k^2+p_k=S:=\sum_lp_l$ for all $k$, so each $p_k$ is a root $r_1$ or $r_2$ of $r^2+r-S$, and $r_1+r_2=-1$. If all $p_k$ equal $r$, then $r(r-3)=0$ and $r\ne0$, so $\sum p_k^3=108$. If three of them equal $r_1$ and one equals $r_2$, then $r_1r_2=-S$ gives $r_1^2-r_1+1=0$ and $\sum p_k^3=3r_1^3+r_2^3=-3\mp3\sqrt3\,i$. If two equal $r_1$ and two equal $r_2$, then $S=-2$, $r_1r_2=2$ and $\sum p_k^3=2(r_1^3+r_2^3)=10$.
\item $e_{14}=1$ and all other $e_{kl}=0$. Then $E$ is invertible, and $Ep=p\circ p$ reads $p_2+p_3+\mathrm jp_4=p_1^2$, $p_1+p_3+p_4=p_2^2$, $p_1+p_2+p_4=p_3^2$, $\mathrm jp_1+p_2+p_3=p_4^2$. Subtracting gives $(p_2-p_3)(p_2+p_3+1)=0$ and $(p_1-p_4)(p_1+p_4+\mathrm j)=0$. If $p_2=p_3=a$ and $p_1=p_4=b$, then $a^3+b^3=0$, and $b\ne0$ since $p\ne0$, so $a=-\zeta b$ with $\zeta^3=1$. The second and the first equation give $b=(2-\zeta)\zeta$ and $b=\mathrm j-2\zeta$, so $\zeta^2-4\zeta+\mathrm j=0$, which fails for $\zeta=1,\mathrm j,\mathrm j^2$. If $p_2=p_3=a$ and $p_1+p_4=-\mathrm j$, then $a^2-a+\mathrm j=0$ and $p_1p_4=\mathrm j^2-2a$, so $\sum p_k^3=2a^3+2-6\mathrm ja$, which equals $2a(1-4\mathrm j)+2-2\mathrm j$ because $a^2=a-\mathrm j$, and vanishes only for $a=(\mathrm j-1)/(1-4\mathrm j)$. For this value $a^2-a+\mathrm j=(21-3\mathrm j)/(1-4\mathrm j)^2\ne0$. The case $p_2+p_3=-1$, $p_1=p_4=b$ is the same with $b=(\mathrm j-1)/(\mathrm j^2-4)$ and $b^2-\mathrm jb+1=(21-3\mathrm j)/(\mathrm j^2-4)^2\ne0$. If $p_2+p_3=-1$ and $p_1+p_4=-\mathrm j$, then $p_2p_3=-\mathrm j^2$, $p_1p_4=-\mathrm j$ and $\sum p_k^3=4+6\mathrm j\ne0$.
\item $e_{12}=e_{34}=0$, $e_{13}=e_{24}=2$, $e_{14}=e_{23}=1$. Then $E$ has the eigenvectors $\chi_0=(1,1,1,1)$, $\chi_1=(1,1,-1,-1)$, $\chi_2=(1,-1,1,-1)$, $\chi_3=(1,-1,-1,1)$, with eigenvalues $0$, $2$, $\lambda_2=-2-2\mathrm j$, $\lambda_3=2\mathrm j$. If $Eq=0$, then $q\in\C\chi_0$ and $\sum q_k^3=4q_1^3$, so $q=0$. Write $p=\frac14\sum_is_i\chi_i$. Since $\chi_i\circ\chi_k=\chi_{i\oplus k}$ for the group law $\oplus$ of $\{0,1,2,3\}\cong(\Z/2)^2$, the equation $Ep=p\circ p$ reads
\[
s_0^2+s_1^2+s_2^2+s_3^2=0,\quad s_1(4-s_0)=s_2s_3,\quad s_2(2\lambda_2-s_0)=s_1s_3,\quad s_3(2\lambda_3-s_0)=s_1s_2,
\]
and then $\sum p_k^3=\frac18(3s_1s_2s_3-s_0^3)$. If $s_1s_2s_3\ne0$, the last three equations give $s_1^2=(2\lambda_2-s_0)(2\lambda_3-s_0)$, $s_2^2=(4-s_0)(2\lambda_3-s_0)$ and $s_3^2=(4-s_0)(2\lambda_2-s_0)$. Since $4+2\lambda_2+2\lambda_3=0$ and $8\lambda_2+8\lambda_3+4\lambda_2\lambda_3=0$, the first equation becomes $4s_0^2=0$, and then $\sum p_k^3=\frac38s_1s_2s_3\ne0$. If $s_1s_2s_3=0$, then $\sum p_k^3=-\frac18s_0^3$, so a solution has $s_0=0$. Then the last three equations show that two of $s_1,s_2,s_3$ vanish, and the first that the third vanishes too, so $p=0$.
\end{enumerate}
In each case $Eq=0$ and $\sum_kq_k^3=0$ only for $q=0$, and $\sum p_k^3\ne0$ unless $p=0$, so $\mathcal F_\varepsilon$ has no common zero.

\emph{The forms $\mathcal G_\sigma$.} Let $(\xi_2:\xi_3:\xi_4)$ be a common zero, with $\xi_1=0$. Not all four $\xi_k$ coincide. If exactly two coincide, $\xi_a=\xi_b$, every term of the form for $a$ except the one with $l=b$ contains $(\xi_a-\xi_b)^2$, so this form equals $\sigma_{ab}\prod_{j\ne a,b}(\xi_a-\xi_j)^2\ne0$. The same holds if two pairs coincide. If $\xi_a=\xi_b=\xi_c\ne\xi_d$, the form for $d$ equals $(\xi_d-\xi_a)^4(\sigma_{da}+\sigma_{db}+\sigma_{dc})\ne0$. So the $\xi_k$ are distinct, and $\sum_{l\ne k}\sigma_{kl}(\xi_k-\xi_l)^{-2}=0$ for all $k$. These equations are invariant under relabelling and under $\sigma\mapsto-\sigma$. We read $\sigma$ as a tournament, with $k\to l$ when $\sigma_{kl}=1$. A tournament on four vertices is determined up to isomorphism by its score sequence, $(3,2,1,0)$, $(3,1,1,1)$, $(2,2,2,0)$ or $(2,2,1,1)$, and reversal exchanges the second and the third. So it suffices to treat the transitive tournament $\mathcal T_1$, the tournament $\mathcal T_2$ with a source and a $3$-cycle, and the strongly connected tournament $\mathcal T_3$, with $\sigma_{kl}=1$ for $k<l$ except $\sigma_{24}=-1$ in $\mathcal T_2$ and $\sigma_{14}=-1$ in $\mathcal T_3$. After a translation and a scaling, $\xi=(0,1,t,s)$. Let $e_k$ be the numerator of $\sum_{l\ne k}\sigma_{kl}(\xi_k-\xi_l)^{-2}$, and let $R_1=\Res_s(e_1,e_2)$ and $R_2=\Res_s(e_1,e_3)$, which vanish at the $t$ of a solution. In all three cases $R_2=t^4R_2'$ with
\begin{align*}
\mathcal T_1:\quad R_1&=5t^8-20t^7+26t^6-20t^5+19t^4-4t^3+2t^2+1,\\
\mathcal T_2:\quad R_1&=5t^8-20t^7+30t^6-36t^5+43t^4-28t^3+22t^2-8t+1,\\
\mathcal T_1,\mathcal T_2:\quad R_2'&=t^8+14t^6-28t^5+47t^4-52t^3+42t^2-20t+5,\\
\mathcal T_3:\quad R_1&=-3t^8+12t^7-18t^6+20t^5-17t^4+4t^3+2t^2+1,\\
\mathcal T_3:\quad R_2'&=t^8-10t^6+28t^5-37t^4+36t^3-26t^2+12t-3.
\end{align*}
Here $R_1(0)=1$, and $\Res_t(R_1,R_2')$ is $2^{16}3^45^47^2\cdot3881$, $2^{16}3^85^{10}$ and $-2^{16}5^4\cdot23\cdot433$ for $\mathcal T_1$, $\mathcal T_2$ and $\mathcal T_3$. Thus $R_1$ and $R_2$ have no common zero, so there is no solution.
\end{proof}

\begin{proposition}\label{prop:E4}
Let $B_E\subset\C^4$ be the union of $\{\mu_1\mu_2\mu_3\mu_4=0\}$ and of the set of $\mu$ for which some $\mathcal F_\varepsilon$ or some $\mathcal G_\sigma$ has a common projective zero. Then $B_E$ is a proper Zariski-closed subset of $\C^4$, defined over $\Q$, and $E_4(\mu)$ has no solution for $\mu\notin B_E$.
\end{proposition}

\begin{proof}
The second set is the projection of a closed subset of $\C^4\times\mathbb P^3$, resp.\ $\C^4\times\mathbb P^2$, so it is closed. It is a union over the patterns of sets defined over $\Q(\mathrm{j})$, since the forms have coefficients in $\Z[\mathrm{j}][\mu]$, and the union is stable under $\mathrm{j}\mapsto\mathrm{j}^2$, which permutes the patterns. Therefore $B_E$ is defined over $\Q$. By Lemma~\ref{lem:E4cert}, $(1,1,1,1)\notin B_E$. The last statement is Lemma~\ref{lem:E4}.
\end{proof}

We have also checked by computation that a second mass point lies outside $B_E$. Let $\mu_0=(3,5,7,11)$ and $p=2147483629$. For each of the $729$ patterns $\varepsilon$, the Macaulay matrix of $\mathcal F_\varepsilon$ in degree $7$, with entries in $\Z[\mathrm j]$ reduced by $\mathrm j\mapsto882503254$ (a root of $t^2+t+1$ modulo $p$), has full rank $120$ modulo $p$, and for each of the $64$ patterns $\sigma$ the Macaulay matrix of $\mathcal G_\sigma$ in degree $8$ has full rank $45$ modulo $p$. A nonzero maximal minor modulo $p$ is a nonzero element of $\Z[\mathrm j]$, since $\mathrm j\mapsto882503254$ defines a ring map $\Z[\mathrm j]\to\F_p$. Thus these Macaulay matrices have full rank over $\Q(\mathrm j)$, every monomial of degree $7$ (resp.\ $8$) lies in the ideal of the forms, and $\mu_0\notin B_E$. The ranks are computed with python-flint, and Gr\"obner bases over $\Q(\mathrm j)$ and over $\Q$ in Singular, of dimension zero, give the same conclusion.\cert{}

\subsection{The system with a centre}
Eliminate $\eta$ from $C_4(\mu)$ by $\eta_{kl}=1/(P_{kl}^2(\xi_k-\xi_l))$, and write the solutions of $\xi_4=0$, $\sum_{k\le3}\mu_k\xi_k=0$ as $\xi=(\mu_3s,\mu_3t,-\mu_1s-\mu_2t,0)$, which is possible when $\mu_3\ne0$. With $a_{kl}=P_{kl}^2(\xi_k-\xi_l)$, the equations become
\begin{align*}
&\textstyle\sum_{l\ne k}\mu_lP_{kl}^3(\xi_k-\xi_l)=0&&(k=1,\dots,4),\\
&\textstyle\sum_{l\ne k}\mu_lP_{kl}\prod_{j\ne k,l}(\xi_k-\xi_j)-c\prod_{l\ne k}(\xi_k-\xi_l)=0&&(k=1,2,3),\\
&a_{ln}a_{nk}+a_{kl}a_{nk}+a_{kl}a_{ln}=0&&(\text{the four triangles }\{k,l,n\}).
\end{align*}
The second line is (iii) multiplied by $\prod_{l\ne k}(\xi_k-\xi_l)$, and the third is the relation $\eta_{kl}+\eta_{ln}+\eta_{nk}=0$ multiplied by $a_{kl}a_{ln}a_{nk}$. The equations are bihomogeneous of bidegrees $(1,3)$, $(2,1)$ and $(2,4)$ for the grading $\deg s=\deg t=(1,0)$, $\deg P_{kl}=(0,1)$, $\deg c=(-1,1)$. Let $X$ be the quotient of $(\C^2\setminus0)\times(\C^7\setminus0)$, with coordinates $(s,t)$ and $(P_{12},\dots,P_{34},c)$, by the action $(\lambda_1,\lambda_2)\cdot(s,t,P,c)=(\lambda_1s,\lambda_1t,\lambda_2P,\lambda_1^{-1}\lambda_2c)$ of $(\C^*)^2$. It is a $\mathbb P^6$-bundle over $\mathbb P^1$, hence projective. Let $Z(\mu)\subseteq X$ be the zero set of the equations. A solution of $C_4(\mu)$ with $\mu_3\ne0$ gives a point of $Z(\mu)$.

\begin{lemma}\cert\label{lem:C4cert}
Let $\mu_0=(3,5,7,11)$. On each of the $14$ affine charts $\{s=1\text{ or }t=1\}\times\{\text{one of }P_{12},\dots,P_{34},c\text{ equal to }1\}$, which cover $X$, the equations at $\mu_0$ generate the unit ideal over $\F_{32003}$ and over $\F_{1073741789}$.
\end{lemma}

The first prime is used by Singular and the second by msolve, from two programs that build the equations and produce identical polynomials.

\begin{lemma}\label{lem:transfer}
Let $\mu\in\Z^4$. If the equations of $Z(\mu)$ generate the unit ideal over $\F_p$ on the $14$ charts, then $Z(\mu)=\emptyset$.
\end{lemma}

\begin{proof}
Let $I_p\subseteq\F_p[s,t,P,c]$ be the ideal of the equations at $\mu$ and $B=(s,t)\cdot(P,c)$. Every point of $\bar\F_p^9$ outside the zero set of $B$ maps to a point of $X(\bar\F_p)$ in one of the charts, so the zero set of $I_p$ lies in that of $B$, and $B^N\subseteq I_p$ for some $N$ by the Nullstellensatz. A monomial of bidegree $(a,b)$ has $(s,t)$-degree $a+\deg_c\ge a$ and $(P,c)$-degree $b$, so for $a,b\ge N$ it lies in $B^N$. Hence the Macaulay matrix of the equations in bidegree $(N,N)$, an integer matrix with finitely many columns, has full rank modulo $p$, hence over $\Q$, and every monomial of bidegree $(N,N)$ lies in the ideal of the equations at $\mu$. At a point of $X$ one of $s,t$, say $s$, is nonzero, and either some $P_{kl}\ne0$, in which case $s^NP_{kl}^N\ne0$, or $c\ne0$, in which case $s^{2N}c^N\ne0$, and both monomials have bidegree $(N,N)$. Therefore $Z(\mu)=\emptyset$.
\end{proof}

\begin{proposition}\label{prop:C4}
Let $B_C\subset\C^4$ be the union of $\{\mu_3=0\}$ and of the set of $\mu$ with $Z(\mu)\ne\emptyset$. Then $B_C$ is a proper Zariski-closed subset of $\C^4$, defined over $\Q$, and $C_4(\mu)$ has no solution for $\mu\notin B_C$.
\end{proposition}

\begin{proof}
Since $X$ is projective, the projection to $\C^4$ of the closed set $\{(\mu,y):y\in Z(\mu)\}$ is closed. The equations have coefficients in $\Z[\mu]$, so this projection, and hence $B_C$, is defined over $\Q$. By Lemmas~\ref{lem:C4cert} and~\ref{lem:transfer}, $\mu_0\notin B_C$. A solution of $C_4(\mu)$ with $\mu_3\ne0$ gives a point of $Z(\mu)$.
\end{proof}

\subsection{The diagrams}\label{ss:k4diagrams}

\begin{theorem}\label{thm:d64}
If a singular place has diagram $64$ with $w$-binary $\{a,b\}$ and $z$-cluster $K=\{1,\dots,6\}\setminus\{a,b\}$, then $m_K\in B_E$.
\end{theorem}

\begin{proof}
By Lemmas~\ref{lem:d64centre} and~\ref{lem:d64lead}, $E_4(m_K)$ has a solution. Apply Proposition~\ref{prop:E4}.
\end{proof}

\begin{theorem}\label{thm:d66}
If a singular place has diagram $66$ with $z$-cluster $K$, centre $o\in K$ and $w$-triangle $\{a,b,o\}$, then $(m_{K\setminus\{o\}},m_o)\in B_C$, where $m_{K\setminus\{o\}}$ lists the masses in increasing order of the labels.
\end{theorem}

\begin{proof}
By Lemmas~\ref{lem:d66type} and~\ref{lem:d66lead}, $C_4(m_{K\setminus\{o\}},m_o)$ has a solution. Apply Proposition~\ref{prop:C4}.
\end{proof}

Both theorems hold for all labellings. By Lemma~\ref{lem:E4cert}, $(1,1,1,1)\notin B_E$. The computation of Lemma~\ref{lem:C4cert} gives the same result at $\mu=(1,1,1,1)$, so $(1,1,1,1)\notin B_C$ by Lemma~\ref{lem:transfer}.\cert{} Theorems~\ref{thm:d64} and~\ref{thm:d66} therefore exclude diagrams $64$ and $66$ at six equal masses. We leave open whether $E_4$ or $C_4$ has solutions at positive masses.

\begin{remark}\label{rem:BEsums}
The set $B_E$ contains every $\mu$ in which one mass is the sum of two others. Let $\mu_k=\mu_i+\mu_j$ with $i,j,k$ distinct, let $l$ be the fourth index, and take $\xi_i=\xi_j=\xi_k$ and $\xi_l=\xi_i+1$, translated so that $\xi_1=0$. Each term of the form of $\mathcal G_\sigma$ for one of the bodies $i,j,k$ contains the square of the difference of two coinciding points, so these three forms vanish, and the form for $l$ is $\sigma_{li}\mu_i+\sigma_{lj}\mu_j+\sigma_{lk}\mu_k$, which vanishes when $\sigma_{li}=\sigma_{lj}=-\sigma_{lk}$. Hence the polynomial $F$ of Section~\ref{sec:proof} vanishes at every $m\in(\R_{>0})^6$ in which one mass is the sum of two others. These common zeros have coinciding points and do not come from solutions of $E_4$. At $\mu=(1,1,1,2)$, $(5,2,11,3)$, $(1,2,3,4)$ and $(2,3,5,7)$ the construction applies to exactly $36$, $16$, $28$ and $28$ of the $64$ patterns $\sigma$. An exact computation over $\Q$ finds common zeros of $\mathcal G_\sigma$ for exactly these numbers of patterns, but none of them survives the saturation by the product of the differences $\xi_k-\xi_l$.\cert
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $F_0\in\Z[m_1,\dots,m_6]$ be the product of the following nonzero polynomials:
\begin{itemize}
\item for each listed cell that has a core in Proposition~\ref{prop:exclusion}, the polynomial $h$ of Lemma~\ref{lem:core};
\item $P_{98}$ of Theorem~\ref{thm:d98}, and $P_{93}(m_1,m_2,m_3)$ with $P_{93}$ as in Theorem~\ref{thm:d93};
\item $P_{88}(m_1,\dots,m_4;m_5,m_6)$ and $P_{94}(m_1,\dots,m_4;m_5,m_6)$ of Theorem~\ref{thm:d88};
\item a nonzero $h_E\in\Z[\mu]$ vanishing on $B_E$, evaluated at $(m_3,m_4,m_5,m_6)$, and a nonzero $h_C\in\Z[\mu]$ vanishing on $B_C$, evaluated at $(m_3,m_4,m_5,m_6)$ (Propositions~\ref{prop:E4} and~\ref{prop:C4}).
\end{itemize}
Such $h_E$ and $h_C$ exist because $B_E$ and $B_C$ are proper Zariski-closed subsets defined over $\Q$. Let $F(m)=\prod_{g\in S_6}F_0(g\cdot m)$, where $g$ permutes the masses. Then $F\ne0$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We argue by contradiction. Let $m\in(\R_{>0})^6$ with $F(m)\ne0$, and suppose that the planar six-body problem with masses $m$ has infinitely many central configurations up to similarity. By Corollary~\ref{cor:curve}, $Y_m$ contains a nontrivial curve $C$, and by Corollary~\ref{cor:sum}, $C$ has a singular place $P$ with $\ell(x(P))\le0$. By Lemma~\ref{lem:rules} and Proposition~\ref{prop:enum}, the diagram of $P$ is the image of the representative $D$ of its class under a relabelling, possibly followed by the exchange of the colours. By Lemma~\ref{lem:symm}, the inverse relabelling and, if needed, the involution $\iota$ give a nontrivial curve $C'\subseteq Y_{m'}$, where $m'$ is a permutation of $m$, and a singular place $P'$ of $C'$ with diagram $D$ whose type is the type of $P$ with the pairs permuted. In particular $\ell(x(P'))\le0$, so the trees and argmin sets of $P'$ form a nonpositive cell of $D$, which is in the list of Proposition~\ref{prop:cells}.

If the cell is one of the $43$ cells of Proposition~\ref{prop:exclusion}, then $D$ is one of the diagrams $64$, $66$, $88$, $89$, $93$, $94$, $98$, up to relabelling and exchange of the colours. Theorem~\ref{thm:d89} excludes $P'$ for diagram $89$. For the other six diagrams, Theorems~\ref{thm:d98}, \ref{thm:d93}, \ref{thm:d88}, \ref{thm:d64} and~\ref{thm:d66} show that a polynomial of the list above vanishes at a permutation of $m$, contradicting $F(m)\ne0$. Otherwise, by Proposition~\ref{prop:exclusion} and Lemmas~\ref{lem:single} and~\ref{lem:core}, either no place of $C'$ lies in the cell, contradicting the fact that $P'$ lies in it, or $h(m')=0$ for the polynomial $h$ of the cell, again contradicting $F(m)\ne0$. This contradiction proves the theorem.
\end{proof}

The proof shows that $Y_m$ contains no nontrivial curve when $m\in(\R_{>0})^6$ and $F(m)\ne0$. But it does not show that $Y_m$ is finite, since curves on which $U$ vanishes identically are not excluded; by Lemma~\ref{lem:U}(c) they contain no point given by a real central configuration.

The positivity of the masses enters the proof in the following places.
\begin{itemize}
\item Lemma~\ref{lem:U}(c) and Corollary~\ref{cor:curve}.
\item The nonvanishing of partial sums of the masses: of $M$ in Lemma~\ref{lem:U}(a), (b) and in the identity $\sum_{k<l}m_km_lz_{kl}w_{kl}=ME$, of the sums $M_A$, $M_B$ of the two triangles when Lemma~\ref{lem:three} is applied in Theorems~\ref{thm:d98} and~\ref{thm:d93}, and of other partial sums in Lemmas~\ref{lem:rules}, \ref{lem:constraints}, \ref{lem:common}, \ref{lem:d64type} and~\ref{lem:d64lead}.
\item $m_i^3+m_j^3\ne0$ in Lemma~\ref{lem:binary}.
\item $t=1/m_1>0$, when Lemma~\ref{lem:core}(b) uses Lemma~\ref{lem:slice}(b).
\item The moduli in Lemma~\ref{lem:Ttest}.
\item The real points of the open sets in the proof of Theorem~\ref{thm:d88}.
\end{itemize}
Elsewhere only $m_k\ne0$ is used.

\section{Proofs by hand for the cells}\label{sec:hand}

Proposition~\ref{prop:exclusion} is a computation: it excludes $52{,}432$ cells by certified linear programs and $38{,}798$ by Gr\"obner bases. In this section we explain the exclusion of most cells by lemmas whose hypotheses are conditions on the trees and the argmin sets of a cell and whose proofs are by hand. Each lemma either gives a contradiction at every positive mass or gives a polynomial in the masses that vanishes wherever the cell occurs. The polynomial is nonzero by the statement of the lemma or, for Lemmas~\ref{lem:handW3}, \ref{lem:handEQ2} and~\ref{lem:handLIN}, by a check in each cell where the lemma is used. Proposition~\ref{prop:handcover} counts the cells to which the lemmas apply. The list of cells is that of Proposition~\ref{prop:cells}, and a program decides which lemma applies to which cell.

As in Section~\ref{sec:exclusion}, $m\in(\R_{>0})^6$ and $C\subseteq Y_m$ is a nontrivial curve. We fix a listed cell of a representative $D$, with trees $T_z$, $T_w$ and polyhedron $\Pi$. Recall from \S\ref{ss:celldef} that a place lies in the cell if its diagram is $D$ and its trees and its sets of terms of least exponent are those of the cell, and that its heights then lie in $\Pi$. A lemma \emph{excludes} the cell if it shows that no singular place of $C$ lies in it.

\subsection{Notation}\label{ss:handnot}
We write $c$ for one of the colours $z$, $w$ and $c'$ for the other one, $c_k$ for the position $z_k$ or $w_k$, $Z^c_{kl}$ for $Z_{kl}$ or $W_{kl}$, $T_c$ for the tree of colour $c$, and $X^c_{v,u}$ for its node coordinates ($X^z=X$, $X^w=Y$ in Lemma~\ref{lem:tree}). For a body $k$, $A^c_k$ is the argmin set of the $c$-equation $c_k=\sum_{l\ne k}m_lZ^c_{kl}$ of $k$. The \emph{position} of $k$ is \emph{minimal} if $c_k\in A^c_k$, and the \emph{force} of $l$ on $k$ is \emph{minimal} if $m_lZ^c_{kl}\in A^c_k$. If $T$ is a set of bodies and $k\in T$, then $k$ is \emph{balanced in colour $c$ with respect to $T$} if $A^c_k$ consists of the forces of the bodies of $T\setminus k$ on $k$.

For points $p,q\in B$, $\meet_c(p,q)$ is the lowest common ancestor of their leaves in $T_c$. For nodes $u$, $v$ we write $u\preceq v$ if $u$ lies on the path from the root to $v$. Then $h_u\le h_v$, and $h_u<h_v$ on all of $\Pi$ unless $u=v$. If $O$ lies below a node $v$, the \emph{$O$-child} of $v$ is the child below which $O$ lies. We choose it as the child $c_0$ of Lemma~\ref{lem:tree}, so that its node coordinate is $0$. We write $\hat f=\lc f{e(f)}$ for the leading coefficient of a function $f$, and $P_{kl}=\hat p_{kl}$. Lemma~\ref{lem:tree} gives the following. If $v=\meet_c(k,O)$ and $k$ lies below the child $u$ of $v$, then $e(c_k)=h_v$ and $\hat c_k=X^c_{v,u}\ne0$. If moreover $l$ is a body with $\meet_c(k,l)=v$, then
\begin{equation}\label{eq:factO}
\lc{c_k-c_l}{h_v}=\begin{cases}\hat c_k&\text{if $l$ lies below the $O$-child of $v$ or shares the leaf of $O$,}\\ \hat c_k-\hat c_l&\text{otherwise,}\end{cases}
\end{equation}
and in the second case $\hat c_l\ne0$. If $v$ is the root of $T_c$, the coefficient of exponent $h_v$ in $\sum_km_kc_k=0$ is
\begin{equation}\label{eq:rootcm}
\textstyle\sum_uM_uX^c_{v,u}=0,
\end{equation}
the sum over the children $u$ of $v$ other than the $O$-child, where $M_u$ is the sum of the masses below $u$ (proof of Lemma~\ref{lem:constraints}(b)).

\begin{lemma}\label{lem:Ssum}
Let $K$ be a set of bodies whose $c$-equations have the same least exponent, and suppose that every minimal force on a body of $K$ is the force of a body of $K$. Then $\sum m_k\hat c_k=0$, the sum over the bodies $k\in K$ whose position is minimal.
\end{lemma}

\begin{proof}
Let $e$ be the common least exponent. The initial form of the $c$-equation of $k\in K$ is $\delta_k\hat c_k-\sum_lm_l\lc{Z^c_{kl}}e$, where $\delta_k=1$ if the position of $k$ is minimal and $\delta_k=0$ otherwise, and the sum runs over the bodies $l$ whose force on $k$ is minimal. These $l$ lie in $K$. Since $e(Z^c_{lk})=e(Z^c_{kl})=e$, the force of $k$ on $l$ is then minimal as well, and $m_km_l\lc{Z^c_{kl}}e+m_lm_k\lc{Z^c_{lk}}e=0$. So the sum of the initial forms, weighted by the masses $m_k$, is $\sum_k\delta_km_k\hat c_k$.
\end{proof}

\subsection{Lemmas at every positive mass}\label{ss:handall}
The lemmas of this subsection exclude a cell at every positive mass. In the first three, an identity has on $\Pi$ a single term of least exponent, or terms of least exponent whose coefficients add up to a positive multiple of one leading coefficient.

Let $J$ be a nonempty proper subset of the bodies. The terms of the torque $T_J$ (\S\ref{ss:identities}) correspond to the ordered pairs $(p,q)$ of bodies with exactly one of $p$, $q$ in $J$, the \emph{cross pairs}. The term of $(p,q)$ is $\pm m_pm_qp_{pq}^3z_pw_q$, of exponent $(a_p-\frac32\zeta_{pq})+(b_q-\frac32\omega_{pq})$, and it is absent if $z_p$ or $w_q$ vanishes identically, i.e., if $p$ shares the leaf of $O$ in $T_z$ or $q$ does in $T_w$.

\begin{lemma}\label{lem:handT}
Let $(p,q)$ be a cross pair of $J$ whose term is present, and suppose:
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=*]
\item[\textup{(Z)}] $\meet_z(p,O)\preceq\meet_z(p,q)$, and $\meet_z(k,l)\preceq\meet_z(p,q)$ for every cross pair $(k,l)$;
\item[\textup{(W)}] $\meet_w(q,O)\preceq\meet_w(p,q)$, and $\meet_w(k,l)\preceq\meet_w(p,q)$ for every cross pair $(k,l)$;
\item[\textup{(S)}] no other cross pair $(k,l)$ whose term is present has the same nodes $\meet_z(k,l)$, $\meet_z(k,O)$, $\meet_w(k,l)$ and $\meet_w(l,O)$ as $(p,q)$.
\end{enumerate}
Then the term of $(p,q)$ is the only term of $T_J$ of least exponent on $\Pi$, and Lemma~\ref{lem:single} excludes the cell.
\end{lemma}

\begin{proof}
Let $(k,l)\ne(p,q)$ be a cross pair whose term is present, and let $t=\meet_z(p,q)$ and $t'=\meet_z(k,l)$, so that $t'\preceq t$ by (Z). If $O$ lies below $t'$, then $t'\preceq\meet_z(k,O)$, so $a_k\ge\zeta_{kl}$ and
\[
a_k-\tfrac32\zeta_{kl}\ \ge\ -\tfrac12\zeta_{kl}\ \ge\ -\tfrac12\zeta_{pq}\ \ge\ a_p-\tfrac32\zeta_{pq},
\]
where the last step is $a_p\le\zeta_{pq}$, which holds by (Z). If $O$ does not lie below $t'$, then $\meet_z(k,O)=\meet_z(p,O)$, since $k$ and $p$ both lie below $t'$. So $a_k=a_p$ and again $a_k-\frac32\zeta_{kl}\ge a_p-\frac32\zeta_{pq}$. Each inequality used is of the form $h_u\le h_v$ with $u\preceq v$, which is strict on $\Pi$ unless $u=v$. So equality at a point of $\Pi$ forces $t'=t$ and $\meet_z(k,O)=\meet_z(p,O)$. In the same way (W) gives $b_l-\frac32\omega_{kl}\ge b_q-\frac32\omega_{pq}$, with equality only if $\meet_w(k,l)=\meet_w(p,q)$ and $\meet_w(l,O)=\meet_w(q,O)$. By (S), the term of $(k,l)$ has a larger exponent than the term of $(p,q)$ at every point of $\Pi$.
\end{proof}

For a pair $kl$ we say that $x_{kl}>0$ is \emph{forced} if one of the following holds: (x1) $kl$ is a $zw$-edge of $D$; (x2) $kl$ is a $z$-stroke of $D$ and neither $k$ nor $l$ is $z$-circled, or the same with $w$; (x3) the term $m_km_lp_{kl}$ belongs to the argmin set of $U=E$ and the constant $E$ does not; (x4) the force of $l$ on $k$ is minimal in the $z$-equation of $k$, the position of $k$ is not, and $\meet_z(k,O)=\meet_z(k,l)$, or the same with $w$ in place of $z$ or with $k$ and $l$ exchanged. Each of these implies $x_{kl}>0$ on $\Pi$: (x1) by (O4); (x2) since $3x_{kl}-2=\zeta_{kl}\ge\min(a_k,a_l)>-2$ by (O3); (x3) since $-x_{kl}$ is then the least exponent of $U-E$, which is smaller than $e(E)=0$; (x4) since $-\frac12(\zeta_{kl}+3\omega_{kl})=e(Z_{kl})<a_k=\zeta_{kl}$.

\begin{lemma}\label{lem:handP}
Suppose that for every body $k$ with $z_k,w_k\not\equiv0$ there is a body $l$ such that $O$ lies below $\meet_z(k,l)$ and below $\meet_w(k,l)$ and $x_{kl}>0$ is forced. Then the constant $E$ is the only term of least exponent of the identity $\sum_km_kz_kw_k=E$ on $\Pi$, and Lemma~\ref{lem:single} excludes the cell.
\end{lemma}

\begin{proof}
If $O$ lies below $\meet_z(k,l)$, then $\meet_z(k,l)\preceq\meet_z(k,O)$, so $a_k\ge\zeta_{kl}$. Likewise $b_k\ge\omega_{kl}$. So $e(z_kw_k)=a_k+b_k\ge2x_{kl}>0=e(E)$ on $\Pi$.
\end{proof}

For a set $J$ of bodies, each term of the subset sum $\sum_{k\in J}m_kc_k=\sum_{k\in J,\,l\notin J}m_km_lZ^c_{kl}$ is $m_k$ times a term of the $c$-equation of one body $k\in J$: its position, or the force of a body outside $J$.

\begin{lemma}\label{lem:handC}
Let $J$ be a set of at least two bodies, and suppose:
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=*]
\item the graph on $J$ in which $k$ and $l$ are joined if the forces of $l$ on $k$ and of $k$ on $l$ are minimal, or if the positions of $k$ and $l$ are minimal and $\meet_c(k,O)=\meet_c(l,O)$, is connected;
\item the set $X$ of the minimal terms of the $c$-equations of the bodies of $J$ that are positions or forces of bodies outside $J$ is not empty, and it consists of one term, or of the positions of the bodies of a set $I$ that lie below one child of a node $v$ with $\meet_c(k,O)=v$ for all $k\in I$.
\end{enumerate}
Then the cell is excluded.
\end{lemma}

\begin{proof}
Two bodies joined in (C1) have $c$-equations with the same least exponent, since $e(Z^c_{kl})=e(Z^c_{lk})$, and since positions that meet $O$ at the same node have the same exponent. So these least exponents have a common value $\mu$. Each term of the subset sum of $J$ has exponent at least $\mu$, with equality exactly for the elements of $X$. If $X$ has one element, Lemma~\ref{lem:single} applies. Otherwise all $\hat c_k$ with $k\in I$ equal the node coordinate $X^c_{v,u}\ne0$ of the child $u$ of $v$ below which they lie, and the initial form of the subset sum is $(\sum_{k\in I}m_k)X^c_{v,u}\ne0$, contradicting Lemma~\ref{lem:initial}.
\end{proof}

\begin{lemma}\label{lem:handB0}
Let $k\ne l$ be bodies, and suppose:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $A^c_l$ consists of the position of $l$ and the force of $k$ on $l$, $\meet_c(l,k)=\meet_c(l,O)$, and $k$ lies below the $O$-child of this node or shares the leaf of $O$;
\item $A^{c'}_l$ consists of the position of $l$ and the force of $k$ on $l$, $\meet_{c'}(l,k)=\meet_{c'}(l,O)$, and $k$ lies below a child of this node other than the $O$-child.
\end{enumerate}
Then the cell is excluded.
\end{lemma}

\begin{proof}
Let $P=P_{kl}$. By (i) and \eqref{eq:factO}, the leading coefficient of $c_l-c_k$ is $\hat c_l$, so the initial form of the $c$-equation of $l$ is $\hat c_l(1-m_kP^3)=0$, so $m_kP^3=1$. By (ii) and \eqref{eq:factO}, the leading coefficient of $c'_l-c'_k$ is $\hat c'_l-\hat c'_k$ with $\hat c'_k\ne0$. So the initial form of the $c'$-equation of $l$ is $\hat c'_l-m_kP^3(\hat c'_l-\hat c'_k)=\hat c'_k$, which is not zero.
\end{proof}

\begin{lemma}\label{lem:handK}
Let $k\ne l$ be bodies, and suppose:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $k$, $l$ and $O$ lie below three distinct children of one node of $T_c$; $A^c_k$ consists of the position of $k$ and the force of $l$ on $k$, and $A^c_l$ of the position of $l$ and the force of $k$ on $l$;
\item $k$, $l$ and $O$ lie below three distinct children of one node of $T_{c'}$; for a labelling $\{p,q\}=\{k,l\}$, $A^{c'}_p$ consists of the position of $p$ and the force of $q$ on $p$, and $A^{c'}_q$ of the position of $q$, the force of $p$ on $q$ and the force of one body $j\notin\{k,l\}$ on $q$.
\end{enumerate}
Then the cell is excluded.
\end{lemma}

\begin{proof}
Let $P=P_{kl}$. In colour $c$, Lemma~\ref{lem:Ssum} for $\{k,l\}$ gives $m_k\hat c_k+m_l\hat c_l=0$. With \eqref{eq:factO}, the initial form of the $c$-equation of $k$ becomes $\hat c_k-m_lP^3(\hat c_k-\hat c_l)=\hat c_k(1-(m_k+m_l)P^3)$. Hence $(m_k+m_l)P^3=1$. In colour $c'$, the initial form of the equation of $p$ is $\hat c'_p(1-m_qP^3)+m_qP^3\hat c'_q=P^3(m_p\hat c'_p+m_q\hat c'_q)$, so $m_p\hat c'_p+m_q\hat c'_q=0$. Then the initial form of the equation of $q$ is $P^3(m_q\hat c'_q+m_p\hat c'_p)-m_j\lc{Z^{c'}_{qj}}{}=-m_j\lc{Z^{c'}_{qj}}{}$, which is not zero.
\end{proof}

\begin{lemma}\label{lem:handL}
Let $T=\{a,b,s\}$ be three bodies, and suppose:
\begin{enumerate}[label=\textup{(L\arabic*)},leftmargin=*]
\item $a$, $b$, $s$ lie below three distinct children of one node $v$ of $T_c$; $O$ lies below $v$ but not below these children; and for each $k\in T$, $A^c_k$ consists of the position of $k$ and the forces of the other two bodies of $T$ on $k$;
\item $a$, $b$, $s$ lie below three distinct children of one node $v'$ of $T_{c'}$; $s$ lies below the $O$-child of $v'$ or shares the leaf of $O$; $A^{c'}_s$ consists of the forces of $a$ and $b$ on $s$; and for $\{k,l\}=\{a,b\}$, $A^{c'}_k$ consists of the position of $k$ and the forces of $s$ and $l$ on $k$.
\end{enumerate}
Then the cell is excluded.
\end{lemma}

\begin{proof}
Put $X_k=\hat c_k$ for $k\in T$ and $Y_k=\hat c'_k$ for $k=a,b$. By \eqref{eq:factO}, the leading coefficients of $c_k-c_l$, $c'_k-c'_s$ and $c'_a-c'_b$ are $X_k-X_l$, $Y_k$ and $Y_a-Y_b$. The three pairs of $T$ have the same $\zeta$ and the same $\omega$. So the forces between the bodies of $T$ have a common exponent in each colour, and it is the least exponent of each of the six equations in (L1) and (L2).

Lemma~\ref{lem:Ssum} in colour $c'$ gives $m_aY_a+m_bY_b=0$, and the initial form of the $c'$-equation of $s$ gives $m_aP_{sa}^3Y_a+m_bP_{sb}^3Y_b=0$. Hence $P_{sa}^3=P_{sb}^3=:Q$. Lemma~\ref{lem:Ssum} in colour $c$ gives $m_aX_a+m_bX_b+m_sX_s=0$. So the initial form of the $c$-equation of $s$ is $X_s-Q(m_a(X_s-X_a)+m_b(X_s-X_b))=X_s(1-QM_T)$, where $M_T=m_a+m_b+m_s$, and $Q=1/M_T$ since $X_s\ne0$. The initial form of the $c'$-equation of $a$ is $Y_a(1-m_sQ)-m_bP_{ab}^3(Y_a-Y_b)=(m_a+m_b)Y_a(1/M_T-P_{ab}^3)$, so $P_{ab}^3=1/M_T$ as well. Hence $P_{kl}^{-2}=\varepsilon_{kl}M_T^{2/3}$ with cube roots of unity $\varepsilon_{kl}$. The distance equations give $X_k-X_l=P_{kl}^{-2}\lc{c'_k-c'_l}{}^{-1}$. We insert this and $Y_b=-m_aY_a/m_b$ into $(X_a-X_b)+(X_b-X_s)+(X_s-X_a)=0$ and multiply by $m_a(m_a+m_b)Y_aM_T^{-2/3}$. This gives
\[
m_am_b\,\varepsilon_{ab}=m_b(m_a+m_b)\,\varepsilon_{bs}+m_a(m_a+m_b)\,\varepsilon_{sa}.
\]
If $\varepsilon_{bs}=\varepsilon_{sa}$, the right side has modulus $(m_a+m_b)^2$. Otherwise its squared modulus is $\beta^2+\gamma^2-\beta\gamma\ge\beta\gamma$, where $\beta$ and $\gamma$ are its two coefficients, so the modulus is at least $(m_a+m_b)\sqrt{m_am_b}$. Both bounds exceed $m_am_b$.
\end{proof}

\subsection{Triangles}\label{ss:handtri}
Let $K$ be a set of bodies that lie below distinct children of one node $v_z$ of $T_z$ and of one node $v_w$ of $T_w$. Then all pairs of $K$ have $\zeta=h_{v_z}$ and $\omega=h_{v_w}$, and so the same value $x$. Let $\xi_t=X_{v_z,u}$ and $\eta_t=Y_{v_w,u'}$ be the node coordinates of the children $u$ and $u'$ below which $t\in K$ lies, and $P_{tt'}=\lc{p_{tt'}}{-x}$. The differences $\xi_t-\xi_{t'}$ and $\eta_t-\eta_{t'}$ are the leading coefficients of $z_t-z_{t'}$ and $w_t-w_{t'}$, and they are not zero for $t\ne t'$. The distance equations give
\begin{equation}\label{eq:triD}
P_{tt'}^2(\xi_t-\xi_{t'})(\eta_t-\eta_{t'})=1.
\end{equation}
In each colour $c$ the forces between bodies of $K$ have a common exponent $e^c_K$. We put
\[
\Phi^z_t=\sum_{t'\in K\setminus t}m_{t'}P_{tt'}^3(\xi_t-\xi_{t'}),\qquad \Phi^w_t=\sum_{t'\in K\setminus t}m_{t'}P_{tt'}^3(\eta_t-\eta_{t'}).
\]
If $t$ is balanced in colour $c$ with respect to $K$, the initial form of its $c$-equation is $-\Phi^c_t$, so $\Phi^c_t=0$. When $K=\{a,b,s\}$ has three bodies, we call it a \emph{triangle}.

\begin{lemma}\label{lem:cliquesum}
Identically in $\xi$, $\eta$ and the symmetric $P$, $\sum_tm_t\Phi^z_t=\sum_tm_t\Phi^w_t=0$ and $\sum_tm_t(\xi_t\Phi^w_t-\eta_t\Phi^z_t)=0$.
\end{lemma}

\begin{proof}
The terms $m_tm_{t'}P_{tt'}^3(\xi_t-\xi_{t'})$ and $m_tm_{t'}P_{tt'}^3(\xi_t(\eta_t-\eta_{t'})-\eta_t(\xi_t-\xi_{t'}))=m_tm_{t'}P_{tt'}^3(\xi_{t'}\eta_t-\xi_t\eta_{t'})$ are antisymmetric in $(t,t')$, and so is the first one with $\eta$ in place of $\xi$.
\end{proof}

\begin{theorem}\label{thm:clique3}
Let $K=\{a,b,s\}$ be a triangle.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\Phi^z=\Phi^w=0$, then one of $m_a^{-1/2}$, $m_b^{-1/2}$, $m_s^{-1/2}$ is the sum of the other two.
\item If $\Phi^w=0$ and $\Phi^z_a=\Phi^z_b\ne0$, then $m_s^2(m_a+m_b)^4=m_a^3m_b^3$.
\item If $\Phi^w=0$ and $\Phi^z_a=0$, then $\Phi^z=0$.
\end{enumerate}
The same holds with $z$ and $w$ exchanged.
\end{theorem}

\begin{proof}
Let $L$ be the $3\times3$ matrix with $L_{tt'}=m_{t'}P_{tt'}^3$ for $t\ne t'$ and zero row sums. Then $\Phi^z=-L\xi$, $\Phi^w=-L\eta$, $L\mathbf1=0$, and $L\,\mathrm{diag}(m)^{-1}$ is symmetric with nonzero entries off the diagonal. We write $\xi_{tt'}=\xi_t-\xi_{t'}$, $\eta_{tt'}=\eta_t-\eta_{t'}$ and $n_t=m_t^{-1/2}$.

(i) If $\mathbf1$, $\xi$, $\eta$ were linearly independent, $L$ would vanish. Since $\xi$ and $\eta$ are not constant, $\eta=\lambda\xi+\nu\mathbf1$ with $\lambda\ne0$. Then $(P_{tt'}\xi_{tt'})^2=1/\lambda$, so $P_{tt'}\xi_{tt'}=\sigma_{tt'}\psi$ with $\psi^2=1/\lambda$ and antisymmetric signs $\sigma_{tt'}$, and $\Phi^z_t=\psi^3\sum_{t'\ne t}\sigma_{tt'}m_{t'}\xi_{tt'}^{-2}$. The equations $\Phi^z_a=\Phi^z_b=0$ give $\xi_{as}^2/\xi_{ab}^2=\pm m_s/m_b$ and $\xi_{bs}^2/\xi_{ab}^2=\pm m_s/m_a$. Hence $\xi_{as}=\alpha\xi_{ab}n_b/n_s$ and $\xi_{bs}=\beta\xi_{ab}n_a/n_s$ with $\alpha,\beta\in\{\pm1,\pm i\}$, and $\xi_{as}=\xi_{ab}+\xi_{bs}$ gives $n_s+\beta n_a=\alpha n_b$. Since the $n_t$ are positive, $\alpha$ and $\beta$ are real, and one of $n_a$, $n_b$, $n_s$ is the sum of the other two.

(ii) Since $L\eta=L\mathbf1=0$ and $\eta$ is not constant, $L$ has rank $1$, so $L=uv^{\mathsf T}$. The symmetry of $L\,\mathrm{diag}(m)^{-1}$ gives $v=\lambda\,m\circ u$, so $P_{tt'}^3=\lambda u_tu_{t'}$ with all $u_t\ne0$, $\sum_tm_tu_t=0$ and $\Phi^z=-\lambda\langle m\circ u,\xi\rangle u$. As $\Phi^z_a=\Phi^z_b\ne0$, we get $u_a=u_b$ and $u_s=-u_a(m_a+m_b)/m_s$. So $P_{bs}=\mathrm j^kP_{as}$ for some $k\in\{0,1,2\}$, where $\mathrm j=e^{2\pi i/3}$, and $(P_{ab}/P_{as})^3=-m_s/(m_a+m_b)$. The equation $\Phi^w=0$ means $m_a\eta_{as}+m_b\eta_{bs}=0$, so $\eta_{as}=m_b\nu$, $\eta_{bs}=-m_a\nu$ and $\eta_{ab}=(m_a+m_b)\nu$. The distance equations of $as$ and $bs$ give $\xi_{bs}=-\xi_{as}m_b/(\mathrm j^{2k}m_a)$, so $\xi_{ab}=\xi_{as}(\mathrm j^{2k}m_a+m_b)/(\mathrm j^{2k}m_a)$, and the distance equation of $ab$ divided by that of $as$ gives $(P_{ab}/P_{as})^2=\mathrm j^{2k}m_am_b/((\mathrm j^{2k}m_a+m_b)(m_a+m_b))$. Comparing sixth powers, $m_a^3m_b^3=m_s^2(m_a+m_b)(\mathrm j^{2k}m_a+m_b)^3$. If $k\ne0$, the argument of $\mathrm j^{2k}m_a+m_b$ lies strictly between $0$ and $\pm2\pi/3$, so its cube is not positive. Hence $k=0$.

(iii) As in (ii), $\Phi^z=-\lambda\langle m\circ u,\xi\rangle u$ with $u_a\ne0$, and $\Phi^z_a=0$ forces $\Phi^z=0$.
\end{proof}

The two conditions are those that \cite[(16), (20)]{AK12} find for the isolated triangle and for the kite among the diagrams of four bodies. Here, however, both come from one three-body system. For a triangle $T=\{a,b,s\}$ let
\[
Q_T=m_a^2m_b^2+m_b^2m_s^2+m_s^2m_a^2-2m_am_bm_s(m_a+m_b+m_s)=m_a^2m_b^2m_s^2\textstyle\prod(n_a\pm n_b\pm n_s),
\]
the product over the four choices of signs. At positive masses $Q_T=0$ exactly when one of $n_a$, $n_b$, $n_s$ is the sum of the other two.

\begin{corollary}\label{cor:handE1}
Let $T$ be a triangle. If two bodies of $T$ are balanced in one colour and one body of $T$ is balanced in the other colour, with respect to $T$, then $Q_T(m)=0$ at every place in the cell.
\end{corollary}

\begin{proof}
Let $a$ and $b$ be balanced in colour $c$. Then $\Phi^c_a=\Phi^c_b=0$, and $\Phi^c_s=0$ by Lemma~\ref{lem:cliquesum}. If $t\in T$ is balanced in colour $c'$, then $\Phi^{c'}_t=0$, and Theorem~\ref{thm:clique3}(iii), with $t$ in the role of $a$, gives $\Phi^{c'}=0$. Now Theorem~\ref{thm:clique3}(i) applies.
\end{proof}

Suppose that three bodies of $D$ are pairwise joined by $zw$-edges, that none of them is circled, and that no other stroke meets them. At every singular place with diagram $D$ they lie below distinct children of one node in each tree, since $\zeta=\omega=1$ on their pairs. In their equations the forces between them have exponent $-2$ and all other terms have larger exponents. So each of the three is balanced in both colours, and Corollary~\ref{cor:handE1} applies in every cell of $D$. Seven of the $191$ classes have such a triangle, among them diagrams $7$ and $12$ of \cite{CC23}. Six of them have listed cells, $50{,}399$ in all.

A triangle is \emph{centred} in colour $c$ at $s$ if, at its node $v$ in $T_c$, the body $s$ lies below the $O$-child or shares the leaf of $O$, while $a$ and $b$ lie below two other children $A\ne B$ of $v$.

\begin{lemma}\label{lem:handR}
Let $T=\{a,b,s\}$ be a triangle centred in colour $c$ at $s$, with node $v$ and children $A$, $B$ as above, and suppose that $a$ and $b$ are balanced in colour $c$ with respect to $T$. Suppose further that one of the following holds, and let $M_A$, $M_B$ be the sums of masses that it names:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $v$ is the root of $T_c$ and has exactly three children; $M_A$ and $M_B$ are the sums of the masses below $A$ and $B$;
\item $v$ is the root of $T_c$; every body below a child of $v$ other than $A$, $B$ and the $O$-child has a minimal position, and these bodies form a disjoint union of sets $K$ as in Lemma~\textup{\ref{lem:Ssum}}; $M_A$ and $M_B$ are as in \textup{(a)};
\item for some set $J\supseteq\{a,b\}$, the argmin set of the subset sum of $J$ in colour $c$ is constant on the cell and consists of the terms $m_ac_a$ and $m_bc_b$; $M_A=m_a$ and $M_B=m_b$.
\end{enumerate}
Then $N(m_a,m_b,m_s,M_A,M_B)=0$ at every place in the cell, where
\[
N=\Res_\kappa\big(M_Am_b\kappa^3-M_Bm_a,\ m_s^2(M_A+M_B)(m_a+m_b\kappa)^3-m_a^3m_b^2M_B\big),
\]
and $N$ is a nonzero polynomial in $m$. If $M_A=m_a$ and $M_B=m_b$, then $m_s^2(m_a+m_b)^4=m_a^3m_b^3$ at every place in the cell.
\end{lemma}

\begin{proof}
We write the proof for $c=w$. The case $c=z$ follows by exchanging the colours. Let $G_{kl}=P_{kl}^3(\eta_k-\eta_l)$. Since $a$ and $b$ are balanced, $\Phi^w_a=\Phi^w_b=0$, i.e., $m_bG_{ab}=m_sG_{sa}$ and $m_aG_{ab}=m_sG_{bs}$. So $(G_{ab},G_{bs},G_{sa})=\lambda(m_s,m_a,m_b)$ with $\lambda\ne0$. As $\eta_s=0$, the node coordinates of $A$ and $B$ are $Y_A=\eta_a=-\lambda m_b/P_{sa}^3$ and $Y_B=\eta_b=\lambda m_a/P_{bs}^3$. We claim that $M_AY_A+M_BY_B=0$. In case (a) this is \eqref{eq:rootcm}. In case (b) it is \eqref{eq:rootcm} minus the relations of Lemma~\ref{lem:Ssum} for the sets $K$, since each body $k$ of these sets has a minimal position and $\hat w_k$ is the coordinate of its child of $v$. In case (c) it is the initial form of the subset sum, as $\hat w_a=Y_A$ and $\hat w_b=Y_B$. Hence $\kappa=P_{bs}/P_{sa}$ satisfies $M_Am_b\kappa^3=M_Bm_a$. The relation $(\eta_a-\eta_b)+(\eta_b-\eta_s)+(\eta_s-\eta_a)=0$ reads $m_s/P_{ab}^3+m_a/P_{bs}^3+m_b/P_{sa}^3=0$, so $m_s(P_{sa}/P_{ab})^3=-m_b(M_A+M_B)/M_B$. By \eqref{eq:triD}, $\xi_k-\xi_l=P_{kl}/G_{kl}$, and the same relation for $\xi$ reads $P_{ab}/m_s+P_{bs}/m_a+P_{sa}/m_b=0$, so $P_{ab}/P_{sa}=-m_s(m_a+m_b\kappa)/(m_am_b)$. Comparing cubes gives $m_s^2(M_A+M_B)(m_a+m_b\kappa)^3=m_a^3m_b^2M_B$. So the two polynomials of the resultant have the common root $\kappa$, and $N=0$.

If the masses below $A$ and $B$ other than $m_a$ and $m_b$ are set to zero, $N$ becomes $(m_am_b)^3\prod_\kappa\big(m_s^2(m_a+m_b)(m_a+m_b\kappa)^3-m_a^3m_b^3\big)$, the product over the cube roots of unity $\kappa$. At $m_s=0$ this is $-m_a^{12}m_b^{12}\ne0$, so $N\ne0$. If $M_A=m_a$ and $M_B=m_b$, then $\kappa^3=1$ and $(m_a+m_b\kappa)^3=m_a^3m_b^3/(m_s^2(m_a+m_b))>0$. For $\kappa\ne1$ the argument of $m_a+m_b\kappa$ lies strictly between $0$ and $\pm2\pi/3$, so $\kappa=1$.
\end{proof}

\begin{lemma}\label{lem:handR6}
Let $T=\{a,b,s\}$ be a triangle whose node $v$ in $T_c$ is the root of $T_c$, with exactly three children: the leaves of $a$ and of $b$, and a child below which all other points lie. Suppose that $s$ is balanced in colour $c$ and $a$ in colour $c'$, with respect to $T$. Then at every place in the cell
\[
m_am_b^5=m_s^2(m_a+m_b)^3(m_a+\omega m_b)
\]
for a cube root of unity $\omega$. The product of the differences of the two sides over the three values of $\omega$ is a nonzero polynomial, and at positive masses $\omega=1$, that is, $m_s^2(m_a+m_b)^4=m_am_b^5$.
\end{lemma}

\begin{proof}
We write the proof for $c=w$. By \eqref{eq:rootcm}, $m_a\eta_a+m_b\eta_b=0$, and $\eta_s=0$. The initial form of the $w$-equation of $s$ gives $m_aP_{sa}^3\eta_a+m_bP_{sb}^3\eta_b=0$, so $P_{sb}=\omega P_{sa}$ with $\omega^3=1$. By \eqref{eq:triD}, $\xi_k-\xi_l=1/(P_{kl}^2(\eta_k-\eta_l))$. With $\eta_a-\eta_b=(m_a+m_b)\eta_a/m_b$, the relation $m_bP_{ab}^3(\xi_a-\xi_b)+m_sP_{as}^3(\xi_a-\xi_s)=0$, which is the initial form of the $z$-equation of $a$, becomes $m_b^2P_{ab}/(m_a+m_b)+m_sP_{as}=0$ after multiplication by $\eta_a$, so $P_{ab}^2/P_{sa}^2=m_s^2(m_a+m_b)^2/m_b^4$. The relation $(\xi_a-\xi_b)+(\xi_b-\xi_s)+(\xi_s-\xi_a)=0$, multiplied by $\eta_aP_{ab}^2$, reads
\[
\frac{m_b}{m_a+m_b}-\omega\,\frac{m_b}{m_a}\,\frac{P_{ab}^2}{P_{sa}^2}-\frac{P_{ab}^2}{P_{sa}^2}=0,
\]
which is the stated relation. At $m_s=0$ the product over $\omega$ is $(m_am_b^5)^3\ne0$. At positive masses the left side of the stated relation is positive, so $m_a+\omega m_b$ is real and $\omega=1$.
\end{proof}

\begin{lemma}\label{lem:handW3}
Let $T=\{a,b,s\}$ be a triangle with node $v$ in $T_c$, and suppose that $O$ lies below $v$ but not below the children of $v$ that contain $a$, $b$ and $s$, and that two bodies of $T$ are balanced in colour $c$ with respect to $T$. Suppose further that there are $e_a,e_b,e_s\in\Z[m]$ and a nonzero $g\in\Z[m]$ such that, at every place in the cell with $g(m)\ne0$, the node coordinates of these three children are proportional to $(e_a(m),e_b(m),e_s(m))\ne0$. Let $u_1=m_s^2(e_a-e_b)$, $u_2=m_a^2(e_b-e_s)$, $u_3=m_b^2(e_s-e_a)$ and
\[
H_W=(u_1u_2+u_2u_3+u_3u_1)^3-27(u_1u_2u_3)^2.
\]
Then $g(m)H_W(m)=0$ at every place in the cell.
\end{lemma}

\begin{proof}
Suppose that $g(m)\ne0$, and write the proof for $c=w$. Then $(\eta_a,\eta_b,\eta_s)=\tau(e_a,e_b,e_s)$ at $m$ with $\tau\ne0$, and the $e_k(m)$ are pairwise distinct. By Lemma~\ref{lem:cliquesum}, $\Phi^w$ vanishes at all three bodies, and as in the proof of Lemma~\ref{lem:handR}, $(G_{ab},G_{bs},G_{sa})=\lambda(m_s,m_a,m_b)$ with $\lambda\ne0$. So $P_{ab}^3=\lambda m_s/(\tau(e_a-e_b))$, and cyclically. By \eqref{eq:triD}, $\xi_k-\xi_l=P_{kl}/G_{kl}$, and $(\xi_a-\xi_b)+(\xi_b-\xi_s)+(\xi_s-\xi_a)=0$ becomes $\alpha+\beta+\gamma=0$ for $\alpha=P_{ab}/m_s$, $\beta=P_{bs}/m_a$ and $\gamma=P_{sa}/m_b$. Here $\alpha^3=\lambda/(\tau u_1)$, $\beta^3=\lambda/(\tau u_2)$ and $\gamma^3=\lambda/(\tau u_3)$. From $\alpha+\beta+\gamma=0$ we get $\alpha^3+\beta^3+\gamma^3=3\alpha\beta\gamma$, and cubing gives $(u_1^{-1}+u_2^{-1}+u_3^{-1})^3=27/(u_1u_2u_3)$, that is, $H_W=0$.
\end{proof}

In the cells where we use Lemma~\ref{lem:handW3}, the coordinates of the children of $v$ other than the $O$-child satisfy the linear relations \eqref{eq:rootcm} (if $v$ is the root) and those of Lemma~\ref{lem:Ssum} at $v$, with coefficients in $\Z[m]$. Over $\Q(m)$ their solutions, restricted to the three children of $T$, form a line. Linear algebra over $\Q(m)$ then gives $e$ and $g$ as in the lemma. The relations of Lemma~\ref{lem:Ssum} at $v$ are those of the following sets. Call a body $k$ a \emph{candidate} if $\meet_c(k,O)=v$ and the position of $k$ is minimal. For a candidate $k$, let $K$ be the set of candidates reached from $k$ by chains of minimal forces between candidates. If every minimal force on a body of $K$ is the force of a body of $K$, Lemma~\ref{lem:Ssum} gives $\sum_{k\in K}m_kX^c_{v,u(k)}=0$, where $k$ lies below the child $u(k)$ of $v$. The counts of Proposition~\ref{prop:handcover} use exactly these relations, and these sets in Lemma~\ref{lem:handTQ}(ii).

\begin{lemma}\label{lem:handEQ2}
Let $T=\{a,b,s\}$ be a triangle with nodes $v$ in $T_c$ and $v'$ in $T_{c'}$. Suppose that $s$ lies below the $O$-children of $v$ and of $v'$ or shares the leaf of $O$, and $a$ and $b$ do not; that $s$ is balanced in colour $c$ with respect to $T$; that $A^c_a$ and $A^{c'}_a$ consist of the position of $a$ and the forces of $s$ and $b$ on $a$; and that there are $M_A,M_B\in\Z[m]$ and a nonzero $g\in\Z[m]$ such that $M_A\hat c_a+M_B\hat c_b=0$ at every place in the cell with $g(m)\ne0$. Then $g(m)\big(m_a^2M_A^4-m_b^2M_B^4\big)=0$ at every place in the cell.
\end{lemma}

\begin{proof}
Suppose that $g(m)\ne0$, and put $Y_k=\hat c_k$ and $X_k=\hat c'_k$ for $k=a,b$. By \eqref{eq:factO}, the leading coefficients of $c_a-c_s$, $c_a-c_b$ and $c_s-c_b$ are $Y_a$, $Y_a-Y_b$ and $-Y_b$, and in colour $c'$ they are the same with $X$ in place of $Y$. The initial forms of the two equations of $a$ give $Y_a(1-m_sP_{sa}^3)=m_bP_{ab}^3(Y_a-Y_b)$ and $X_a(1-m_sP_{sa}^3)=m_bP_{ab}^3(X_a-X_b)$. Since $Y_a\ne Y_b$, the factor $1-m_sP_{sa}^3$ is not zero, and dividing gives $X_bY_a=X_aY_b$. If $M_B(m)=0$, then $M_A(m)Y_a=0$, so $M_A(m)=0$ and the claim holds. Otherwise $Y_b=-rY_a$ and $X_b=-rX_a$ with $r=M_A/M_B$. The initial form of the $c$-equation of $s$ is $m_aP_{sa}^3Y_a+m_bP_{sb}^3Y_b=0$, so $\rho=P_{sb}/P_{sa}$ satisfies $\rho^3=m_a/(m_br)$. The distance equations $P_{sa}^2X_aY_a=P_{sb}^2X_bY_b=1$ give $\rho^2=r^{-2}$. Hence $\rho=\rho^3/\rho^2=m_ar/m_b$, and $\rho^2=r^{-2}$ becomes $m_a^2r^4=m_b^2$.
\end{proof}

At positive masses $m_a^2M_A^4=m_b^2M_B^4$ says $m_aM_A^2=m_bM_B^2$. In the cells where we use Lemma~\ref{lem:handEQ2}, $M_A$, $M_B$ and $g$ come from \eqref{eq:rootcm} and Lemma~\ref{lem:Ssum} at $v$, as after Lemma~\ref{lem:handW3}.

The last lemma of this subsection concerns a body that sees a cluster of bodies as one point.

\begin{lemma}\label{lem:handQ}
Let $s$ be a body and $K$ a set of at least two bodies such that $A^c_s$ consists of the forces of the bodies of $K$ on $s$. Suppose that in each tree there is a node $v$ with $\meet(s,k)=v$ for all $k\in K$, and that the bodies of $K$ lie below one child of $v$. Then $\sum_{k\in K}\varepsilon_km_k=0$ at every place in the cell, for some signs $\varepsilon_k=\pm1$.
\end{lemma}

\begin{proof}
In each colour the leading coefficient of $c_s-c_k$ is the same for all $k\in K$, say $\gamma$ in colour $c$ and $\gamma'$ in colour $c'$, and so are the exponents. By the distance equations, $P_{sk}^2\gamma\gamma'=1$, so $P_{sk}=\varepsilon_kP$ for a common $P$ and signs $\varepsilon_k$. The initial form of the $c$-equation of $s$ is $-P^3\gamma\sum_k\varepsilon_km_k$.
\end{proof}

The product of the sums $\sum_k\varepsilon_km_k$ over all choices of signs is a nonzero polynomial. At positive masses the signs are not all equal. For example, for $K=\{a,b\}$ the lemma says $m_a=m_b$.

\subsection{Cliques}\label{ss:cliques}
A set $K$ of at least three bodies is a \emph{$zw$-clique} if all its pairs are $zw$-edges, and a \emph{$z$-clique} if all its pairs are $z$-strokes and none is a $zw$-edge, and likewise for $w$. For cliques the hypotheses of Theorem~\ref{thm:clique3} can be read off the argmin sets in another way, which also covers four bodies.

\begin{lemma}\label{lem:clique}
\begin{enumerate}[label=\textup{(\alph*)}]
\item On the pairs of a $zw$-clique, $\zeta=\omega=x=1$.
\item On the pairs of a $z$-clique $K$, $\zeta=3x_K-2$ and $\omega=2-x_K$ for a common $x_K\in[0,1)$, and $x_K>0$ if no body of $K$ is $z$-circled.
\end{enumerate}
In both cases the bodies of $K$ lie below distinct children of one internal node of $T_z$, and of one of $T_w$.
\end{lemma}

\begin{proof}
(a) is (O4) and (O1). (b) By (E3), applied to the triangles of $K$, the values of $\zeta$, $\omega$ and $x$ are the same on all pairs of $K$, and (O3), (O4) give $\zeta=3x_K-2$, $\omega=2-x_K$ with $0\le x_K<1$. If $x_K=0$, then $\zeta=-2$ on the pairs, and $\zeta_{kl}\ge\min(a_k,a_l)$ makes one body of each pair $z$-circled. The last statement holds because $\zeta$ and $\omega$ are constant on the pairs of $K$ (Lemma~\ref{lem:tree}).
\end{proof}

So a clique $K$ is a set as in \S\ref{ss:handtri}. Its internal order $e^c_K$ is $-2$ in both colours for a $zw$-clique, and $e^z_K=-2$, $e^w_K=2-4x_K$ for a $z$-clique. We call $K$ \emph{$c$-clean} if $e(Z^c_{tX})\ge e^c_K$ for all $t\in K$ and all bodies $X\notin K$. A body $t\in K$ is \emph{$c$-forced} if $e(Z^c_{tX})=e^c_K$ for some $X\notin K$. We put $f^c_t=\sum_Xm_X\lc{Z^c_{tX}}{e^c_K}$, the sum over these $X$. A $zw$-clique is clean in both colours, a $z$-clique is $z$-clean, and in these cases $t$ is $c$-forced if and only if a $c$-stroke joins $t$ to a body outside $K$.

\begin{lemma}\label{lem:cliquelead}
Let $K$ be a clique that is clean in both colours, with $x_K>0$ if it is a $z$- or $w$-clique. Then $e(c_t)\ge e^c_K$ for $t\in K$, the coefficient $\kappa^c=\lc{c_t}{e^c_K}$ does not depend on $t$, and
\[
\Phi^z_t=\kappa^z-f^z_t,\qquad \Phi^w_t=\kappa^w-f^w_t.
\]
\end{lemma}

\begin{proof}
By cleanliness, every term on the right of the $c$-equation of $t$ has exponent at least $e^c_K$, and the internal terms have exponent exactly $e^c_K$ with the coefficients of $\Phi^c_t$. If $e(c_t)<e^c_K$, the coefficient of exponent $e(c_t)$ would be nonzero on the left and zero on the right. So $e(c_t)\ge e^c_K$, and the coefficient of exponent $e^c_K$ gives $\lc{c_t}{e^c_K}=\Phi^c_t+f^c_t$. The separations inside $K$ have exponents larger than $e^c_K$, since $1>-2$, $3x_K-2>-2$ and $2-x_K>2-4x_K$, so $\lc{c_t}{e^c_K}$ does not depend on $t$.
\end{proof}

\begin{corollary}\label{cor:cliquecell}
Let $K$ be a $zw$-clique, or a $z$- or $w$-clique none of whose bodies is circled in the colour of its strokes, of three or four bodies, in a cell of a diagram. Suppose that for each colour $c$ and each $t\in K$ the terms $Z^c_{tt'}$, $t'\in K\setminus t$, belong to the argmin set of the $c$-equation of $t$. Let $L^c$ be the span of the vectors $e_t$ of the bodies $t\in K$ whose $c$-equation has a term $Z^c_{tX}$ with $X\notin K$ in its argmin set, together with the vector $\mathbf1$ if the position $c_t$ belongs to the argmin set of the $c$-equation of some $t\in K$. If $K$ has three bodies, $\dim L^z,\dim L^w\le2$ and $\dim L^z+\dim L^w\le3$, then at every place in the cell the masses of $K$ satisfy, for some labelling $K=\{a,b,s\}$, the conclusion of Theorem~\textup{\ref{thm:clique3}}(i) or (ii). If $K$ has four bodies, $\dim L^z,\dim L^w\le1$ and a place lies in the cell, then $m_K\in B_E$ \textup{(}Proposition~\textup{\ref{prop:E4}}\textup{)}.
\end{corollary}

\begin{proof}
At a place in the cell the hypotheses say that $K$ is clean in both colours, that the $c$-forced bodies are those of the vectors $e_t$ in $L^c$, and that $\kappa^c=0$ unless $\mathbf1\in L^c$. So $\Phi^c=\kappa^c\mathbf1-f^c\in L^c$, and $\sum_tm_t\Phi^c_t=0$ by Lemma~\ref{lem:cliquesum}. If $\dim L^c\le1$, this forces $\Phi^c=0$. If $K$ has four bodies, $\Phi^z=\Phi^w=0$ and \eqref{eq:triD} say that $(\xi,\eta,P)$ is a solution of $E_4(m_K)$. If $K$ has three bodies and $\dim L^z=2$, then $\Phi^w=0$, and either $L^z$ is spanned by $\mathbf1$ and $e_s$, so that $\Phi^z_a=\Phi^z_b$, or $L^z$ is spanned by $e_b$ and $e_s$, so that $\Phi^z_a=0$. In the first case Theorem~\ref{thm:clique3}(ii) applies if $\Phi^z_a\ne0$, and otherwise $\Phi^z$ is a multiple of $e_s$ and vanishes. In the second case $\Phi^z=0$ by Theorem~\ref{thm:clique3}(iii). So either Theorem~\ref{thm:clique3}(ii) applies or $\Phi^z=\Phi^w=0$. The same holds with the colours exchanged if $\dim L^w=2$, and $\Phi^z=\Phi^w=0$ if $\dim L^z,\dim L^w\le1$. Whenever $\Phi^z=\Phi^w=0$, Theorem~\ref{thm:clique3}(i) applies.
\end{proof}

\begin{proposition}\cert\label{prop:cliquecount}
Of the $91{,}273$ cells of Proposition~\ref{prop:cells}, $86{,}938$ have a clique as in Corollary~\ref{cor:cliquecell}. They include all cells of $18$ classes, among them all $44{,}247$ cells of diagram~$7$ and all $32{,}864$ cells of diagram~$11$ of \cite{CC23}.
\end{proposition}

The $zw$-cliques are read off the diagram, and the other cliques off the argmin sets of each cell. Of the $43$ cells of Proposition~\ref{prop:exclusion}, the $11$ cells of diagram~$64$ have a clique of four bodies as in Corollary~\ref{cor:cliquecell}, which gives the system $E_4$ as in Section~\ref{sec:k4}, and the other $32$ have no clique as in Corollary~\ref{cor:cliquecell}. Of the ten cells whose cores Macaulay2 does not confirm (Section~\ref{sec:verification}), nine have a clique as in Corollary~\ref{cor:cliquecell}, while the one of diagram~$16$ has none.

\subsection{Lemmas with further identities}\label{ss:handsec}
The hypotheses of Lemmas~\ref{lem:handP4} and~\ref{lem:handLIN} are relations among leading coefficients at every place in the cell. In the cells where we use them, the relations are initial forms of base identities and of identities of \S\ref{ss:identities} whose argmin sets are constant on the cell (Section~\ref{sec:exclusion}), certified by Lemma~\ref{lem:farkas}. Lemma~\ref{lem:handTQ} assumes such an argmin set for a torque.

\begin{lemma}\label{lem:handP4}
Let $a$, $b$, $s$ be bodies, and suppose that at every place in the cell the following hold, where $Y_k=\lc{c_k-c_s}{}$ for $k=a,b$, at a common exponent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $m_aY_a+m_bY_b=0$;
\item $m_aP_{sa}^3Y_a+m_bP_{sb}^3Y_b=0$;
\item $\lc{c'_s-c'_a}{}=\lc{c'_s-c'_b}{}$, at a common exponent.
\end{enumerate}
Then $m_a^3+m_b^3=0$ at every place in the cell, so the cell is excluded.
\end{lemma}

\begin{proof}
Let $\xi$ be the common value in (iii). By the distance equations, $P_{sk}^2=-1/(\xi Y_k)$ for $k=a,b$, so $P_{sk}^3Y_k=-P_{sk}/\xi$, and (ii) becomes $m_aP_{sa}+m_bP_{sb}=0$. The computation in the proof of Lemma~\ref{lem:binary} now gives $m_a^3+m_b^3=0$.
\end{proof}

In the cells where we use Lemma~\ref{lem:handP4}, (i) is the initial form of the centre of mass or of a subset sum, (ii) is that of the equation of $s$, of a torque or of a subset sum, and (iii) holds because $a$ and $b$ lie below one child of the node $\meet_{c'}(s,a)=\meet_{c'}(s,b)$.

\begin{lemma}\label{lem:handLIN}
Suppose that at every place in the cell, nonzero leading coefficients $y_1,\dots,y_n$ satisfy $r$ relations $\sum_{j=1}^nM_{ij}y_j=0$ with $M_{ij}\in\Z[m]$. Then every $n\times n$ minor of the matrix $(M_{ij})$ vanishes at $m$ if a place lies in the cell.
\end{lemma}

\begin{proof}
The vector $(y_j)$ is a nonzero vector in the kernel of $(M_{ij}(m))$.
\end{proof}

In the cells where we use Lemma~\ref{lem:handLIN}, the relations are initial forms of subset sums or of the centre of mass whose terms of least exponent are positions of one colour, $y_j$ is the common leading coefficient $X^c_{v,u}$ of the positions below one child $u$ of a node $v$, and $M_{ij}$ is the sum of their masses in the $i$-th relation. For example, for two relations with single masses as coefficients, a minor reads $m_am_b=m_cm_d$.

\begin{lemma}\label{lem:handTQ}
Let $l_1$, $l_2$, $k_1$, $k_2$ be bodies, and suppose:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item the root of $T_c$ has exactly three children: the leaves of $l_1$ and of $l_2$, and the $O$-child, below which $k_1$ and $k_2$ lie;
\item $k_1$, $k_2$ and $O$ lie below three distinct children of the node $v'=\meet_{c'}(k_1,k_2)$ of $T_{c'}$, $l_1$ and $l_2$ lie below the $O$-child of $v'$, and $\{k_1,k_2\}$ is a set as in Lemma~\textup{\ref{lem:Ssum}} for the colour $c'$, with both positions minimal;
\item the argmin set of the torque $T_{\{l_1,l_2\}}$ is constant on the cell and consists of the four terms $\pm m_{l_i}m_{k_j}p_{l_ik_j}^3c_{l_i}c'_{k_j}$ with $i,j\in\{1,2\}$.
\end{enumerate}
Then $m_{l_1}=m_{l_2}$ and $m_{k_1}=m_{k_2}$ at every place in the cell.
\end{lemma}

\begin{proof}
Put $Y_i=\hat c_{l_i}$, $X_j=\hat c'_{k_j}$ and $P_{ij}=P_{l_ik_j}$. By \eqref{eq:rootcm} and Lemma~\ref{lem:Ssum}, $m_{l_1}Y_1+m_{l_2}Y_2=0$ and $m_{k_1}X_1+m_{k_2}X_2=0$. By \eqref{eq:factO}, the leading coefficients of $c_{k_j}-c_{l_i}$ and of $c'_{k_j}-c'_{l_i}$ are $-Y_i$ and $X_j$. So the distance equations give $P_{ij}^2=-1/(X_jY_i)$, and the initial form of the torque is $\pm\sum_{i,j}m_{l_i}m_{k_j}P_{ij}^3Y_iX_j=\mp\sum_{i,j}m_{l_i}m_{k_j}P_{ij}$. With $u=-X_1Y_1$ we get $P_{11}^2=1/u$, $P_{12}^2=-m_{k_2}/(m_{k_1}u)$, $P_{21}^2=-m_{l_2}/(m_{l_1}u)$ and $P_{22}^2=m_{k_2}m_{l_2}/(m_{k_1}m_{l_1}u)$. Multiplied by $(m_{k_1}m_{l_1}u)^{1/2}$, the initial form becomes $\varepsilon_{11}A_{11}+i\varepsilon_{12}A_{12}+i\varepsilon_{21}A_{21}+\varepsilon_{22}A_{22}$ with signs $\varepsilon_{ij}$ and $A_{ij}=(m_{l_i}m_{k_j})^{3/2}>0$. Its real and imaginary parts vanish, so $A_{11}=A_{22}$ and $A_{12}=A_{21}$, i.e., $m_{l_1}m_{k_1}=m_{l_2}m_{k_2}$ and $m_{l_1}m_{k_2}=m_{l_2}m_{k_1}$. Hence $m_{l_1}=m_{l_2}$ and $m_{k_1}=m_{k_2}$.
\end{proof}

\subsection{Coverage}\label{ss:handcover}
\begin{proposition}\cert\label{prop:handcover}
Of the $91{,}273$ cells of Proposition~\textup{\ref{prop:cells}}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $70{,}406$ are excluded at every positive mass by the following lemmas: $70{,}233$ by Lemmas~\textup{\ref{lem:handT}}--\textup{\ref{lem:handL}}, $172$ by Lemmas~\textup{\ref{lem:handP4}} \textup{(}$171$ cells\textup{)} and~\textup{\ref{lem:handLIN}} \textup{(}$1$\textup{)}, and one by Lemma~\textup{\ref{lem:single}}, applied to a torque;
\item $90{,}943$ satisfy the hypotheses of one of Lemmas~\textup{\ref{lem:handT}}--\textup{\ref{lem:handL}}, Corollary~\textup{\ref{cor:handE1}}, Lemmas~\textup{\ref{lem:handR}}\textup{(a), (b)}, \textup{\ref{lem:handR6}}, \textup{\ref{lem:handW3}}, \textup{\ref{lem:handEQ2}} and~\textup{\ref{lem:handQ}}, and Corollary~\textup{\ref{cor:cliquecell}} for a clique of three bodies, whose hypotheses are conditions on the trees and the argmin sets of the cell; $287$ others satisfy those of Lemmas~\textup{\ref{lem:handR}}\textup{(c)} \textup{(}$1$ cell\textup{)}, \textup{\ref{lem:handTQ}} \textup{(}$1$\textup{)}, \textup{\ref{lem:handP4}} \textup{(}$169$\textup{)} or~\textup{\ref{lem:handLIN}} \textup{(}$116$\textup{)}; and the remaining $43$ belong to the diagrams $64$ \textup{(}$10$ cells\textup{)}, $66$ \textup{(}$11$\textup{)}, $88$ \textup{(}$9$\textup{)}, $94$ \textup{(}$9$\textup{)}, $93$ \textup{(}$2$\textup{)}, $89$ \textup{(}$1$\textup{)} and $98$ \textup{(}$1$\textup{)}.
\end{enumerate}
In each cell of the first two groups of~\textup{(b)} the lemma gives a contradiction or a nonzero polynomial in the masses that vanishes wherever the cell occurs. So every cell is excluded at all masses outside a proper algebraic subset, by this section or, for the last $43$, by Sections~\textup{\ref{sec:ak50}} and~\textup{\ref{sec:k4}}.
\end{proposition}

\begin{proof}
A program checks the hypotheses of the lemmas on each listed cell, reading its trees and argmin sets, and Proposition~\ref{prop:cliquecount} gives the cliques (Table~\ref{tab:verif4}). Table~\ref{tab:handuse} lists the results that apply most often. Without Corollary~\ref{cor:cliquecell}, this program and a second one, written independently, both find the split $90{,}919$, $311$ and $43$. Corollary~\ref{cor:cliquecell} adds $24$ cells, each with a clique of three bodies and covered by no other lemma of the first group of~(b): $22$ cells of diagram~$48$ and one cell each of diagrams $31$ and $95$. The argmin sets of the subset sums and torques in Lemmas~\ref{lem:handR}(c) and~\ref{lem:handTQ} and in the torque of~(a) are certified by Lemma~\ref{lem:farkas}, and so are those of the identities whose initial forms give the hypotheses of Lemmas~\ref{lem:handP4} and~\ref{lem:handLIN}. Lemmas~\ref{lem:handT}--\ref{lem:handL} and~\ref{lem:handP4} give a contradiction at every positive mass. The polynomials of Corollaries~\ref{cor:handE1} and~\ref{cor:cliquecell} and Lemmas~\ref{lem:handR}, \ref{lem:handR6}, \ref{lem:handQ} and~\ref{lem:handTQ} are nonzero by their statements. Those of Lemmas~\ref{lem:handW3} and~\ref{lem:handEQ2} depend on the cell. In each of the $74$ cells in which one of these two lemmas is the only one of the first group of~(b) that applies, $16$ for Lemma~\ref{lem:handW3} and $58$ for Lemma~\ref{lem:handEQ2}, the polynomial $H_W$, resp.\ $m_a^2M_A^4-m_b^2M_B^4$, is not zero at $m=(1,2,3,4,5,6)$. The minors of Lemma~\ref{lem:handLIN} are nonzero polynomials, and in the cell of~(a) the minor has positive coefficients. The $43$ cells of the last group are excluded by Theorems~\ref{thm:d89}, \ref{thm:d98}, \ref{thm:d93}, \ref{thm:d88}, \ref{thm:d64} and~\ref{thm:d66}. They include the $10$ cells of diagram~$64$ in which Corollary~\ref{cor:cliquecell} applies with a clique of four bodies, since its conclusion there rests on Proposition~\ref{prop:E4}.
\end{proof}

Unlike Corollary~\ref{cor:cliquecell}, Corollary~\ref{cor:handE1} needs no strokes: one node in each tree and three balance conditions suffice. The program applies Lemmas~\ref{lem:handP4} and~\ref{lem:handLIN} only to cells in which no lemma of the first group of~(b) applies, but these two lemmas also exclude further cells at every positive mass, so the count $70{,}406$ of~(a) is a lower bound. Lemma~\ref{lem:single} excludes at every positive mass the cells outside~(a) with an identity that has a single term of least exponent on $\Pi$ (Proposition~\ref{prop:exclusion}), and Theorem~\ref{thm:d89} and Proposition~\ref{prop:d82} exclude at every positive mass the cells of diagram~$89$ and further cells of diagram~$82$, none of them in~(a) or among the cells excluded by Lemma~\ref{lem:single}. Table~\ref{tab:handuse} counts these cells: Sections~\ref{sec:exclusion}, \ref{sec:ak50} and~\ref{sec:hand} exclude at least $71{,}235$ cells at every positive mass.

Proposition~\ref{prop:handcover} rests on four computations: the list of cells with their argmin sets (Proposition~\ref{prop:cells}), the programs that check the hypotheses of the lemmas on each cell (Table~\ref{tab:verif4}), the certified argmin sets of further identities for the $287$ cells and, in~(a), for three cells of diagram~$82$, and the computations of Sections~\ref{sec:ak50} and~\ref{sec:k4} for the $43$ cells (Tables~\ref{tab:verif2} and~\ref{tab:verif3}). These $43$ cells, however, differ from those of Proposition~\ref{prop:exclusion} in two cells: Lemma~\ref{lem:handC} excludes one cell of diagram~$64$ at every positive mass, and no lemma here was found to apply to one cell of diagram~$93$, which Proposition~\ref{prop:exclusion} excludes by a core.

\section{Verification}\label{sec:verification}

The proofs of the statements marked $\dagger$ include computations. All other proofs are by hand. Tables~\ref{tab:verif}--\ref{tab:verif4} list the computations, the software on which they depend and the checks made of them. The software is Singular \cite{DGPS}, msolve \cite{BES21}, gfan \cite{Jen}, FLINT \cite{FLINT} and its ball arithmetic Arb \cite{Joh17} through python-flint, Macaulay2 \cite{GS}, HiGHS \cite{HH18}, SymPy \cite{SymPy} and mpmath, and for \S\ref{ss:lean} Lean~4 with Mathlib. The programs, certificates and logs are in the supplementary material, available at \url{https://doi.org/10.5281/zenodo.23472605}, which also gives the versions of the software. It holds the programs of Sections~\ref{sec:diagrams}--\ref{sec:exclusion} at one pinned version, with the list of changes made after the runs, none of which affects their results.

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{6.4cm}>{\raggedright\arraybackslash}p{6.5cm}@{}}
\toprule
statement & computation and trusted software & checks\\
\midrule
Prop.~\ref{prop:enum} & exhaustive search (Python) & $41$ diagrams in $5$ classes for $n=4$; $1376$ in $24$ classes for $n=5$, as in the kernel-checked search of \cite[\S12.4]{Tom26}; contains the $117$ of \cite{CC23}. An enumeration that assembles the diagrams from their connected components, written from the statements of the rules independently of the program, finds the same diagrams for $n=4,5,6$, class by class\\
Prop.~\ref{prop:cells} & depth-first search in $384$ parts per class; linear programs solved in floating point (HiGHS); each of the $76{,}087{,}734$ prunes certified by Lemma~\ref{lem:farkas} in rational arithmetic, from a dual solution, a dual ray or an exact simplex method in python-flint. The count includes the repetitions of the first two insertions in every part & a rerun of the same programs on seven classes ($33{,}502$ cells) reproduces the cells exactly. Deliberately invalid certificates are rejected. The smallest slack is $0.0055$ over all programs judged feasible and $0.0345$ over the listed cells. The largest optimal slack of a pruned program is $1.4\cdot10^{-14}$\\
Prop.~\ref{prop:exclusion}, argmin sets & $184{,}997{,}938$ decisions on argmin sets, each certified by Lemma~\ref{lem:farkas} & the generators of the identities and initial forms used by the programs, evaluated at three complex solutions for six bodies, sum to less than $6\cdot10^{-14}$, and the exponents of $784{,}228$ terms agree with the sums of the exponents of their factors; in Lean (\S\ref{ss:lean}): each single term and each argmin set used by a core certified again\\
Prop.~\ref{prop:exclusion}, cores & cores searched modulo $32003$ (not trusted) and certified by standard bases over $\Q(m)$, in the second pass with one mass set to $1$, without saturation (Singular) & Macaulay2 confirms $2{,}403$ of the $2{,}413$ cores: $2{,}394$ with all six masses as parameters and $5$ with one mass set to $1$, both with the saturation by $\Theta$ through an extra variable $t$ and the polynomial $t\Theta-1$, $3$ by checking in polynomial arithmetic cofactors, computed in Singular with one mass set to $1$, that express $1$ in the ideal generated by the core and $t\Theta-1$, and $1$ by showing, with one mass set to $1$, that the core itself generates the unit ideal. It corroborates the other ten at two random rational mass points each. For $40$ random cores of the first pass, cofactors of the same kind with all six masses as parameters, at most $1.7$~MB, pass the same check. For five bodies, the initial system of the cell of diagram~$5$ of \cite[Fig.~11]{AK12} that contains a place of the continuum of \cite{Rob99} does not generate the unit ideal at the masses $(\frac12,\frac12,\frac12,\frac12,-\frac18)$, proportional to the masses $(1,1,1,1,-\frac14)$ of the continuum, modulo $32003$ and over $\Q$, and generates it at random masses\\
Prop.~\ref{prop:exclusion}, identities & identities $\sum_ic_if_i=h$ with integer polynomials for $1{,}928$ distinct cores ($1{,}900$ of the $1{,}935$ distinct stored cores and $28$ other subsets of initial systems, \S\ref{ss:lean}), computed by Singular (\texttt{lift}, \texttt{liftstd} or elimination) and checked in Lean & in Lean (\S\ref{ss:lean}): each identity checked by expansion, with the initial forms recomputed from the trees\\
\bottomrule
\end{tabular}
\caption{Computations of Sections~\ref{sec:diagrams}--\ref{sec:exclusion} and their checks.}\label{tab:verif}
\end{table}

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{6.2cm}>{\raggedright\arraybackslash}p{6.3cm}@{}}
\toprule
statement & computation and trusted software & checks\\
\midrule
Lemma~\ref{lem:three} & hand proof & eliminations in Singular at $(1,2,7)$, $(1,2,8)$ and $(2,3,11)$, compared with $S_\mu$ in SymPy, and in a second formulation at $(1,2,7)$, $(2,9,4)$ and $(3,5,13)$\\
Lemma~\ref{lem:dominant} & hand proof & at $(1,2,40)$: the bounds of the first statement in exact arithmetic, and the roots and $\rho$ numerically (SymPy, mpmath); at $(1,2,7)$: root enclosures and bounds in Arb (python-flint) and in exact rational arithmetic with Rouch\'e disks; a third program in mpmath; a direct test of all signed sums, in the Arb program\\
Thm.~\ref{thm:d93} & factorization in $\Q[\mu]$ (Singular) & the terms printed in \cite[p.~574]{AK12}, and a nonzero value at $(1,2,7)$ (SymPy)\\
Lemma~\ref{lem:d88comp}(a) & initial forms and coefficients (SymPy); prevarieties (gfan~0.7); cone tests (Singular) & a separate program computes the prevarieties with exact certificates and finds the same $2149$ and $224$ face vectors, with all cone tests redone in msolve. As a check that the tests can find nonempty cones, both find six for $S_{12}$ at the masses $(1,1,2,2)$, and the separate program finds one for $\mathrm{KC}$ at $(1,1,1,5)$\\
Lemma~\ref{lem:d88comp}(b) & systems written by SymPy; Gr\"obner bases modulo $p$ (msolve) & in Lean (\S\ref{ss:lean}): the upper bounds, checked by the kernel from traces of runs of an F4 algorithm written in Lean, with bases that have the same leading monomials as those of msolve. Outside Lean: the same leading ideal modulo $2^{31}-1$ from msolve, $20{,}316$ and $4788$ from Macaulay2 (F4), and $4788$ from Singular\\
Lemma~\ref{lem:d88comp}(c), (d) & Krawczyk test in Arb & interval arithmetic in mpmath with forward differentiation (for (d) the square roots are bounded with a safety factor instead of outward rounding); a third, rigorous implementation from separately derived equations. Both check that the boxes are pairwise disjoint\\
\S\ref{ss:d88}, last paragraph & the test of Lemma~\ref{lem:Ttest}(a) over the bodies $1,2,3$ on the boxes of Lemma~\ref{lem:d88comp}(d), in interval arithmetic (mpmath); $|Y_4|$ and $\max_{l\le3}|Y_l/Y_4|$ at the $36$ solutions with relative margin below $10^{-4}$, at the centres of the boxes & the same count in floating point at the centres of the boxes\\
\bottomrule
\end{tabular}
\caption{Computations of Section~\ref{sec:ak50} and their checks.}\label{tab:verif2}
\end{table}

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{6.2cm}>{\raggedright\arraybackslash}p{6.3cm}@{}}
\toprule
statement & computation and trusted software & checks\\
\midrule
Lemma~\ref{lem:E4cert} & hand proof; the resultants $R_1$, $R_2$, $\Res_t(R_1,R_2')$ of the proof (SymPy) & at $(1,1,1,1)$: standard bases over $\Q(\mathrm j)$ and $\Q$ (Singular), ranks modulo $p$ (python-flint)\\
$E_4$ at $(3,5,7,11)$ (\S\ref{ss:E4}) & ranks modulo $p$ (python-flint) & standard bases over $\Q(\mathrm{j})$ and $\Q$ (Singular); Macaulay2\\
Lemma~\ref{lem:C4cert} & unit ideals modulo $32003$ (Singular) & msolve modulo $1073741789$; Macaulay2 modulo $1000003$\\
$C_4$ at $(1,1,1,1)$ (\S\ref{ss:k4diagrams}) & unit ideals modulo $32003$ (Singular) & msolve modulo $1073741789$\\
Rem.~\ref{rem:BEsums} & standard bases over $\Q$, with saturation (Singular) & ranks of Macaulay matrices modulo $p$ (python-flint) are deficient for the same numbers of patterns\\
\bottomrule
\end{tabular}
\caption{Computations of Section~\ref{sec:k4} and their checks.}\label{tab:verif3}
\end{table}

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{6.2cm}>{\raggedright\arraybackslash}p{6.3cm}@{}}
\toprule
statement & computation and trusted software & checks\\
\midrule
Prop.~\ref{prop:cliquecount} & count of the cliques of Corollary~\ref{cor:cliquecell} in the stored cells (Python) & rerun from the stored cells; checked in Lean (\S\ref{ss:lean})\\
Prop.~\ref{prop:handcover} & checks of the hypotheses of the lemmas of Section~\ref{sec:hand} on the stored cells (Python); argmin sets of further identities certified by Lemma~\ref{lem:farkas}; the polynomials of Lemmas~\ref{lem:handW3} and~\ref{lem:handEQ2} in the $74$ cells where they are used (SymPy); the minors of Lemma~\ref{lem:handLIN} at three mass points & a second program, written from the statements of the lemmas independently of the first, puts every cell in the same group as the first for the lemmas other than Corollary~\ref{cor:cliquecell} and recertifies the argmin sets of the further identities in rational arithmetic. On the polyhedra of the second program, a linear program in floating point confirms the conclusions of Lemmas~\ref{lem:handT}--\ref{lem:handC} in every cell where they apply. Eliminations with saturation in Singular give the polynomials of the triangle lemmas\\
\bottomrule
\end{tabular}
\caption{Computations of Section~\ref{sec:hand} and their checks.}\label{tab:verif4}
\end{table}

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}lr@{}}
\toprule
result & cells\\
\midrule
Corollary~\ref{cor:cliquecell} & $86{,}938$\\
Corollary~\ref{cor:handE1} & $86{,}875$\\
Lemma~\ref{lem:handR}(a), (b) & $79{,}318$\\
Lemma~\ref{lem:handR6} & $54{,}208$\\
Lemma~\ref{lem:handC} & $46{,}289$\\
Lemma~\ref{lem:handT} & $40{,}084$\\
Corollaries~\ref{cor:cliquecell} and~\ref{cor:handE1}, both & $84{,}155$\\
at least one of Corollaries~\ref{cor:cliquecell} and~\ref{cor:handE1} & $89{,}658$\\
\midrule
cells excluded at every positive mass, at least & $71{,}235$\\
\quad by Proposition~\ref{prop:handcover}(a), a lower bound & $70{,}406$\\
\quad by Lemma~\ref{lem:single}, other cells & $771$\\
\quad by Theorem~\ref{thm:d89}, diagram~$89$ & $49$\\
\quad by Proposition~\ref{prop:d82}, further cells of diagram~$82$ & $9$\\
\bottomrule
\end{tabular}
\caption{The results of Section~\ref{sec:hand} that apply most often, with the numbers of cells of Proposition~\ref{prop:handcover} to which they apply, and the cells that Sections~\ref{sec:exclusion}, \ref{sec:ak50} and~\ref{sec:hand} exclude at every positive mass.}\label{tab:handuse}
\end{table}

Three remarks qualify the tables. First, as noted in Section~\ref{sec:exclusion}, the cores of Proposition~\ref{prop:exclusion} were computed and certified without saturation: the saturations that the programs request, by $E$ and the leading coefficients of the positions in the search and by the factors of $\Theta$ in the variables of the core in the certification, were not carried out. There are $2{,}413$ certified cores: $1{,}423$ from the first pass, counted as distinct within each class, and $990$ from the second. The cells with a core are checked in Lean through Lemma~\ref{lem:core}(a) ($37{,}824$ cells) or Lemma~\ref{lem:core}(b) ($974$ cells). Macaulay2 confirms all but ten of the cores, which are among those of the second pass and belong to eight cells of diagram~$7$ and to one cell each of diagrams $14$ and $16$. The identities checked in Lean (\S\ref{ss:lean}) remove the Gr\"obner basis computations from the trusted base of the exclusion of the $38{,}798$ cells with a core. They include the ten cells above, six of them through another subset of the same initial system.

Second, msolve prints the leading monomials of the Gr\"obner bases of Lemma~\ref{lem:d88comp}(b), not the bases, so the upper bounds for the dimensions cannot be checked from its output. They are checked by Lean's kernel, from traces of the runs of an F4 algorithm written in Lean (\S\ref{ss:lean}). The matching lower bounds need no Gr\"obner basis: the boxes of (c) and (d) give $20{,}316$ and $4788$ distinct zeros at $\mu_0$, respectively, and the fibre dimension of the finite module in Lemma~\ref{lem:goodred} is upper semicontinuous.

Third, the programs that generate the identities, the exponents of their terms and the initial forms, and those that check the certificates of Lemma~\ref{lem:farkas}, are tested as in Table~\ref{tab:verif}. The former compute the exponents in binary floating point, which is exact here because all their coefficients are small dyadic rationals, and the latter use exact rational arithmetic. Apart from these exponents and from decisions of feasibility, the computations of the proof use floating point only to propose certificates or approximate zeros, which are then checked in exact or ball arithmetic. Feasibility is not certified in the runs of the linear programs, but an error there could only add a cell to the list or remove an identity from an initial system.

\subsection{The formal proof in Lean}\label{ss:lean}
We have formalized Theorem~\ref{thm:main} in Lean~4 with Mathlib. The formal proof is the theorem \lean{CC6Compose.V4.main_theorem_v4}, whose statement is \lean{CC6Full.MainTheorem}. This Lean theorem has no hypotheses. The definitions are those of the file \lean{CC6Full/Statement.lean}, shown here without comments and with one line break changed (namespace \texttt{CC6Full}, with \texttt{open Finset}):
\begin{alltt}\footnotesize
abbrev Conf (n : \(\mathbb{N}\)) := Fin n \(\to\) \(\mathbb{C}\)
def CollisionFree \char123{}n : \(\mathbb{N}\)\char125{} (q : Conf n) : Prop := \(\forall\) i j, i \(\ne\) j \(\to\) q i \(\ne\) q j
def IsCC \char123{}n : \(\mathbb{N}\)\char125{} (m : Fin n \(\to\) \(\mathbb{R}\)) (q : Conf n) : Prop :=
  CollisionFree q \(\wedge\) \(\exists\) (lam : \(\mathbb{R}\)) (c : \(\mathbb{C}\)), \(\forall\) i,
    ((lam * m i : \(\mathbb{R}\)) : \(\mathbb{C}\)) * (q i - c) =
      \(\sum\) j \(\in\) univ.erase i, ((m i * m j / \(\|\)q i - q j\(\|\) ^ 3 : \(\mathbb{R}\)) : \(\mathbb{C}\)) * (q i - q j)
def Similar \char123{}n : \(\mathbb{N}\)\char125{} (q q' : Conf n) : Prop :=
  \(\exists\) a b : \(\mathbb{C}\), a \(\ne\) 0 \(\wedge\)
    ((\(\forall\) i, q' i = a * q i + b) \(\vee\) (\(\forall\) i, q' i = a * starRingEnd \(\mathbb{C}\) (q i) + b))
def FinitelyManyCC \char123{}n : \(\mathbb{N}\)\char125{} (m : Fin n \(\to\) \(\mathbb{R}\)) : Prop :=
  \(\exists\) F : Finset (Conf n), \(\forall\) q, IsCC m q \(\to\) \(\exists\) q' \(\in\) F, Similar q' q
def GenericFiniteness (n : \(\mathbb{N}\)) : Prop :=
  \(\exists\) F : MvPolynomial (Fin n) \(\mathbb{Z}\), F \(\ne\) 0 \(\wedge\)
    \(\forall\) m : Fin n \(\to\) \(\mathbb{R}\), (\(\forall\) i, 0 < m i) \(\to\) MvPolynomial.aeval m F \(\ne\) 0 \(\to\) FinitelyManyCC m
def MainTheorem : Prop := GenericFiniteness 6
\end{alltt}
The plane is $\C$, and body $k$ of the paper is \texttt{k - 1 : Fin n}. \texttt{IsCC m q} is \eqref{eq:cc} for a configuration of distinct points, with $\lambda\in\R$ and $c\in\C$: the sum over \texttt{univ.erase i} runs over $j\ne i$, and $\|q_i-q_j\|$ is the distance. Since \texttt{starRingEnd}~$\C$ is complex conjugation, \texttt{Similar} admits reflections. This does not change finiteness, because the complex conjugate of a central configuration is again one. \texttt{MvPolynomial.aeval m F} is the value $F(m)$, so \texttt{MainTheorem} is Theorem~\ref{thm:main}. The theorem \lean{exists_pos_aeval_ne_zero} shows that a nonzero $F\in\Z[m_1,\dots,m_n]$ does not vanish at some positive mass vector, so the statement is not vacuous. The formal statement does not describe $F$. In particular, what Section~\ref{sec:intro} and Remarks~\ref{rem:P98set} and~\ref{rem:BEsums} say about the zero set of $F$, the polynomial of Section~\ref{sec:proof}, is not formalized.

The formal proof has three parts. The first is the framework \texttt{CC6Full}, which formalizes the theory of Sections~\ref{sec:setup}--\ref{sec:proof}. For any number of bodies it constructs, from infinitely many central configurations, a \emph{germ} with $\ell\le0$, following \S\S\ref{ss:system} and~\ref{ss:places}. A germ is a solution of the equations of the bodies and the distance equations in Hahn series, with $U=E\ne0$ and with exponents normalized as in Lemma~\ref{lem:place}, and here it is given by the rotated expansions at a singular place. A formal theory of places for five bodies is described in \cite[\S4]{Tom26L}. For germs, again for any number of bodies, the framework proves the identities of \S\ref{ss:identities}, Lemma~\ref{lem:initial}, the relations (O1)--(O6), the rules of Lemma~\ref{lem:rules}, the existence part of Lemma~\ref{lem:tree}, Lemma~\ref{lem:constraints}(b) and~(c), and Lemmas~\ref{lem:single} and~\ref{lem:core}. For six bodies it proves the results of Sections~\ref{sec:ak50} and~\ref{sec:k4} that Section~\ref{sec:proof} uses, with the computations at single mass points as hypotheses, and the reduction of Section~\ref{sec:proof} to the classes of diagrams. The second part consists of the two certificate projects, which check the computations of Sections~\ref{sec:diagrams}--\ref{sec:exclusion} and of Sections~\ref{sec:ak50} and~\ref{sec:k4}, respectively. The third is the package \texttt{CC6Compose}. It proves the bridges from the statements checked in the certificate projects to the hypotheses of the framework, which are statements about germs and polynomial systems, and it composes the main theorem. The bridges cover Propositions~\ref{prop:enum}, \ref{prop:cells} and~\ref{prop:exclusion}, the check that the representatives of the seven classes with the $43$ remaining cells are diagrams of Table~\ref{tab:ten}, Lemmas~\ref{lem:dominant}, \ref{lem:d88comp} and~\ref{lem:C4cert}, and the computation at $(3,5,7,11)$ in \S\ref{ss:E4}. The README of the framework lists, for each of these results, the certificate check and the bridge. Fourteen modules of \texttt{CC6Compose} that the formal proof does not import contain other assemblies of the theorem through checks by compiled code; two of them use the tactic \texttt{native\_decide}.

The formal proof departs from the proofs in this paper at the following places.
\begin{itemize}
\item Theorems~\ref{thm:d98}, \ref{thm:d93} and~\ref{thm:d88} rest on a lemma of integral elimination instead of resultants, constructible sets and the implicit function theorem. If the unknowns of a polynomial system over $\Q[\mu]$ are integral over $\Q[\mu][1/g]$ modulo the system, and the system has no complex solution at a rational point $\mu_0$ with $g(\mu_0)\ne0$, then some $h\in\Q[\mu]$ with $h(\mu_0)\ne0$ vanishes wherever the system has a solution and $g\ne0$. For diagrams $98$ and $93$ the integrality comes from the roots of $S_\mu$ and the square roots $c_{jl}$, respectively $\sqrt{Y_l}$, so the polynomials $\Phi$ and $\Phi_3$ and the resultants are not used. For diagrams $88$ and $94$ it comes from Lemma~\ref{lem:goodred}, and the empty fibre at the mass point $(\mu_0;m_5,m_6)$, with $\mu_0=(1,2,3,30)$ and with $(m_5,m_6)=(1,1)$ for diagram~$88$ and $(1,2)$ for diagram~$94$, replaces the implicit function theorem, the continuity of the tests and the density of real points.
\item Propositions~\ref{prop:E4} and~\ref{prop:C4} rest on a Macaulay transfer instead of the closedness of projections along projective space. If at $\mu_0$ every monomial of some degree, or bidegree, lies in the ideal of the forms, then some maximal minor $h(\mu)$ of the Macaulay matrix is nonzero. Wherever $h\ne0$, every monomial of that degree then lies in the ideal, so the forms have no common projective zero. This gives the polynomials $h_E$ and $h_C$ of Section~\ref{sec:proof} without showing that $B_E$ and $B_C$ are closed. The minor $h$ is not computed.
\item In place of Lemma~\ref{lem:E4cert}, which the certificate project also checks, the formal proof uses the computation at $(3,5,7,11)$ reported after Proposition~\ref{prop:E4}: the forms $\mathcal F_\varepsilon$ and $\mathcal G_\sigma$ have no common nonzero zero there, and the Nullstellensatz gives the monomials for the Macaulay transfer.
\item Lemma~\ref{lem:goodred} is proved with valuation rings instead of discrete valuation rings, since Mathlib provides valuation subrings that dominate a local ring but not discrete valuation rings that dominate a Noetherian local domain. The value group is then an arbitrary ordered abelian group. The tropical certificates of Lemma~\ref{lem:d88comp}(a) enter in torus form: the initial forms have no common zero in the torus over any field of characteristic $p$. The certificate project proves this for every ordered value group.
\item The identities of \S\ref{ss:identities}, Lemma~\ref{lem:initial}, the relations (O1)--(O6) and the rules of Lemma~\ref{lem:rules} are proved for germs, not for the expansions at a place.
\item Lemma~\ref{lem:C4cert} is used over $\F_{32003}$ only. The lemma states the unit ideals on the $14$ charts over $\F_{32003}$ and over $\F_{1073741789}$, but Lemma~\ref{lem:transfer} needs one prime, and the computation over $\F_{1073741789}$ is an independent check that the formal proof does not use.
\item The checks by the kernel take their inputs as Lean literals rather than as data files: the $191$ representatives of the classes, the certificates of the cores, and the sets $G$ and the cofactors of Lemma~\ref{lem:d88comp}(a). Checks by compiled code outside the formal proof relate these literals to the data files. No statement or proof of the formal proof reads text.
\item Propositions~\ref{prop:cells} and~\ref{prop:exclusion} are proved as one statement, checked by the kernel (see the list below). The cells of Proposition~\ref{prop:cells} appear only inside that check.
\item The test of Lemma~\ref{lem:Ttest} uses $|X_l|^{-1/2}$. In Lean $\|0\|^{-1/2}=0$, so $X_l\ne0$ is a separate hypothesis, which the certificate project checks at the zeros of Lemma~\ref{lem:d88comp}(c) and~(d).
\end{itemize}

The formal proof depends only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, as \texttt{\#print axioms} shows. There is no other axiom and no \texttt{sorry}. In particular the formal proof does not use the tactic \texttt{native\_decide}, which would add an axiom. So Lean's kernel checks the whole proof. It checks the computations by evaluation (the tactic \texttt{decide +kernel}).

A script of the framework builds the framework and the composition from scratch on top of the kernel checks of the two certificate projects. It checks that \lean{CC6Compose.V4.main_theorem_v4} depends on exactly these three axioms and that $47$ main theorems of the framework, \lean{exists_pos_aeval_ne_zero} among them, depend on no others, and it scans the sources, with the exemptions listed in the README of the framework, for keywords that could add an assumption or bypass the kernel. The kernel checks it uses come from earlier builds, which were verified against the committed sources and hashes before the script ran; the README of the framework describes these builds and their cost.

Each certificate project has a file \texttt{LEAN\_CHECKS.md} that lists the Lean theorems by the statements of this paper that they check, together with what each theorem assumes and what it costs. A check has two parts: a program on integers, rationals, lists and polynomials, and a theorem proved in Lean that turns the output of the program into a statement over $\C$, $\Z/p$ or a ring of polynomials. In these checks floating-point code is untrusted: it supplies centres, pivots, cofactors and certificates, and every test is exact. For the kernel the programs are written as structural recursions on lists and numbers, the data are given as Lean values rather than strings, and the untrusted parts of a computation, such as the rows and inverses of the Macaulay checks and the cofactors of the unit ideals, are given as data. The formal proof uses the following checks.
\begin{itemize}
\item Proposition~\ref{prop:enum}: the search, split into parts that the kernel checks one by one, lists every labelled diagram that satisfies the rules, and the $82{,}712$ diagrams are the disjoint union of the orbits of the $191$ representatives, which the check takes as a literal list.
\item Lemma~\ref{lem:farkas}, proved over every ordered field.
\item Propositions~\ref{prop:cells} and~\ref{prop:exclusion} together: for each class, and each pair of trees with heights that satisfies the conditions of Lemma~\ref{lem:constraints} for the representative and $\ell(x)\le0$, either the class is one of the seven classes that contain the $43$ remaining cells, or some identity has a single term of least exponent, as in Lemma~\ref{lem:single}, or the initial forms $f_i$ at the pair, written from the trees, satisfy one of $1{,}928$ identities $\sum_ic_if_i=h$ with integer polynomials, as in Lemma~\ref{lem:core}, where $h$ is a polynomial in the masses that is not zero at an explicit point. The kernel runs a form of the search of Proposition~\ref{prop:cells} written as total functions and proved in Lean to find every such cell, decides its linear programs by certificates accepted by Lemma~\ref{lem:farkas}, checks the claims in the cells it finds, and checks the identities by expansion. For $35$ cells the identity is for another subset of the initial system of the same cell, since Singular did not lift the stored core within the limits of time and memory tried. The framework and the bridges prove these conditions for germs, so this applies to the trees of a germ with $\ell\le0$.
\item The representatives of the seven classes that contain the $43$ remaining cells are diagrams of Table~\ref{tab:ten}, by evaluation in the kernel on the literal list of representatives.
\item Section~\ref{sec:ak50}: Lemma~\ref{lem:dominant} at $(1,2,40)$, in the form that the signed sums do not vanish; the hypotheses of Lemma~\ref{lem:goodred} in Lemma~\ref{lem:d88comp}(a): that $G$ lies in the ideal and that its coefficients are units, by evaluation in the kernel, and that the initial forms have no common zero in the torus for all weight vectors with values in any ordered abelian group, from the covering of the space of weights by polyhedral cells, checked by the kernel, with the system of each cell ruled out by cofactors checked by the kernel, except for the cell of $S_{12}$ along which the $Y$-positions escape, where a trace of the Buchberger algorithm gives a chain of $2{,}044$ identities over earlier polynomials, which the kernel checks; the boxes of Lemma~\ref{lem:d88comp}(c) and~(d), with $X_l\ne0$ on each box, checked by the kernel.
\item Section~\ref{sec:ak50}, the upper bounds in Lemma~\ref{lem:d88comp}(b): an F4 algorithm written in Lean was run modulo $65521$ on $S_{12}(\mu_0)$ and on $\mathrm{KC}'(\mu_0)$, and the traces of the runs were pruned to what the final polynomials need. Each new polynomial of a trace comes with a combination of monomial multiples of earlier polynomials, and the kernel checks that the two are equal. The inputs of each trace are, up to scalars, the polynomials of its system, as the kernel also checks. So the final polynomials of the first trace lie in $\langle S_{12}(\mu_0)\rangle$, and those of the second in $\langle\mathrm{KC}'(\mu_0)\rangle$. The kernel then checks that their leading monomials leave $20{,}316$ standard monomials for $S_{12}$ and $4788$ for $\mathrm{KC}'$.
\item Section~\ref{sec:k4}: the computation at $(3,5,7,11)$ after Proposition~\ref{prop:E4}, a Macaulay check arranged for the kernel, and Lemma~\ref{lem:C4cert} over $\F_{32003}$, from cofactor certificates with $17{,}721{,}624$ terms on the $14$ charts, checked by the kernel.
\end{itemize}

The certificate projects also contain checks of the same computations by compiled code, among them Lemma~\ref{lem:C4cert} over both primes, and they check computations of our proofs outside the formal proof. A replica of the search of Proposition~\ref{prop:cells} in Lean writes exactly the $191$ stored lists of cells, with a certificate accepted by Lemma~\ref{lem:farkas} for each of the $76{,}087{,}734$ prunes and an exact rational point in each listed cell. Each stored cell has an identity with a single term of least exponent, has a core, or is one of the $43$. Also checked are the counts of diagrams for four and five bodies and the comparison with the $117$ diagrams of \cite{CC23}, the census of Proposition~\ref{prop:cliquecount}, Lemma~\ref{lem:three} and its check at three mass points, the check of Lemma~\ref{lem:dominant} at $(1,2,7)$, the value $P_{93}(1,2,7)\ne0$ in Theorem~\ref{thm:d93}, the counts at the end of \S\ref{ss:d88}, Lemma~\ref{lem:E4cert}, Remark~\ref{rem:BEsums} and the computation at $(1,1,1,1)$ in \S\ref{ss:k4diagrams}. So are algebraic identities and finite computations inside the proofs by hand in Sections~\ref{sec:setup}--\ref{sec:cells}, \ref{sec:ak50}, \ref{sec:k4} and~\ref{sec:hand}, as lemmas over rings and fields. Of these, only the counts of patterns and tournaments and the resultants $\Res_t(R_1,R_2')$ inside the proof of Lemma~\ref{lem:E4cert} use \texttt{native\_decide}. In these checks the Lean functions are written from the definitions of the paper, without a bridge to the framework.

The formalization omits Section~\ref{sec:hand} and the treatment of diagrams $81$, $82$ and $90$ in Section~\ref{sec:ak50}.\footnote{Neither checked in Lean nor used in the proof of Theorem~\ref{thm:main} are the counts of Proposition~\ref{prop:handcover} and the checks in its proof, the comparison of the other $74$ classes with the further rules of \cite{CC23} and with the triangle rule in Section~\ref{sec:diagrams}, the kinds of prune certificates and the slacks in Table~\ref{tab:verif}, the number of decisions on argmin sets and the checks other than those in Lean in the rows of Proposition~\ref{prop:exclusion} of that table, the factorization of $P_{93}$ and its comparison with \cite{AK12}, the eliminations in the check of Lemma~\ref{lem:three} (whose results the Lean check compares with $S_\mu$), the numbers of cones in Lemma~\ref{lem:d88comp}(a), the direct test of the signed sums at $(1,2,7)$, and the correspondence with the shapes S1--S8 of \cite{AK12}.}

\section*{Data availability}
The supplementary material, with the programs, the Lean projects, the certificates, the data and the logs, is available at \url{https://doi.org/10.5281/zenodo.23472605}. The programs are also in the repository \url{https://github.com/tejasvi/smale6-six-bodies-generic}, at commit \repocommit. The DOIs \url{https://doi.org/10.5281/zenodo.23433406} (paper) and \url{https://doi.org/10.5281/zenodo.23433409} (supplementary material) refer to all versions and resolve to the latest one.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\end{document}